\documentclass[11pt]{amsart}

\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,longtable,array}
\usepackage{enumitem}
\usepackage{microtype}
\usepackage{tikz-cd}
\usepackage{xcolor}
\usepackage{hyperref}
\input{glyphtounicode}
\usepackage{url}

\definecolor{darkblue}{RGB}{28,63,106}
\hypersetup{colorlinks=true,linkcolor=darkblue,citecolor=darkblue,urlcolor=darkblue,pdftitle={Symmetries of Jordan Algebra Diagrams over Varying Base Rings},pdfauthor={Ammar Husain}}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\D}{\mathbf Z[1/2]}
\newcommand{\Q}{\mathbf Q}
\newcommand{\Z}{\mathbf Z}
\newcommand{\R}{\mathbf R}
\newcommand{\C}{\mathbf C}
\newcommand{\Hh}{\mathbf H}
\newcommand{\Oo}{\mathbf O}
\newcommand{\Aut}{\operatorname{Aut}}
\newcommand{\Der}{\operatorname{Der}}
\newcommand{\Frac}{\operatorname{Frac}}
\newcommand{\Sc}{\operatorname{Sc}}
\newcommand{\Jord}{\mathbf{Jord}}
\newcommand{\CAlg}{\mathbf{CAlg}}
\newcommand{\Grp}{\mathbf{Grp}}
\newcommand{\LieRing}{\mathbf{LieRing}}

\newcommand{\id}{\mathrm{id}}
\newcommand{\TOrd}{\mathbf{TOrdCAlg}^{\mathrm{cont}}_{\D}}

\title[Symmetries of Jordan Algebra Diagrams]{Symmetries of Jordan Algebra Diagrams\\over Varying Base Rings}
\author{Ammar Husain}

\begin{document}

\begin{abstract}
A small category with a chosen terminal object specifies the shape of a Jordan diagram, and scalar extension transports a diagram over $\D$, with all its arrows, to every commutative ring in which $2$ is invertible. We study the natural automorphisms and compatible derivations of the entire diagram. For finite free nodes they form an affine group scheme and its Lie algebra. When the arrows to the terminal algebra are injective the group is the subgroup of the terminal automorphism group preserving every labeled image. When the real points are compact, the group of $\D$-points is finite exactly when the group of $2$-adic points is compact, and its maximal finite subgroups are the maximal stabilizers of lattices.

For diagrams of spin factors cut out by direct summands of a finite free module with an arbitrary symmetric bilinear form, the diagram group scheme is the subgroup of the orthogonal group scheme preserving each summand. The chain of Jordan algebras from which Baez and Schwahn obtain the Standard Model gauge group is a further example.

An optional ordered refinement uses totally ordered scalar rings and continuous order-preserving maps. In it we compare diagram groups over a totally ordered ring containing $\D$ with those over the Scott completion or the real closure of its fraction field, and along the specialization $\D[[t]]\to\D$, which preserves finite subgroup types. Over an ordered ring the order allows positivity arguments for formal reality which the Lean formalization utilizes.
\end{abstract}

\maketitle

\section{Introduction}

Some symmetry groups attached to Jordan algebras are symmetries of a configuration rather than of one algebra: the stabilizer of a frame, of a flag of subalgebras, or of a subalgebra together with a corner. Here the shape of the configuration is a small category with a chosen terminal object, the Jordan algebras and the arrows between them are inputs, and scalar extension carries the whole diagram across commutative rings in which $2$ is invertible. The symmetry objects are the group $G_F(R)$ of automorphisms and the Lie algebra $\mathfrak g_F(R)$ of compatible derivations of the entire diagram over a commutative ring $R$ in which $2$ is invertible. For finite free nodes they form an affine group scheme and its Lie algebra (\hyperref[prop:representable]{Proposition~\ref*{prop:representable}}), and when the arrows to the terminal algebra are injective they are the setwise stabilizers of the configuration (\hyperref[prop:terminal-determination]{Propositions~\ref*{prop:terminal-determination}} and~\ref{prop:gF-functor}). For a diagram defined over $\D$ this lets us ask when the group of dyadic points is finite, what its maximal finite subgroups are, and which symmetries preserve a chosen integral lattice. When the real points are compact, the dyadic points are finite exactly when the $2$-adic points form a compact group. Every finite subgroup lies in a maximal finite one, and when an invariant positive form is present, such as the trace form of a terminal algebra formally real over $\R$, the maximal finite subgroups are the maximal lattice stabilizers (\hyperref[sec:finiteness]{Section~\ref*{sec:finiteness}}).

Two classes of examples are worked out. For spin factors cut out by direct summands of a finite free module with a symmetric bilinear form, the diagram group scheme is the subgroup of the orthogonal group scheme preserving each summand, and isomorphisms of such diagrams are isometries of the configurations (\hyperref[sec:spin]{Section~\ref*{sec:spin}}). Flags whose members carry nonsingular forms give products of smaller orthogonal groups, and the two-by-two Hermitian matrices over the Cayley--Dickson algebras form such a flag. For a definite spin-factor diagram, finiteness of the dyadic points is compactness of $\Q_2$-points. In general the forms of a diagram are classified by torsors under its group scheme (\hyperref[sec:forms]{Section~\ref*{sec:forms}}). Over a field, the forms of such a flag diagram on a nonsingular space correspond to isometry classes of its pieces, which over $\R$, finite fields, $\Q_p$ and $\Q$ are classified by standard invariants. For definite flags of lattices over $\D$ whose members need not be direct summands, the diagrams with the same local data at $\R$ and at the odd primes form a genus. Anisotropy of the pieces at $2$ makes its automorphism groups finite, and its mass is the product of the masses of the orthogonal pieces and of local indices at the odd primes (\hyperref[sec:genus]{Section~\ref*{sec:genus}}). The second class consists of diagrams in the exceptional Jordan algebra, among them the chain $H_2(\C)\subset H_3(\C)\subset H_3(\Oo)$ from which Baez and Schwahn obtain the Standard Model gauge group, as the automorphisms of the chain preserving one invariant $3$-form on $H_3(\C)$ (\hyperref[rem:decorated-chain]{Remark~\ref*{rem:decorated-chain}}), equivalently those lying in the identity component of the stabilizer of $H_3(\C)$ (\hyperref[thm:BS]{Theorem~\ref*{thm:BS}(a)}). This configuration was the starting point of the present setup (\hyperref[sec:exceptional]{Section~\ref*{sec:exceptional}}). Its integral points over Coxeter's integral octonions are the stabilizer of a lattice at the terminal node (\hyperref[sec:integral-chain]{Section~\ref*{sec:integral-chain}}).

In an optional ordered refinement (\hyperref[sec:ordered]{Sections~\ref*{sec:ordered}} and~\ref{sec:closure-symmetries}) we compare $G_F(R)$ with $G_F(E)$ for $E$ the Scott completion or the real closure of $\Frac(R)$. For finite free nodes the comparison map is injective, with image the symmetries preserving the modules at every node (\hyperref[prop:image]{Proposition~\ref*{prop:image}}).

\subsection*{Organization of the paper}
\hyperref[sec:base]{Section~\ref*{sec:base}} sets up the base category of commutative $\D$-algebras, terminally pointed indexing categories, and Jordan-diagram families as cocartesian sections of the mixed Grothendieck construction, with spin factors and Hermitian Cayley--Dickson constructions as first examples. \hyperref[sec:symmetries]{Section~\ref*{sec:symmetries}} defines the diagram automorphism group and the compatible derivations, proves terminal determination, shows that the group is an affine group scheme whose Lie algebra is the compatible derivations, treats restriction along shapes, wedges and the shape-twisted group, and classifies forms of a diagram by torsors. \hyperref[sec:finiteness]{Section~\ref*{sec:finiteness}} shows that, when the real points are compact, the $\D$-points are finite exactly when the $2$-adic points are compact, shows that maximal finite subgroups exist, and identifies them with maximal lattice stabilizers in the presence of an invariant positive form, such as a trace form, which also detects finiteness of the whole group when it is anisotropic at $2$. \hyperref[sec:spin]{Section~\ref*{sec:spin}} works out diagrams of spin factors: their groups are stabilizers of configurations in orthogonal group schemes, their isomorphisms are isometries of configurations, flags give products, the two-by-two Cayley--Dickson chain is a flag, finiteness over $\D$ is decided by compactness at $2$, and over a field the forms of a flag diagram with nonsingular members on a nonsingular space correspond to isometry classes of its pieces, classified by standard invariants over $\R$, finite fields, $\Q_p$ and $\Q$. For flags of lattices that need not be direct summands, the genus has a mass given by the masses of the pieces and local indices. \hyperref[sec:ordered]{Section~\ref*{sec:ordered}} introduces the ordered scalar category with continuous morphisms and formal reality as an additional property. \hyperref[sec:closure-symmetries]{Section~\ref*{sec:closure-symmetries}} compares diagram groups over an ordered ring with those over the Scott completion or the real closure of its fraction field, describes integral points by a lattice at the terminal node, and specializes finite subgroups along $\D[[t]]\to\D$. \hyperref[sec:exceptional]{Section~\ref*{sec:exceptional}} treats diagrams in the exceptional Jordan algebra: the exceptional family over varying parameters and its group scheme of type $F_4$, the Baez--Schwahn chain with its real structure and Lie algebra, and its integral points over Coxeter's integral octonions. \hyperref[sec:conclusion]{Section~\ref*{sec:conclusion}} is a short outlook. \hyperref[app:code]{Appendix~\ref*{app:code}} describes the computations, whose code is in the directory \path{computations/} of the repository \cite{JordanLean}, and \hyperref[app:lean]{Appendix~\ref*{app:lean}} describes the formalization.

\section{Jordan-diagram families}\label{sec:base}

\subsection{Commutative \texorpdfstring{$\D$}{Z[1/2]}-algebras}

\begin{definition}\label{def:CAlg}
Let $\CAlg_{\D}$ denote the category whose objects are commutative unital rings $R$ equipped with a specified unital map
\[
\iota_R:\D\longrightarrow R,
\]
and whose morphisms are unital ring homomorphisms commuting with the distinguished maps. We keep $\iota_R$ in the notation only to make the transport of dyadic parameters explicit.
\end{definition}

\begin{lemma}\label{lem:structure-map-unique}
A unital map $\D\to R$ is unique when it exists. Hence $\CAlg_{\D}$ is the full subcategory of commutative rings in which $2$ is invertible, and the condition that morphisms commute with the structure maps is automatic.
\end{lemma}

\begin{proof}
A unital map sends $1/2$ to the inverse of $2$, which is unique, and $\D$ is generated by $1/2$ as a unital ring.
\end{proof}

\begin{definition}\label{def:Jord}
For $R\in\CAlg_{\D}$, let $\Jord_R$ be the category of Jordan $R$-algebras and $R$-linear maps preserving the Jordan product. A unit is not required, and morphisms between algebras that have units need not preserve them. For background on Jordan algebras over rings, see \cite{McCrimmon}.
\end{definition}

\begin{lemma}[Scalar extension]\label{lem:scalar-extension}
For a morphism $R\to S$ in $\CAlg_{\D}$ and $A\in\Jord_R$, the $S$-algebra $A\otimes_R S$ is a Jordan algebra. Objectwise scalar extension is a functor $\Jord_R\to\Jord_S$.
\end{lemma}

\begin{proof}
Since $2$ is invertible, substituting $x\pm z$ in the Jordan identity separates its partial linearizations. So they, and the fully linearized form obtained from them by polarization, hold in every Jordan $R$-algebra $A$ \cite{McCrimmon}. Expanding the Jordan identity in $A\otimes_R S$ on a sum $\sum_k a_k\otimes s_k$ produces only these partial linearizations evaluated on the $a_k$, multiplied by scalars. Functoriality is that of $-\otimes_R S$.
\end{proof}

\begin{remark}[Why the base is $\CAlg_{\D}$]\label{rem:why-D}
Invertibility of $2$ is what separates the linearizations in the proof of \hyperref[lem:scalar-extension]{Lemma~\ref*{lem:scalar-extension}}. Over a commutative ring in which $2$ is not invertible, which lies outside $\CAlg_{\D}$, the linear Jordan identity no longer captures the structure, and the appropriate notion is that of a quadratic Jordan algebra \cite{McCrimmon}; this is why the base category is $\CAlg_{\D}$.
\end{remark}

\begin{proof}
The first sentence is the first step of the proof of \hyperref[lem:scalar-extension]{Lemma~\ref*{lem:scalar-extension}}; quadratic Jordan algebras and their relation to linear ones when $2$ is invertible are treated in \cite{McCrimmon}.
\end{proof}

\subsection{Terminally pointed diagram families and the Grothendieck construction}

\begin{definition}[Terminally pointed indexing category]\label{def:terminally-pointed}
A \emph{terminally pointed indexing category} is a pair $(I^{+},+)$ consisting of a small category $I^{+}$ and a specified terminal object $+\in I^{+}$. We write
\[
!_i:i\longrightarrow +
\]
for the unique arrow from $i$ to the terminal dot. The superscript in $I^{+}$ records that a terminal dot has been chosen. Let $\mathbf{Cat}_{+}$ denote the category of terminally pointed small categories and terminal-object-preserving functors.
\end{definition}

\begin{definition}[Mixed Grothendieck construction]\label{def:mixed-groth}
Let
\[
\mathcal D:\mathbf{Cat}_{+}^{\mathrm{op}}\times\CAlg_{\D}\longrightarrow\mathbf{CAT},
\qquad
\mathcal D(I^{+},R)=\operatorname{Fun}(I^{+},\Jord_R),
\]
contravariant in $I^{+}$ by precomposition and covariant in $R$ by objectwise scalar extension (\hyperref[lem:scalar-extension]{Lemma~\ref*{lem:scalar-extension}}). The \emph{mixed Grothendieck construction} $\mathcal E\to\mathbf{Cat}_{+}\times\CAlg_{\D}$ has objects the triples $(I^{+},R,F_R)$ with $F_R:I^{+}\to\Jord_R$. A morphism $(I^{+},R,F_R)\to(I'^{+},S,F'_S)$ consists of a terminal-object-preserving functor $u:I^{+}\to I'^{+}$, a morphism $f:R\to S$ in $\CAlg_{\D}$, and a natural transformation
\[
F_R\otimes_{R,f}S\longrightarrow u^{*}F'_S
\]
of $I^{+}$-diagrams of Jordan $S$-algebras. Composition uses scalar extension and precomposition with their canonical coherences.
\end{definition}

\begin{proposition}\label{prop:fibrations}
$\mathcal D$ is a pseudofunctor. For fixed $R$ (with $f=\id_R$), the construction $\mathcal E$ is a fibration over $\mathbf{Cat}_{+}$. For fixed $I^{+}$ (with $u=\id_{I^{+}}$), it is an opfibration over $\CAlg_{\D}$. In the fiber over $(I^{+},R)$, its morphisms are the natural transformations of Jordan diagrams.
\end{proposition}

\begin{proof}
Precomposition is strictly functorial, and scalar extension is functorial up to the canonical isomorphisms $(-\otimes_R S)\otimes_S T\cong-\otimes_R T$, which satisfy the coherence conditions. The two operations commute strictly. Fixing one variable gives the usual Grothendieck construction of a contravariant, respectively covariant, pseudofunctor, which is a fibration, respectively an opfibration, with cartesian lifts given by precomposition and cocartesian lifts by scalar extension \cite[Chapter~8]{Borceux2}. The description of the fibers is the definition with $u$ and $f$ identities.
\end{proof}

\begin{definition}[Terminally pointed Jordan-diagram family]\label{def:family}
A \emph{terminally pointed Jordan-diagram family} is data
\[
\mathcal F=(I^{+},+,\{F_R\}_{R\in\CAlg_{\D}},\{\beta_f\}_f),
\]
where $(I^{+},+)$ is a terminally pointed indexing category, each $F_R:I^{+}\to\Jord_R$ is a diagram, and for every $f:R\to S$ there is a specified natural isomorphism
\[
\beta_f:F_R\otimes_R S\xrightarrow{\sim}F_S
\]
satisfying the identity and composition coherences. Equivalently, after choosing $(I^{+},+)$, it is a cocartesian section of the scalar-extension Grothendieck opfibration
\[
\int_{R\in\CAlg_{\D}}\operatorname{Fun}(I^{+},\Jord_R)
\longrightarrow\CAlg_{\D}.
\]
The notation $\mathcal F$ therefore includes $I^{+}$ and its terminal dot. It does not denote only the collection of functors $F_R$. We abbreviate $\mathcal F$ as $(I^{+},+,F)$ and also call it an \emph{$I^{+}$-indexed Jordan family}. Its distinguished terminal Jordan algebra and terminal maps are
\[
J_R:=F_R(+),
\qquad
\nu_{i,R}:=F_R(!_i):F_R(i)\longrightarrow J_R.
\]
\end{definition}

\begin{example}[Shapes]\label{ex:shapes}
The one-dot category $I^{+}=\{+\}$ recovers an ordinary Jordan-algebra family. Chains, forks, and arbitrary incidence patterns are different choices of $I^{+}$ within the same definition.
\end{example}

\begin{proof}
A one-dot family is a family of Jordan algebras with specified scalar-extension isomorphisms. A chain, a fork or any incidence pattern with a greatest element is a small category with a terminal object, which is all that \hyperref[def:family]{Definition~\ref*{def:family}} requires.
\end{proof}

\begin{remark}[No formal reality at this stage]\label{rem:no-formal-reality}
No ordering, topology, positivity, or formal-reality hypothesis occurs in \hyperref[def:family]{Definition~\ref*{def:family}}. The existence of the Jordan products and diagram maps is the only issue in the algebraic layer, and a family belongs here whether or not any fiber is formally real.
\end{remark}

\begin{proof}
\hyperref[def:family]{Definition~\ref*{def:family}} involves only Jordan algebras over $R$, Jordan homomorphisms and scalar extension, none of which refers to an order or to sums of squares.
\end{proof}

\subsection{Examples independent of formal reality}

\begin{lemma}\label{lem:family-from-D}
For every family and every $R\in\CAlg_{\D}$, the coherence map $\beta_{\iota_R}$ identifies $F_R$ with $F_{\D}\otimes_{\D}R$. Conversely, every diagram $F_{\D}:I^{+}\to\Jord_{\D}$ determines a family by $F_R=F_{\D}\otimes_{\D}R$.
\end{lemma}

\begin{proof}
The first statement is the definition of $\beta_{\iota_R}$. For the second, \hyperref[lem:scalar-extension]{Lemma~\ref*{lem:scalar-extension}} shows that each $F_{\D}\otimes_{\D}R$ is a diagram in $\Jord_R$, and the canonical isomorphisms $(F_{\D}\otimes_{\D}R)\otimes_R S\cong F_{\D}\otimes_{\D}S$ satisfy the identity and composition coherences.
\end{proof}

\begin{example}[Spin factors]\label{ex:spin}
Choose a $\D$-module $V$ and a symmetric bilinear form $B:V\times V\to\D$. Write $V_R=V\otimes_{\D}R$ and let $B_R$ be the scalar extension of $B$. The spin factor on $V_R\oplus R$ has product
\[
(v,r)\circ(w,s)=(rw+sv,\,rs+B_R(v,w)).
\]
It is a one-dot family for every $B$, including indefinite forms. A form initially given over some $R_0\in\CAlg_{\D}$ gives the same construction over the category of $R_0$-algebras.
\end{example}

\begin{proof}
The product is bilinear and commutative, with unit $(0,1)$. For $x=(v,r)$ one has $x\circ x=(2rv,\,r^2+B_R(v,v))=2r\,x-(r^2-B_R(v,v))(0,1)$, so $x^2=\lambda x+\mu 1$ with $\lambda,\mu\in R$. The Jordan identity $(x^2\circ y)\circ x=x^2\circ(y\circ x)$ is linear in $x^2$, and it holds for $x^2$ replaced by $1$ trivially and by $x$ because $(x\circ y)\circ x=x\circ(y\circ x)$ by commutativity. Hence it holds for every symmetric bilinear form \cite{McCrimmon}. The formula commutes with base change, so \hyperref[lem:family-from-D]{Lemma~\ref*{lem:family-from-D}} applies.
\end{proof}

\begin{example}[Hermitian families]\label{ex:hermitian}
The Jordan algebras $H_n(R)$ of symmetric matrices, $H_n(K)$ of Hermitian matrices over a quadratic $R$-algebra $K$ with its standard involution, and $H_n(Q)$ of Hermitian matrices over a quaternion algebra $Q$, each with $X\circ Y=\tfrac12(XY+YX)$, give further families over varying commutative bases. Their Jordan-algebra structures are defined before one asks for positivity or formal reality.
\end{example}

\begin{proof}
Let $A$ be one of the associative algebras $M_n(R)$, $M_n(K)$, $M_n(Q)$, with the involution $X^*=\bar X^{T}$ (conjugating entries by the standard involution, which is trivial on $R$). Since $2\in R^\times$, the product $X\circ Y=\tfrac12(XY+YX)$ is defined, and $X\circ X=X^2$. Expanding both sides,
\[
4\,(X^2\circ Y)\circ X=X^2YX+YX^3+X^3Y+XYX^2=4\,X^2\circ(Y\circ X),
\]
so $(A,\circ)$ is a Jordan algebra. As $(XY+YX)^*=Y^*X^*+X^*Y^*$, the Hermitian matrices are closed under $\circ$ and form a Jordan subalgebra. The constructions commute with base change, so \hyperref[lem:family-from-D]{Lemma~\ref*{lem:family-from-D}} applies.
\end{proof}

\begin{definition}[The three Cayley--Dickson parameters]\label{ex:CD}
For $a,b,c\in R$, let $\Oo_R(a,b,c)$ denote the rank-eight Cayley--Dickson algebra obtained from $R$ by successive doublings with generators squaring to $a,b,c$, respectively, and with the standard conjugation. The choice $a=b=c=-1$ gives the usual octonions, and $\Oo_{\R}(-1,-1,-1)=\Oo$. Put
\[
J_R(a,b,c)=H_3(\Oo_R(a,b,c)),\qquad X\circ Y=(XY+YX)/2.
\]
We write its elements as
\[
X=\begin{pmatrix}
r_1&x_3&\bar x_2\\
\bar x_3&r_2&x_1\\
x_2&\bar x_1&r_3
\end{pmatrix},\qquad r_i\in R,\ x_i\in\Oo_R(a,b,c),
\]
so the Hermitian matrices have three scalar diagonal entries and three independent octonion entries.
\end{definition}

\begin{proposition}\label{prop:CD-jordan}
For every $R\in\CAlg_{\D}$ and all $a,b,c\in R$, including zero and zero-divisor parameters, $J_R(a,b,c)$ is a Jordan algebra. Fixing $a,b,c\in\D$ gives a one-dot family on $\CAlg_{\D}$.
\end{proposition}

\begin{proof}
In the coordinates of \hyperref[ex:CD]{Definition~\ref*{ex:CD}} the structure constants belong to $A=\D[u,v,w]$ for universal parameters $(u,v,w)$. Over $\Frac(A)$ the parameters are units, the norm is nonsingular, and the Hermitian algebra is Albert, hence Jordan \cite{GaribaldiPeterssonRacine}. The coefficients of the Jordan identity, evaluated on two matrices of independent indeterminates, are therefore polynomials over the infinite field $\Frac(A)$ vanishing at every point, so they are zero. They already vanish over $A$ by injectivity of $A\to\Frac(A)$. Specialization gives the identity for every $(R,a,b,c)$. The last statement follows from \hyperref[lem:family-from-D]{Lemma~\ref*{lem:family-from-D}}.
\end{proof}

\begin{lemma}[Norm coefficients]\label{lem:norm-coefficients}
The norm of $\Oo_R(a,b,c)$ is diagonal in the standard basis with coefficients
\[
1,-a,-b,ab,-c,ac,bc,-abc.
\]
If $a,b,c\in\D_{<0}$ and $R$ is ordered, these are all positive.
\end{lemma}

\begin{proof}
Doubling an algebra with norm $N$ by a generator squaring to $\gamma$ gives the norm $N(p)-\gamma N(q)$ on pairs $(p,q)$. Starting from $N(x)=x^2$ on $R$ and doubling by $a$, $b$, $c$ gives, on the basis element indexed by a subset $S\subseteq\{a,b,c\}$, the coefficient $\prod_{\gamma\in S}(-\gamma)$. These are the listed coefficients, and each is positive when $a,b,c<0$.
\end{proof}

\section{Automorphism groups and derivation Lie algebras}\label{sec:symmetries}

\subsection{Automorphisms of the entire diagram}

\begin{definition}\label{def:GF}
Let $(I^{+},+,F)$ be an $I^{+}$-indexed Jordan family. For $R\in\CAlg_{\D}$ define
\[
G_F(R):=\Aut_{\operatorname{Fun}(I^{+},\Jord_R)}(F_R).
\]
Thus an element $g\in G_F(R)$ is a natural automorphism
\[
g=(g_i)_{i\in I^{+}},
\qquad
 g_i\in\Aut_{\Jord_R}(F_R(i)),
\]
satisfying
\[
g_jF_R(\alpha)=F_R(\alpha)g_i
\]
for every arrow $\alpha:i\to j$ of $I^{+}$.
\end{definition}

\begin{definition}[Single diagrams]\label{def:single-diagram}
For $R\in\CAlg_{\D}$ and a single diagram $F_R:I^{+}\to\Jord_R$ we also write $G_F(R)=\Aut_{\operatorname{Fun}(I^{+},\Jord_R)}(F_R)$, and $G_F(S)=\Aut(F_R\otimes_R S)$ for a commutative $R$-algebra $S$. When the functor $S\mapsto G_F(S)$ is representable, the representing group scheme is the \emph{diagram group scheme}.
\end{definition}

\begin{proposition}\label{prop:GF-functor}
An $I^{+}$-indexed Jordan family determines a group-valued functor
\[
G_F:\CAlg_{\D}\longrightarrow\Grp.
\]
\end{proposition}

\begin{proof}
For $f:R\to S$ put $G_F(f)(g)_i=\beta_{f,i}\circ(g_i\otimes_R S)\circ\beta_{f,i}^{-1}$. Naturality of $\beta_f$ makes this a natural automorphism of $F_S$, and the coherences of $\beta$ give functoriality.
\end{proof}

\begin{definition}[Terminal evaluation]\label{def:terminal-evaluation}
Let $(I^{+},+,F)$ be an $I^{+}$-indexed Jordan family and $R\in\CAlg_{\D}$. Evaluation at the chosen terminal dot is the homomorphism
\[
\operatorname{ev}_{+}:G_F(R)\longrightarrow
\Aut_{\Jord_R}(J_R),
\qquad
(g_i)_i\longmapsto g_{+}.
\]
The naturality equations along the terminal arrows read $g_{+}\nu_{i,R}=\nu_{i,R}g_i$.
\end{definition}

\begin{remark}\label{rem:not-subgroup}
The diagram automorphism group is not defined as a subgroup of $\Aut(J_R)$. It is the automorphism group of the functor $F_R$. A stabilizer description inside $\Aut(J_R)$ is a derived statement, namely \hyperref[prop:terminal-determination]{Proposition~\ref*{prop:terminal-determination}}.
\end{remark}

\begin{proof}
By \hyperref[def:GF]{Definition~\ref*{def:GF}} an element of $G_F(R)$ is a family of automorphisms indexed by the objects of $I^{+}$. \hyperref[prop:terminal-determination]{Proposition~\ref*{prop:terminal-determination}} identifies the group with a subgroup of $\Aut(J_R)$ under the hypothesis that the terminal maps are monomorphisms.
\end{proof}

\begin{proposition}[Terminal determination]
\label{prop:terminal-determination}
Let $(I^{+},+,F)$ be an $I^{+}$-indexed Jordan family, fix $R\in\CAlg_{\D}$, and assume every terminal map $\nu_i=\nu_{i,R}$ is a monomorphism. Write $A_i=\nu_i(F_R(i))\subseteq J_R$. Terminal evaluation identifies
\[
G_F(R)\ \xrightarrow{\ \sim\ }\
\bigcap_{i\in I^+}\operatorname{Stab}_{\Aut_{\Jord_R}(J_R)}(A_i),
\]
where $\operatorname{Stab}(A_i)=\{h\in\Aut_{\Jord_R}(J_R): h(A_i)=A_i\}$.
\end{proposition}

\begin{proof}
A monomorphism in $\Jord_R$ is injective on underlying modules. Indeed, the two projections of its kernel pair coincide, so any two elements with the same image are equal. Thus $\nu_i$ identifies $F_R(i)$ with $A_i$. For a diagram automorphism, $g_+\nu_i=\nu_i g_i$ gives $g_+(A_i)=A_i$ and determines $g_i$ uniquely. Conversely, if $h$ preserves each $A_i$, transport $h|_{A_i}$ across $\nu_i$ to obtain $g_i$. For $\alpha:i\to j$ the terminal relation $\nu_j F_R(\alpha)=\nu_i$ gives
\[
\nu_j g_j F_R(\alpha)=h\nu_i=\nu_j F_R(\alpha)g_i.
\]
Cancelling $\nu_j$ proves naturality. At the terminal node the resulting automorphism is $h$. The argument uses only the single diagram $F_R$, so it applies verbatim to the groups of \hyperref[def:single-diagram]{Definition~\ref*{def:single-diagram}}.
\end{proof}

\subsection{Compatible derivations}

\begin{definition}\label{def:gF}
Let $(I^{+},+,F)$ be an $I^{+}$-indexed Jordan family and $R\in\CAlg_{\D}$. Define
\[
\mathfrak g_F(R):=\Der(F_R)
\]
to be the set of families
\[
D=(D_i)_{i\in I^{+}},
\qquad
D_i\in\Der_R(F_R(i)),
\]
satisfying
\[
D_jF_R(\alpha)=F_R(\alpha)D_i
\]
for every arrow $\alpha:i\to j$. Addition and the commutator bracket are taken componentwise.
\end{definition}

\begin{proposition}\label{prop:gF-functor}
Let $(I^{+},+,F)$ be an $I^{+}$-indexed Jordan family. For $R\in\CAlg_{\D}$ the set $\mathfrak g_F(R)$ is an $R$-Lie algebra, and objectwise scalar extension gives a functor
\[
\mathfrak g_F:\CAlg_{\D}\longrightarrow\LieRing.
\]
Evaluation at the terminal dot,
\[
\mathfrak g_F(R)\longrightarrow\Der_R(J_R),
\qquad
(D_i)_i\longmapsto D_{+},
\]
is injective when the terminal maps are monomorphisms, and then its image is $\{D\in\Der_R(J_R):D(A_i)\subseteq A_i\text{ for every }i\}$, where $A_i=\nu_{i,R}(F_R(i))$.
\end{proposition}

\begin{proof}
Commutators of derivations are derivations, and the compatibility equations are linear and preserved by commutators. For $f:R\to S$, the endomorphism $D_i\otimes 1$ of $F_R(i)\otimes_R S$ is again a derivation, and conjugating by $\beta_{f,i}$ as in \hyperref[prop:GF-functor]{Proposition~\ref*{prop:GF-functor}} gives the functor. If the $\nu_i$ are monomorphisms, they are injective (proof of \hyperref[prop:terminal-determination]{Proposition~\ref*{prop:terminal-determination}}), and $D_+\nu_i=\nu_iD_i$ determines $D_i$ and gives $D_+(A_i)\subseteq A_i$. Conversely, if $D(A_i)\subseteq A_i$ for every $i$, the restriction of $D$ to the subalgebra $A_i$ is a derivation, and $D_i=\nu_i^{-1}D\nu_i$ defines derivations of the $F_R(i)$. For $\alpha:i\to j$ the terminal relation $\nu_jF_R(\alpha)=\nu_i$ gives $\nu_jD_jF_R(\alpha)=D\nu_i=\nu_iD_i=\nu_jF_R(\alpha)D_i$, and cancelling $\nu_j$ proves compatibility.
\end{proof}

\begin{example}[One dot]\label{ex:one-dot}
For a family $(\{+\},+,F)$ on the one-dot category, with $J_R=F_R(+)$, one has
\[
G_F(R)=\Aut_{\Jord_R}(J_R),
\qquad
\mathfrak g_F(R)=\Der_R(J_R),
\]
the native group and Lie-algebra symmetries of the Jordan algebra. The Jordan structure algebra $\mathfrak{str}(J)=L(J)+\Der(J)$ also includes the left multiplications $L_x(y)=x\circ y$. For a nonzero unital $J$, the inclusion of $\Der(J)$ is strict.
\end{example}

\begin{proof}
One has $L_1=\id_J$, whereas every derivation vanishes on $1$, since $D(1)=D(1\circ1)=2D(1)$.
\end{proof}

\subsection{Representability and the Lie algebra}

\begin{proposition}[Representability]\label{prop:representable}
Let $k\in\CAlg_{\D}$ and let $F_k:I^{+}\to\Jord_k$ be a diagram indexed by a category with finitely many objects, whose modules $F_k(i)$ are finite free. For commutative $k$-algebras $S$ put $G_F(S)=\Aut(F_k\otimes_k S)$ and $\mathfrak g_F(S)=\Der(F_k\otimes_kS)$, as in \hyperref[def:single-diagram]{Definition~\ref*{def:single-diagram}}. A family over $\D$ is the case $k=\D$ by \hyperref[lem:family-from-D]{Lemma~\ref*{lem:family-from-D}}.
\begin{enumerate}[label=(\alph*)]
\item $G_F$ is represented by an affine group scheme of finite type over $k$, a closed subgroup scheme of $\prod_i\mathrm{GL}(F_k(i))$.
\item Let $S[\varepsilon]=S[x]/(x^2)$. Then $D\mapsto(1+\varepsilon D_i)_i$ is an isomorphism of abelian groups from $\mathfrak g_F(S)$ onto $\ker\bigl(G_F(S[\varepsilon])\to G_F(S)\bigr)$. For $D,D'\in\mathfrak g_F(S)$ the commutator of $1+\varepsilon D$ and $1+\varepsilon'D'$ in $G_F(S[\varepsilon,\varepsilon'])$, with $\varepsilon^2=\varepsilon'^2=0$, is $1+\varepsilon\varepsilon'[D,D']$. Hence $\mathfrak g_F$ is the Lie algebra of the group scheme $G_F$ in the sense of \cite[Exp.~II]{SGA3}.
\end{enumerate}
\end{proposition}

\begin{proof}
For (a), choose bases of the $F_k(i)$. A point of $G_F(S)$ is a tuple of matrices $g_i$ with inverses $g_i'$, satisfying $g_ig_i'=g_i'g_i=1$, the multiplicativity equations $g_i(x\circ y)=g_i(x)\circ g_i(y)$ for pairs of basis vectors, and the naturality equations $g_jF(\alpha)=F(\alpha)g_i$ for the arrows $\alpha:i\to j$. Inverses of natural Jordan automorphisms are again such automorphisms. All these equations are polynomial with coefficients in $k$, and they define a closed subscheme of $\prod_i\mathrm{GL}(F_k(i))$. It is of finite type, because its coordinate ring is a quotient of the finitely generated coordinate ring of $\prod_i\mathrm{GL}(F_k(i))$. Since the structure constants commute with base change, its $S$-points are $G_F(S)$.

For (b), $F_k(i)\otimes S[\varepsilon]=M\oplus\varepsilon M$ with $M=F_k(i)\otimes S$, and an $S[\varepsilon]$-linear map reducing to the identity is $1+\varepsilon D$ with $D\in\operatorname{End}_S(M)$. Since $(x+\varepsilon Dx)\circ(y+\varepsilon Dy)=x\circ y+\varepsilon(Dx\circ y+x\circ Dy)$, it is multiplicative exactly when $D$ is a derivation, and naturality of $(1+\varepsilon D_i)_i$ is compatibility of $(D_i)_i$. Such maps are invertible with inverse $1-\varepsilon D$, and $(1+\varepsilon D)(1+\varepsilon D')=1+\varepsilon(D+D')$. With $a=\varepsilon D$ and $b=\varepsilon'D'$, so that $a^2=b^2=0$, one has $(1+a)(1+b)(1-a)(1-b)=1+ab-ba=1+\varepsilon\varepsilon'[D,D']$. The last sentence is the definition of the Lie algebra of a group functor \cite[Exp.~II]{SGA3}.
\end{proof}

\subsection{Restriction along shapes}

\begin{lemma}[Restriction]\label{lem:restriction}
Let $(I^{+},+,F)$ be an $I^{+}$-indexed Jordan family, $R\in\CAlg_{\D}$, and $u:I'\to I^{+}$ any functor from a small category. Then $(g_i)_i\mapsto(g_{u(j)})_{j\in I'}$ and $(D_i)_i\mapsto(D_{u(j)})_{j}$ are homomorphisms $G_F(R)\to\Aut(F_R\circ u)$ and $\mathfrak g_F(R)\to\Der(F_R\circ u)$, natural in $R$. When $u$ is a terminal-object-preserving functor between terminally pointed categories, this is the map on automorphism groups induced by the cartesian morphism over $u$ of \hyperref[prop:fibrations]{Proposition~\ref*{prop:fibrations}}.
\end{lemma}

\begin{proof}
Whiskering a natural transformation by $u$ gives a natural transformation of the precomposites, compatibly with composition, with brackets and with scalar extension. The last sentence restates the contravariance in $I^{+}$ of \hyperref[def:mixed-groth]{Definition~\ref*{def:mixed-groth}}.
\end{proof}

\begin{proposition}[Wedges]\label{prop:wedge}
Let $(I^{+},+,F)$ be an $I^{+}$-indexed Jordan family, and suppose $I^{+}$ is the union of two full subcategories $I_1^{+}$ and $I_2^{+}$ containing $+$, with $I_1^+\cap I_2^+=\{+\}$ and no arrow in either direction between an object of $I_1^+\setminus\{+\}$ and one of $I_2^+\setminus\{+\}$. Write $F_1,F_2$ for the restrictions. Then for every $R\in\CAlg_{\D}$ restriction gives isomorphisms
\[
G_F(R)\cong G_{F_1}(R)\times_{\Aut(J_R)}G_{F_2}(R),\qquad
\mathfrak g_F(R)\cong\mathfrak g_{F_1}(R)\times_{\Der(J_R)}\mathfrak g_{F_2}(R).
\]
If the terminal maps are monomorphisms, both sides are the intersection of the stabilizers of all images $A_i$ in $\Aut(J_R)$, respectively $\Der(J_R)$.
\end{proposition}

\begin{proof}
A family $(g_i)_{i\in I^{+}}$ is natural exactly when it is natural along every arrow, and by hypothesis and fullness every arrow of $I^{+}$ lies in $I_1^+$ or in $I_2^+$. The two restrictions share only the component $g_+$. The same holds for derivations. The last sentence is \hyperref[prop:terminal-determination]{Propositions~\ref*{prop:terminal-determination}} and~\ref{prop:gF-functor}.
\end{proof}

\begin{definition}[Shape-twisted automorphisms]\label{def:shape-twisted}
Let $(I^{+},+,F)$ be an $I^{+}$-indexed Jordan family and $R\in\CAlg_{\D}$, and let $\Aut(I^{+},+)$ be the group of automorphisms of the category $I^{+}$ fixing $+$. Let $\widetilde G_F(R)$ be the group of automorphisms of the object $(I^{+},R,F_R)$ of the mixed Grothendieck construction lying over $(u,\id_R)$ with $u\in\Aut(I^{+},+)$. Explicitly, an element is a pair $(u,\theta)$ with $\theta=(\theta_i:F_R(i)\to F_R(u(i)))_i$ Jordan isomorphisms satisfying $\theta_jF_R(\alpha)=F_R(u(\alpha))\theta_i$ for every arrow $\alpha:i\to j$.
\end{definition}

\begin{proposition}\label{prop:shape-twisted}
In \hyperref[def:shape-twisted]{Definition~\ref*{def:shape-twisted}} there is an exact sequence
\[
1\longrightarrow G_F(R)\longrightarrow\widetilde G_F(R)\longrightarrow\Aut(I^{+},+).
\]
If every terminal map is a monomorphism, with images $A_i\subseteq J_R$, then $(u,\theta)\mapsto(u,\theta_+)$ identifies $\widetilde G_F(R)$ with the group of pairs $(u,h)$, $u\in\Aut(I^{+},+)$ and $h\in\Aut(J_R)$, with $h(A_i)=A_{u(i)}$ for every $i$.
\end{proposition}

\begin{proof}
By \hyperref[def:mixed-groth]{Definition~\ref*{def:mixed-groth}}, a morphism over $(u,\id_R)$ is a natural transformation $F_R\to u^{*}F_R=F_R\circ u$, which is the displayed data. This is invertible exactly when every $\theta_i$ is. The kernel of $(u,\theta)\mapsto u$ consists of the pairs with $u=\id$, which are the natural automorphisms of $F_R$. For the second statement, $\theta_+\nu_i=\nu_{u(i)}\theta_i$ along $!_i$ gives $\theta_+(A_i)=A_{u(i)}$ and determines $\theta_i$. Conversely, given $(u,h)$, put $\theta_i=\nu_{u(i)}^{-1}h\nu_i$. For $\alpha:i\to j$ the terminal relations give $\nu_{u(j)}\theta_jF_R(\alpha)=h\nu_i=\nu_{u(i)}\theta_i=\nu_{u(j)}F_R(u(\alpha))\theta_i$, and cancelling $\nu_{u(j)}$ proves naturality.
\end{proof}

\subsection{Forms}\label{sec:forms}

\begin{definition}[Forms]\label{def:forms}
Let $R\in\CAlg_{\D}$ and let $F$ be a diagram $I^{+}\to\Jord_R$ (\hyperref[def:single-diagram]{Definition~\ref*{def:single-diagram}}). An \emph{$R$-form} of $F$ is a diagram $F'$ over $R$, indexed by the same category, such that $F'\otimes_RS\cong F\otimes_RS$ for some faithfully flat \'etale $R$-algebra $S$. When $R=k$ is a field, $I^{+}$ has finitely many objects and the nodes of $F$ and $F'$ are finite-dimensional, this means $F'\otimes_kk^{\mathrm s}\cong F\otimes_kk^{\mathrm s}$ for a separable closure $k^{\mathrm s}$ of $k$.
\end{definition}

\begin{proof}
A field $k$ lies in $\CAlg_{\D}$ exactly when its characteristic is different from $2$. A faithfully flat \'etale $k$-algebra has a factor that is a finite separable extension of $k$, which embeds in $k^{\mathrm s}$, so an isomorphism over $S$ gives one over $k^{\mathrm s}$. Conversely $k^{\mathrm s}$ is a filtered union of finite separable extensions, and an isomorphism over $k^{\mathrm s}$ is defined over one of them, since it consists of finitely many matrices.
\end{proof}

\begin{proposition}[Forms and torsors]\label{prop:forms-torsors}
Let $R\in\CAlg_{\D}$ and let $F$ be a diagram $I^{+}\to\Jord_R$ indexed by a category with finitely many objects, whose modules $F(i)$ are finite free. For an $R$-form $F'$ of $F$, the functor $S\mapsto\operatorname{Isom}(F\otimes_RS,F'\otimes_RS)$ on commutative $R$-algebras is a $G_F$-torsor, with $G_F$ acting by precomposition, trivial over a faithfully flat \'etale $R$-algebra. The assignment $F'\mapsto\operatorname{Isom}(F,F')$ is a bijection from isomorphism classes of $R$-forms of $F$ to isomorphism classes of $G_F$-torsors trivial over some faithfully flat \'etale $R$-algebra, that is, to $H^1_{\mathrm{\acute et}}(R,G_F)$. For a field $k$ this is the Galois cohomology set $H^1(k,G_F)=H^1(\operatorname{Gal}(k^{\mathrm s}/k),G_F(k^{\mathrm s}))$.
\end{proposition}

\begin{proof}
If $\phi:F\otimes S\to F'\otimes S$ is an isomorphism, then $g\mapsto\phi\circ g$ identifies $G_F$ with $\operatorname{Isom}(F,F')$ over $S$, so the latter is a torsor trivial over $S$, and an isomorphism $F'\cong F''$ induces an isomorphism of torsors. Conversely, a torsor $P$ trivial over $S$ with a point $p\in P(S)$ gives the cocycle $g=p_2^{-1}p_1\in G_F(S\otimes_RS)$, a natural Jordan automorphism of $F\otimes S\otimes_RS$ satisfying the cocycle condition, that is, a descent datum on the modules $F(i)\otimes S$ compatible with the Jordan products and the arrows. Descent along the faithfully flat map $R\to S$ is effective for modules and for linear and bilinear maps between them \cite[Exp.~VIII, Section~1]{SGA1}, so it produces a diagram $F'$ over $R$ with $F'\otimes S\cong F\otimes S$ and $\operatorname{Isom}(F,F')\cong P$. The two constructions are inverse to each other up to isomorphism, as in the standard classification of forms \cite[Ch.~III, Section~1]{SerreGC}. Over a field, every faithfully flat \'etale algebra splits over a finite Galois extension inside $k^{\mathrm s}$ (proof of \hyperref[def:forms]{Definition~\ref*{def:forms}}), and torsors trivial over $k^{\mathrm s}$ correspond to continuous Galois cocycles \cite[Ch.~III, Section~1]{SerreGC}.
\end{proof}

\section{Finiteness of dyadic points}\label{sec:finiteness}

\begin{proposition}[Finite if and only if compact at $2$]\label{prop:finite-iff-compact}
Let $(I^{+},+,F)$ be an $I^{+}$-indexed Jordan family such that $I^{+}$ has finitely many objects and every $F_{\D}(i)$ is finite free, and suppose that the real Lie group $G_F(\R)$ is compact. Then the group $G_F(\D)$ of \emph{dyadic points} is finite if and only if $G_F(\Q_2)$ is compact. If it is not, then $G_F(\D)$ is infinite, and its image under the injective map $G_F(\D)\to G_F(\R)$ is not discrete.
\end{proposition}

\begin{proof}
By \hyperref[prop:representable]{Proposition~\ref*{prop:representable}}, $G=G_F$ is an affine group scheme of finite type over $\D$, and for $k=\R,\Q_2$ the group $G(k)$ is closed in the space of pairs $(g,g')$ of tuples of matrices, hence locally compact. The map $G(\D)\to G(\R)\times G(\Q_2)$ is injective, since the modules are free and $\D\subset\R$. Its image is discrete, since $\D$ is discrete in $\R\times\Q_2$: a dyadic number with $|x|_2\le1$ and $|x|_\infty<1$ is an integer of absolute value less than $1$. If $G(\Q_2)$ is compact, $G(\D)$ is a discrete subgroup of a compact group, hence finite.

Conversely, let $\mathbf G=G\otimes\Q$ and $\mathbf G^\circ$ its identity component, a linear algebraic group over a field of characteristic $0$. Its unipotent radical is defined over $\Q$, and its real points form a closed subgroup of the compact group $G(\R)$ homeomorphic to a real vector space, so it is trivial and $\mathbf G^\circ$ is reductive. A $\Q$-character $\chi$ of $\mathbf G^\circ$ maps $\mathbf G^\circ(\R)$ into a compact subgroup of $\R^\times$, hence into $\{\pm1\}$. Since $\mathbf G^\circ(\R)$ is Zariski dense in $\mathbf G^\circ$ \cite[Corollary~18.3]{Borel}, $\chi^2=1$, and $\chi=1$ because $\mathbf G^\circ$ is connected. By the theorem of Borel and Harish-Chandra for $S$-arithmetic groups, $S=\{2,\infty\}$, the group $\Gamma=\mathbf G^\circ(\Q)\cap G(\D)$ is a discrete subgroup of finite covolume in $\mathbf G^\circ(\R)\times\mathbf G^\circ(\Q_2)$ \cite[Section~5.4]{PlatonovRapinchuk}. The subgroup $\mathbf G^\circ(\Q_2)$ has finite index in $G(\Q_2)$, since the quotient embeds in the finite group $(\mathbf G/\mathbf G^\circ)(\Q_2)$, so it is noncompact when $G(\Q_2)$ is. A finite such subgroup would give the noncompact group finite Haar measure, so $\Gamma\subseteq G(\D)$ is infinite. The last statement follows because an infinite subgroup of a compact group is not discrete.
\end{proof}

\subsection{Maximal finite subgroups}

\begin{definition}[Maximal finite subgroups]\label{def:maximal-finite-type}
Let $(I^{+},+,F)$ be an $I^{+}$-indexed Jordan family and $R\in\CAlg_{\D}$. A finite group $H$ \emph{occurs} in $G_F(R)$ if it embeds in $G_F(R)$, that is, if there are actions $\rho_i:H\to\Aut_{\Jord_R}(F_R(i))$ with $F_R(\alpha)\rho_i(h)=\rho_j(h)F_R(\alpha)$ for every arrow $\alpha:i\to j$ and $\bigcap_i\ker\rho_i=\{1\}$. A \emph{maximal finite subgroup} of $G_F(R)$ is a finite subgroup not properly contained in another finite subgroup.
\end{definition}

\begin{proof}
A family of actions with these properties is exactly an injective homomorphism $H\to G_F(R)$, by \hyperref[def:GF]{Definition~\ref*{def:GF}}. The individual $\rho_i$ may have kernels. Only the common kernel must be trivial.
\end{proof}

\begin{remark}[Dependence on the base]\label{rem:base-dependence}
Let $(I^{+},+,F)$ be an $I^{+}$-indexed Jordan family. For $R,R'\in\CAlg_{\D}$ one has $G_F(R\times R')\cong G_F(R)\times G_F(R')$. In particular, if $G_F(R)$ contains a nontrivial finite subgroup $H$, then $H$, embedded diagonally, lies in the strictly larger finite subgroup $H\times H$ of $G_F(R\times R)$. So maximal finite subgroups depend on the base ring and must be determined for each $R$ separately.
\end{remark}

\begin{proof}
Scalar extension along $\D\to R\times R'$ gives $F_{R\times R'}(i)\cong F_R(i)\times F_{R'}(i)$ compatibly with the arrows, and an $(R\times R')$-linear map preserves the two factors cut out by the central idempotents $(1,0)$ and $(0,1)$.
\end{proof}

\begin{lemma}[Minkowski]\label{lem:minkowski}
For every $N\ge1$, the kernel of reduction $\mathrm{GL}_N(\Z)\to\mathrm{GL}_N(\Z/3)$ is torsion-free. Consequently every finite subgroup of $\mathrm{GL}_N(\Z)$ embeds in $\mathrm{GL}_N(\Z/3)$.
\end{lemma}

\begin{proof}
Suppose $g\ne1$ lies in the kernel and has finite order. Replacing $g$ by a power, we may assume $g^p=1$ for a prime $p$. Write $g=1+3^kA$ with $k\ge1$ and $A\not\equiv0\pmod3$. Then $0=g^p-1=p3^kA+\binom p23^{2k}A^2+\dots+3^{pk}A^p$. If $p\ne3$, reducing modulo $3^{k+1}$ gives $p3^kA\equiv0$, so $A\equiv0\pmod 3$. If $p=3$, the terms after the first are divisible by $3^{2k+1}$ and $3^{3k}$, both divisible by $3^{k+2}$, so $3^{k+1}A\equiv0\pmod{3^{k+2}}$ and again $A\equiv0\pmod3$. Both cases contradict the choice of $A$.
\end{proof}

\begin{proposition}[Finite subgroups are lattice stabilizers]\label{prop:finite-lattice}
Let $(I^{+},+,F)$ be an $I^{+}$-indexed Jordan family such that $I^{+}$ has finitely many objects and every $F_{\D}(i)$ is finite free. Put $M=\bigoplus_iF_{\D}(i)$, on which $G_F(\D)$ acts faithfully, and call a finitely generated subgroup $L\subseteq M$ a \emph{lattice} if $\D L=M$. Equivalently, a lattice is a subgroup of $M$ that is discrete and cocompact in $M\otimes_{\D}\R$ and spans $M$ over $\D$.
\begin{enumerate}[label=(\alph*)]
\item Every finite subgroup of $G_F(\D)$ stabilizes some lattice.
\item The orders of finite subgroups of $G_F(\D)$ are bounded, so every finite subgroup lies in a maximal finite subgroup.
\item If $G_F(\R)$ is compact, then for every lattice $L$ the stabilizer $\operatorname{Stab}_{G_F(\D)}(L)$ is finite.
\item If every lattice stabilizer is finite, for instance under the hypothesis of~(c) or of \hyperref[prop:positive-form]{Proposition~\ref*{prop:positive-form}}, then the maximal finite subgroups of $G_F(\D)$ are the maximal members among the lattice stabilizers.
\end{enumerate}
If the terminal maps are monomorphisms, the same holds with $M$ replaced by $F_{\D}(+)$.
\end{proposition}

\begin{proof}
A lattice $L$ is a torsion-free finitely generated $\Z$-module, hence free, and localization gives $L\otimes_{\Z}\D=L[1/2]=M$, so a $\Z$-basis of $L$ is a $\D$-basis of $M$ and hence an $\R$-basis of $M\otimes_{\D}\R$. In that basis $L\subset M\otimes_{\D}\R$ is $\Z^N\subset\R^N$, which is discrete with compact quotient $(\R/\Z)^N$. Conversely, a subgroup of $M$ that is discrete and cocompact in $M\otimes_{\D}\R$ is free of rank $N$ on an $\R$-basis, so it is finitely generated, and if it spans $M$ over $\D$ it is a lattice. The spanning condition is not implied by cocompactness: for $M=\D$, the subgroup $3\Z$ is discrete and cocompact in $\R$, but $\D\cdot3\Z=3\D\neq\D$ because $3$ is not a unit of $\D$.

For (a), if $H$ is finite and $L_0$ is the $\Z$-span of a $\D$-basis of $M$, then $L=\sum_{h\in H}h(L_0)$ is finitely generated, satisfies $\D L=M$, and is $H$-stable. For (b), by (a) a finite subgroup embeds in $\mathrm{GL}(L)\cong\mathrm{GL}_N(\Z)$ with $N$ the rank of $M$, so its order is at most $|\mathrm{GL}_N(\Z/3)|$ by \hyperref[lem:minkowski]{Lemma~\ref*{lem:minkowski}}. A finite subgroup therefore lies in a finite subgroup of largest order among those containing it, which is maximal. For (c), an element of the stabilizer of $L$ has integer matrix entries in a $\Z$-basis of $L$. The stabilizer is therefore discrete in $\mathrm{GL}(M\otimes\R)$, and it lies in the compact group $G_F(\R)$, which acts faithfully on $M\otimes\R$. A discrete subset of a compact set is finite. For (d), a maximal finite subgroup lies, by (a), in the finite stabilizer of some lattice, hence equals it, and this stabilizer is maximal among lattice stabilizers, since a larger one would be a larger finite subgroup. Conversely, a lattice stabilizer that is maximal among lattice stabilizers is finite, lies in a maximal finite subgroup by (b), which is itself a lattice stabilizer, and hence equals it. If the terminal maps are monomorphisms, $G_F(\D)$ acts faithfully on $F_{\D}(+)$ by \hyperref[prop:terminal-determination]{Proposition~\ref*{prop:terminal-determination}}, and the same argument applies.
\end{proof}

\subsection{Invariant positive forms}\label{sec:positive-forms}

\begin{definition}[Detecting configuration]\label{def:detecting}
Let $(I^{+},+,F)$ be an $I^{+}$-indexed Jordan family and $R\in\CAlg_{\D}$. A \emph{detecting configuration} for $G_F(R)$ is a subset $X$ of the disjoint union $\bigsqcup_iF_R(i)$, or of a finite power of it, that is stable under $G_F(R)$ and on which $G_F(R)$ acts faithfully. More generally, for a subgroup $H\le G_F(R)$, a detecting configuration for $H$ is such a set that is stable under $H$ and on which $H$ acts faithfully.
\end{definition}

\begin{proof}
The action of $G_F(R)$ on $\bigsqcup_iF_R(i)$ is componentwise, $g\cdot x=g_i(x)$ for $x\in F_R(i)$, so stability and faithfulness are meaningful.
\end{proof}

\begin{proposition}[Finite detector criterion]\label{prop:finite-detector}
Let $(I^{+},+,F)$ be an $I^{+}$-indexed Jordan family, $R\in\CAlg_{\D}$, and $X$ a detecting configuration for $G_F(R)$. If $X$ is finite, then $G_F(R)$ embeds in the symmetric group of $X$, so $|G_F(R)|\le|X|!$. The same holds for detecting configurations of subgroups.
\end{proposition}

\begin{proof}
A faithful action on a finite set embeds the group into the finite symmetric group of that set.
\end{proof}

\begin{lemma}[Anisotropic forms]\label{lem:anisotropic}
Let $k$ be $\R$ or $\Q_2$ with its absolute value, and $q$ a nondegenerate symmetric bilinear form on $k^m$, with the max norm $\|\cdot\|$. If $q$ is anisotropic, there are real numbers $0<\vartheta_1\le\vartheta_2$ with $\vartheta_1\|x\|^2\le|q(x,x)|\le\vartheta_2\|x\|^2$ for all $x\in k^m$, and $O(q)(k)$ is compact. If $q$ is isotropic, $O(q)(k)$ is noncompact.
\end{lemma}

\begin{proof}
If $q$ is anisotropic, $|q(x,x)|$ is continuous and nonzero on the compact unit sphere of the max norm, which gives $\vartheta_1$ and $\vartheta_2$ by homogeneity, and every $g\in O(q)(k)$ satisfies $\vartheta_1\|g(x)\|^2\le\vartheta_2\|x\|^2$. So $O(q)(k)$ is bounded; it is closed in the matrices because $g^{\mathsf T}Gg=G$ for the Gram matrix $G$ forces $\det g=\pm1$. Hence it is compact. If $q$ is isotropic, it contains a hyperbolic plane, on which $\operatorname{diag}(2^{j},2^{-j})$ for $j\ge1$, extended by the identity on its orthogonal complement, is an unbounded family in $O(q)(k)$.
\end{proof}

\begin{proposition}[Invariant positive forms]\label{prop:positive-form}
Let $(I^{+},+,F)$ and $M$ be as in \hyperref[prop:finite-lattice]{Proposition~\ref*{prop:finite-lattice}}, and let $\beta:M\times M\to\Q$ be a symmetric biadditive form with $\beta(g(x),g(y))=\beta(x,y)$ for $g\in G_F(\D)$ and $\beta(x,x)>0$ for $x\ne0$.
\begin{enumerate}[label=(\alph*)]
\item For every lattice $L\subseteq M$, every $\Z$-basis $(b_j)$ of $L$ and every rational $\varrho\ge\max_j\beta(b_j,b_j)$, the set $\{x\in L:\beta(x,x)\le\varrho\}$ is a finite detecting configuration for $\operatorname{Stab}_{G_F(\D)}(L)$. In particular every lattice stabilizer is finite, and \hyperref[prop:finite-lattice]{Proposition~\ref*{prop:finite-lattice}(d)} applies.
\item If the $\R$-bilinear extension $\beta_{\R}$ of $\beta$ is invariant under $G_F(\R)$, then $G_F(\R)$ is compact.
\item In the same setting without the family, let $V$ be a finite free $\D$-module, $H$ a group acting faithfully and $\D$-linearly on $V$, and $\beta:V\times V\to\Q$ an $H$-invariant symmetric biadditive form, positive on nonzero vectors, whose extension $\beta_{\Q_2}$ to $V\otimes_{\D}\Q_2$ is anisotropic. Then $\{x\in V:\beta(x,x)=\varrho\}$ is finite for every $\varrho\in\Q$. For a fixed $\D$-basis $(b_j)$ of $V$, the set of $x\in V$ with $\beta(x,x)\in\{\beta(b_j,b_j)\}_j$ is a finite set, stable under $H$, on which $H$ acts faithfully and $H$ is finite. This applies to $H=G_F(\D)$ acting on $M$, or on any node on which it acts faithfully.
\end{enumerate}
If the terminal maps are monomorphisms, the same holds with $M$ replaced by $F_{\D}(+)$.
\end{proposition}

\begin{proof}
In a $\Z$-basis of $L$, identify $L$ with $\Z^N$ and $\beta$ with a symmetric rational matrix $A$, so that $x^{T}Ax>0$ for every nonzero $x\in\Q^N$. By continuity $A$ is positive semidefinite on $\R^N$. Its kernel is cut out by rational linear equations, so if it were nonzero it would contain a nonzero rational vector $x$, with $x^{T}Ax=0$. Hence $A$ is positive definite, and $\{x\in\Z^N:x^{T}Ax\le\varrho\}$ is finite. This set is stable under $\operatorname{Stab}_{G_F(\D)}(L)$, which preserves $L$ and $\beta$, and it contains a $\Z$-basis of $L$, hence a $\D$-basis of $M$, so the stabilizer acts on it faithfully. Regarding $M$ as a subset of a finite power of $\bigsqcup_iF_{\D}(i)$, \hyperref[prop:finite-detector]{Proposition~\ref*{prop:finite-detector}} gives (a). For (b), $G_F(\R)$ is closed in $\mathrm{GL}(M\otimes\R)$ (\hyperref[prop:representable]{Proposition~\ref*{prop:representable}}) and contained in the orthogonal group of the positive definite form $\beta_{\R}$, which is compact. For (c), a biadditive form on a module in which $2$ is invertible is $\D$-bilinear, so $\beta$ has a rational Gram matrix $A$ in the basis $(b_j)$, positive definite as in (a). Let $n$ be the rank of $V$. By \hyperref[lem:anisotropic]{Lemma~\ref*{lem:anisotropic}} for $\beta_{\Q_2}$, $|\varrho|_2=|x^{T}Ax|_2\ge\vartheta_1\|x\|_2^2$ with $\vartheta_1>0$, so for $\varrho\neq0$ the coordinates of $x$ have bounded $2$-adic absolute value and lie in $2^{-k_0}\Z$ for some integer $k_0$ depending on $\varrho$. For $\varrho=0$ only $x=0$ occurs. Inside the lattice $2^{-k_0}\Z^n$ of $\Q^n$ only finitely many $x$ satisfy $x^{T}Ax=\varrho$, by positive definiteness. The resulting finite set for the finitely many values $\beta(b_j,b_j)$ is $H$-stable and contains the basis $(b_j)$, so $H$ acts on it faithfully and is finite. The terminal version follows as in \hyperref[prop:finite-lattice]{Proposition~\ref*{prop:finite-lattice}}.
\end{proof}

\begin{remark}[One hypothesis]\label{rem:compact-closure}
The hypotheses of \hyperref[prop:finite-lattice]{Proposition~\ref*{prop:finite-lattice}(c)} and of \hyperref[prop:positive-form]{Proposition~\ref*{prop:positive-form}(a)} are instances of one: the image of $G_F(\D)$ in $\mathrm{GL}(M\otimes\R)$ has compact closure. This holds exactly when $M$ carries a $G_F(\D)$-invariant rational form positive on nonzero vectors, and it holds when $G_F(\R)$ is compact. Therefore \hyperref[prop:finite-lattice]{Proposition~\ref*{prop:finite-lattice}(c)} is a case of \hyperref[prop:positive-form]{Proposition~\ref*{prop:positive-form}(a)}.
\end{remark}

\begin{proof}
If the closure $K$ is compact, averaging any positive definite real form over $K$ with Haar measure gives a $K$-invariant positive definite form on $M\otimes\R$. Invariance under $G_F(\D)$ is a system of linear equations with rational coefficients, since the matrices of $G_F(\D)$ have entries in $\D\subset\Q$, so the invariant real forms are the real span of the invariant rational ones, and the positive definite ones form a nonempty open cone in that span, which contains a rational point. Conversely, an invariant rational form positive on nonzero vectors is positive definite (proof of \hyperref[prop:positive-form]{Proposition~\ref*{prop:positive-form}(a)}), so the image lies in the compact orthogonal group of its real extension. If $G_F(\R)$ is compact, the image lies in it.
\end{proof}

\begin{example}[The trace form]\label{ex:trace-form}
For a Jordan algebra $J$ over $R\in\CAlg_{\D}$ that is finite free as a module, the \emph{trace form} $\tau(x,y)=\operatorname{tr}(L_{x\circ y})$ is invariant under $\Aut(J\otimes_RS)$ for every $S\in\CAlg_R$. Over an ordered ring $R$, if $\tau$ is positive on nonzero vectors then $J$ is formally real in the sense of \hyperref[def:formally-real]{Definition~\ref*{def:formally-real}}. For a finite-dimensional unital real Jordan algebra, $\tau$ is positive definite exactly when the algebra is formally real \cite[Chapters~III and~VIII]{FarautKoranyi}. Hence if $J$ is finite free over $\D$ and $J\otimes\R$ is formally real, $\tau$ is positive on nonzero vectors of $J$, and for a diagram with monomorphic terminal maps and such a terminal algebra \hyperref[prop:positive-form]{Proposition~\ref*{prop:positive-form}} applies with $\beta=\tau$ on $F_{\D}(+)$: the real points are compact, every lattice stabilizer is finite, and the maximal finite subgroups are the maximal lattice stabilizers (\hyperref[prop:finite-lattice]{Proposition~\ref*{prop:finite-lattice}(d)}). For the spin factor of a form $B$ on a free module of rank $n$,
\[
\tau\big((v,r),(w,s)\big)=(n+1)\big(rs+B(v,w)\big),
\]
positive on nonzero vectors exactly when $B$ is (compare \hyperref[lem:spin-formally-real]{Lemma~\ref*{lem:spin-formally-real}}), and for $H_3(\Oo_R(a,b,c))$ one has $\tau(X,Y)=9\operatorname{tr}(X\circ Y)$, positive on nonzero vectors for negative parameters (compare \hyperref[prop:formally-real]{Proposition~\ref*{prop:formally-real}}).
\end{example}

\begin{proof}
For $g\in\Aut(J\otimes S)$ one has $gL_xg^{-1}=L_{g(x)}$, so $\operatorname{tr}(L_{g(x)\circ g(y)})=\operatorname{tr}(gL_{x\circ y}g^{-1})=\operatorname{tr}(L_{x\circ y})$. If $\sum_ix_i^2=0$, then $\sum_i\tau(x_i,x_i)=\operatorname{tr}L_{\sum_ix_i^2}=0$, since $x_i^2=x_i\circ x_i$ and $x\mapsto L_x$ is linear, and positivity forces every $x_i=0$. The equivalence with formal reality is the characterization of Euclidean Jordan algebras \cite[Chapters~III and~VIII]{FarautKoranyi}, and positivity on $J\subseteq J\otimes\R$ follows. In the spin factor, $L_{(v,r)}(w,s)=(rw+sv,\,rs+B(v,w))$, whose diagonal contributes $r$ on each of the $n$ coordinates of $V$ and $r$ on the last coordinate, so $\operatorname{tr}L_{(v,r)}=(n+1)r$, and $\tau$ is $(n+1)$ times the last coordinate of $(v,r)\circ(w,s)$. Taking $r=s=0$ shows that positivity of $\tau$ forces that of $B$. In $H_3(\Oo_R(a,b,c))$, $L_{E_{11}}$ is $1$ on $E_{11}$, $\tfrac12$ on the $16$ off-diagonal coordinates of the first row and column, and $0$ elsewhere, so $\operatorname{tr}L_{E_{11}}=9$. By the symmetry permuting the diagonal and the vanishing of the trace of $L_X$ on off-diagonal $X$ (which shift the Peirce grading), $\operatorname{tr}L_X=9\operatorname{tr}X$. Positivity for negative parameters is the computation in the proof of \hyperref[prop:formally-real]{Proposition~\ref*{prop:formally-real}}.
\end{proof}

\section{Diagrams of spin factors}\label{sec:spin}

\begin{remark}[Spin factors in the literature]\label{rem:spin-literature}
Spin factors, the Jordan algebras of symmetric bilinear forms, are among the most studied Jordan algebras: they are the Jordan algebras of degree two, their automorphism groups are orthogonal groups, and their forms over a field are governed by the theory of quadratic forms \cite{Jacobson,McCrimmon,KMRT}. The results of this section restate standard facts about quadratic spaces, their orthogonal groups and stabilizers of subspaces in the language of diagrams.
\end{remark}

\begin{proof}
The description of spin factors as the Jordan algebras of degree two with automorphism group the orthogonal group is in \cite{Jacobson,McCrimmon}, and their relation to quadratic forms in \cite{KMRT}. \hyperref[lem:spin-aut]{Lemma~\ref*{lem:spin-aut}} and \hyperref[prop:spin-diagram-group]{Proposition~\ref*{prop:spin-diagram-group}} reduce every statement below to a statement about $(V,B)$ and its submodules.
\end{proof}

\begin{definition}[Orthogonal groups and Lie algebras]\label{def:orthogonal}
Let $S$ be a commutative ring, $V$ an $S$-module and $B:V\times V\to S$ a symmetric bilinear form. Put
\begin{gather*}
O(V,B)(S)=\{g\in\operatorname{GL}_S(V): B(gv,gw)=B(v,w)\},\\
\mathfrak o(V,B)(S)=\{X\in\operatorname{End}_S(V): B(Xv,w)+B(v,Xw)=0\}.
\end{gather*}
For a family $W=(W_i)_{i}$ of submodules, $\operatorname{Stab}_{O(V,B)(S)}(W)$ denotes the elements with $g(W_i)=W_i$ for every $i$, and $\operatorname{Stab}_{\mathfrak o(V,B)(S)}(W)$ the elements with $X(W_i)\subseteq W_i$ for every $i$. For an $R$-module $V$ with form $B$ and an $R$-algebra $S$ we write $O(V,B)(S)$ for $O(V_S,B_S)(S)$, and similarly for $\mathfrak o$ and the stabilizers. When $S\in\CAlg_{\D}$ and $V$ is finite free, \hyperref[lem:spin-aut]{Lemma~\ref*{lem:spin-aut}} identifies $O(V,B)(S)$ with the automorphism group of the spin factor $J(V,B)$, the diagram group of the one-dot family.
\end{definition}

\begin{proof}
The set $O(V,B)(S)$ is a group and $\mathfrak o(V,B)(S)$ is closed under commutators, by direct substitution. The last sentence is \hyperref[lem:spin-aut]{Lemma~\ref*{lem:spin-aut}}.
\end{proof}

\begin{definition}[Spin-factor diagrams]\label{def:spin-diagram}
Let $R\in\CAlg_{\D}$, let $V$ be a finite free $R$-module with a symmetric bilinear form $B$, let $\mathcal P$ be a finite poset, and let $W=(W_i)_{i\in \mathcal P}$ be direct summands of $V$ with $W_i\subseteq W_j$ whenever $i\le j$. Let $\mathcal P^+$ be $\mathcal P$ with a greatest element $+$ adjoined, put $W_+=V$, and regard $\mathcal P^+$ as a category with one arrow $i\to j$ when $i\le j$. For a submodule $W'\subseteq V$ write $J(W',B)$ for the spin factor of \hyperref[ex:spin]{Example~\ref*{ex:spin}}, formed over $R$, on $W'\oplus R$ with the restricted form. The \emph{spin-factor diagram} of $(V,B,W)$ is
\[
F_{V,B,W}:\mathcal P^+\longrightarrow\Jord_R,\qquad i\longmapsto J(W_i,B),
\]
sending the arrow $i\le j$ to the inclusion $J(W_i,B)\hookrightarrow J(W_j,B)$.
\end{definition}

\begin{lemma}\label{lem:spin-diagram}
In the setting of \hyperref[def:spin-diagram]{Definition~\ref*{def:spin-diagram}}, $(\mathcal P^+,+)$ is terminally pointed, $F_{V,B,W}$ is a diagram in $\Jord_R$ with injective unital arrows, and for a commutative $R$-algebra $S$ the diagram $F_{V,B,W}\otimes_R S$ is the spin-factor diagram of $(V_S,B_S,(W_{i,S})_i)$. For $R=\D$ it determines a family by \hyperref[lem:family-from-D]{Lemma~\ref*{lem:family-from-D}}.
\end{lemma}

\begin{proof}
Every $i$ satisfies $i\le +$ by a unique arrow. The product of \hyperref[ex:spin]{Example~\ref*{ex:spin}} on $W_i\oplus R$ uses only $B|_{W_i}$, so the inclusions preserve products and units. A direct summand stays a direct summand after base change, so $W_{i,S}\to V_S$ is injective, and the product formula commutes with base change.
\end{proof}

\begin{lemma}[Isomorphisms and derivations of spin factors]\label{lem:spin-aut}
Let $R\in\CAlg_{\D}$, and let $V,V'$ be finite free $R$-modules with arbitrary symmetric bilinear forms $B,B'$, possibly degenerate. Every Jordan isomorphism $h:J(V,B)\to J(V',B')$ has the form $g\oplus\id_R$ for a unique isometry $g:(V,B)\to(V',B')$, and every isometry gives such an isomorphism. Every derivation of $J(V,B)$ has the form $X\oplus0$ for a unique $X\in\mathfrak o(V,B)(R)$, and every such $X$ gives a derivation. In particular
\[
O(V,B)(R)\cong\Aut_{\Jord_R}J(V,B),\qquad\mathfrak o(V,B)(R)\cong\Der_RJ(V,B).
\]
\end{lemma}

\begin{proof}
Over a field and for nondegenerate $B$ this is standard \cite{Jacobson,KMRT}; the following argument needs neither hypothesis.
An isomorphism $h$ maps the unit to the unit, since $h(1)\circ h(y)=h(y)$ for all $y$ and units are unique. Every $x=(v,r)\in J(V,B)$ satisfies
\[
x^2-T(x)x+N(x)1=0,\qquad T(v,r)=2r,\quad N(v,r)=r^2-B(v,v),
\]
since $x^2=(2rv,\,r^2+B(v,v))$. Applying $h$ shows $y^2-T(h^{-1}y)\,y\in R1$ for every $y\in J(V',B')$. For a basis vector $e'$ of $V'$ one has $e'^2=B'(e',e')1$, so $T(h^{-1}e')e'\in V'\cap R1=0$, and $T(h^{-1}e')=0$ because $e'$ is a basis vector. Thus $T\circ h^{-1}$ vanishes on $V'$ and takes the value $2$ at $1$, so it is the linear form $T'$ of $J(V',B')$, and $h^{-1}(V')\subseteq\ker T=V$. The same argument for $h^{-1}$ gives $h(V)\subseteq V'$, so $h=g\oplus\id_R$ with $g:V\to V'$ bijective. The identity $h(v^2)=h(v)^2$ reads $B(v,v)=B'(gv,gv)$, and polarization gives that $g$ is an isometry. Conversely, for an isometry $g$,
\[
(g\oplus\id)\bigl((v,r)\circ(w,s)\bigr)=(rgw+sgv,\,rs+B(v,w))=(gv,r)\circ(gw,s).
\]
For a derivation $d$, $d(1)=d(1\circ1)=2d(1)$ gives $d(1)=0$. Applying $d$ to $v^2=B(v,v)1$ gives $v\circ d(v)=0$. Write $d(v)=(Xv,\lambda(v))$ with $X\in\operatorname{End}_R(V)$ and $\lambda$ linear. Then $v\circ d(v)=(\lambda(v)v,\,B(v,Xv))=0$, so $\lambda(e)e=0$ and hence $\lambda(e)=0$ for every basis vector $e$, that is $\lambda=0$, and $B(v,Xv)=0$. Since also $d(r1)=0$, one has $d=X\oplus0$, and polarizing $B(v,Xv)=0$ gives $X\in\mathfrak o(V,B)(R)$. Conversely, for $X\in\mathfrak o(V,B)(R)$ and $d=X\oplus0$,
\begin{align*}
d(v,r)\circ(w,s)+(v,r)\circ d(w,s)&=(sXv+rXw,\,B(Xv,w)+B(v,Xw))\\
&=(rXw+sXv,\,0)=d\bigl((v,r)\circ(w,s)\bigr).
\end{align*}
Uniqueness is clear, since $g$ and $X$ are restrictions to $V$.
\end{proof}

\begin{proposition}[Spin-factor diagram groups]\label{prop:spin-diagram-group}
Let $F$ be the spin-factor diagram of $(V,B,W)$ over $R\in\CAlg_{\D}$. For every commutative $R$-algebra $S$, the assignments $g\mapsto g\oplus\id_S$ and $X\mapsto X\oplus0$, followed by the inverse of terminal evaluation, give isomorphisms
\[
\operatorname{Stab}_{O(V,B)(S)}(W)\xrightarrow{\ \sim\ }G_F(S),\qquad
\operatorname{Stab}_{\mathfrak o(V,B)(S)}(W)\xrightarrow{\ \sim\ }\mathfrak g_F(S),
\]
natural in $S$. Thus the diagram group scheme of $F$ is the closed subgroup scheme of the orthogonal group scheme $O(V,B)$ stabilizing every $W_i$, and $\mathfrak g_F$ is its Lie algebra.
\end{proposition}

\begin{proof}
Put $A_i=S1\oplus W_{i,S}$, the image of the injective terminal map at $i$ (\hyperref[lem:spin-diagram]{Lemma~\ref*{lem:spin-diagram}}), so that $A_i\cap V_S=W_{i,S}$. By \hyperref[prop:terminal-determination]{Proposition~\ref*{prop:terminal-determination}} and \hyperref[lem:spin-aut]{Lemma~\ref*{lem:spin-aut}}, applied over $S$ to the finite free module $V_S$, the group $G_F(S)$ is the group of $g\oplus\id$ with $g\in O(V,B)(S)$ preserving every $A_i$, that is, with $g(W_{i,S})=W_{i,S}$. By \hyperref[prop:gF-functor]{Proposition~\ref*{prop:gF-functor}} and \hyperref[lem:spin-aut]{Lemma~\ref*{lem:spin-aut}}, $\mathfrak g_F(S)$ is the set of $X\oplus0$ with $X\in\mathfrak o(V,B)(S)$ preserving every $A_i$, that is, with $X(W_{i,S})\subseteq W_{i,S}$. Naturality is clear. For the last sentence, $O(V,B)$ is a closed subgroup scheme of $\mathrm{GL}(V)$, $V$ being finite free, and for a direct summand $W_i$ with complement $W_i'$ the conditions $g(W_i)\subseteq W_i$ and $g^{-1}(W_i)\subseteq W_i$ are the vanishing of the $W_i\to W_i'$ blocks of $g$ and $g^{-1}$, which are closed conditions. The Lie algebra statement is the argument of \hyperref[prop:representable]{Proposition~\ref*{prop:representable}(b)} applied to these equations.
\end{proof}

\begin{proposition}[Isomorphisms of spin-factor diagrams]\label{prop:spin-groupoid}
Let $F=F_{V,B,W}$ and $F'=F_{V',B',W'}$ be spin-factor diagrams over $R\in\CAlg_{\D}$ indexed by the same poset $\mathcal P$. Every isomorphism of diagrams $F\to F'$ has terminal component $g\oplus\id_R$ for a unique isometry $g:(V,B)\to(V',B')$ with $g(W_i)=W'_i$ for every $i$, and every such isometry arises. So $(V,B,W)\mapsto F_{V,B,W}$ is an equivalence from configurations of direct summands in finite free modules with symmetric bilinear forms, with isometries, onto spin-factor diagrams, with isomorphisms of diagrams.
\end{proposition}

\begin{proof}
An isomorphism $\theta:F\to F'$ satisfies $\theta_+\nu_i=\nu'_i\theta_i$, so $\theta_+$ maps $A_i=R1\oplus W_i$ onto $A'_i=R1\oplus W'_i$ and determines $\theta_i$, the terminal maps being injective. By \hyperref[lem:spin-aut]{Lemma~\ref*{lem:spin-aut}}, $\theta_+=g\oplus\id$ with $g$ an isometry, and $g(W_i)=g(A_i\cap V)=A'_i\cap V'=W'_i$. Conversely such $g$ gives $\theta_+=g\oplus\id$ mapping each $A_i$ onto $A'_i$, and $\theta_i=\nu_i'^{-1}\theta_+\nu_i$ is natural by the argument of \hyperref[prop:terminal-determination]{Proposition~\ref*{prop:terminal-determination}}.
\end{proof}

\begin{example}[Configurations of submodules]\label{ex:spin-configurations}
\hyperref[prop:spin-diagram-group]{Proposition~\ref*{prop:spin-diagram-group}} applies to any finite poset of direct summands of a finite free $R$-module $V$: a set of lines spanned by unimodular vectors, a flag, the members of an orthogonal decomposition, or an arbitrary incidence pattern among them, for any symmetric bilinear form on $V$ and any $R\in\CAlg_{\D}$, definite or not, degenerate or not. Over every commutative $R$-algebra the diagram group is the subgroup of the orthogonal group preserving each member of the configuration, and the compatible derivations form the corresponding subalgebra of the orthogonal Lie algebra. Because the arrows are labeled, the diagram group does not permute the members. Permutations are recorded by the shape-twisted group of \hyperref[def:shape-twisted]{Definition~\ref*{def:shape-twisted}}, as in \hyperref[ex:spin-wreath]{Example~\ref*{ex:spin-wreath}}.
\end{example}

\begin{proof}
Each listed configuration is a family $(W_i)_{i\in \mathcal P}$ of direct summands ordered by inclusion, which is the input of \hyperref[def:spin-diagram]{Definition~\ref*{def:spin-diagram}}. A line $Rv$ is a direct summand when $v$ is unimodular. The conclusion is \hyperref[prop:spin-diagram-group]{Proposition~\ref*{prop:spin-diagram-group}}.
\end{proof}

\begin{example}[Isometric pieces and wreath products]\label{ex:spin-wreath}
Let $U$ be a finite free $R$-module with a symmetric bilinear form $q$, let $k\ge1$, let $V=U^k$ with $B=q\perp\dots\perp q$, and let $W_1,\dots,W_k$ be the $k$ copies of $U$, indexed by the discrete poset $\mathcal P=\{1,\dots,k\}$. Then for every commutative $R$-algebra $S$
\[
G_F(S)\cong O(U,q)(S)^k,\qquad
\widetilde G_F(S)\cong O(U,q)(S)\wr S_k=O(U,q)(S)^k\rtimes S_k.
\]
\end{example}

\begin{proof}
Here $\Aut(\mathcal P^+,+)=S_k$. By \hyperref[prop:shape-twisted]{Propositions~\ref*{prop:shape-twisted}} and~\ref{prop:spin-diagram-group} with \hyperref[lem:spin-aut]{Lemma~\ref*{lem:spin-aut}}, $\widetilde G_F(S)$ is the group of pairs $(u,g)$ with $u\in S_k$ and $g\in O(V,B)(S)$ such that $g(W_{i,S})=W_{u(i),S}$. Since $V_S=\bigoplus_iW_{i,S}$, such a $g$ is a block permutation matrix whose block from the $i$-th to the $u(i)$-th copy is an isometry $g_i$ of $(U_S,q)$, and every $u$ and every tuple $(g_i)$ occur. Multiplying pairs gives the wreath product, and $u=\id$ gives $G_F(S)$.
\end{proof}

\begin{corollary}[Orthogonal flags]\label{cor:spin-flag}
In \hyperref[def:spin-diagram]{Definition~\ref*{def:spin-diagram}} let $\mathcal P=\{0<1<\dots<k\}$ be a chain, put $W_{-1}=0$ and $W_{k+1}=V$, and assume that $B|_{W_j}$ is nonsingular for $0\le j\le k$, meaning that $w\mapsto B(w,\cdot)$ identifies $W_j$ with its dual. Put $U_j=W_j\cap W_{j-1}^{\perp}$ for $0\le j\le k+1$. Then $V=U_0\perp U_1\perp\dots\perp U_{k+1}$, and for every commutative $R$-algebra $S$ restriction to the $U_j$ gives isomorphisms
\[
G_F(S)\cong\prod_{j=0}^{k+1}O(U_j,B)(S),\qquad
\mathfrak g_F(S)\cong\bigoplus_{j=0}^{k+1}\mathfrak o(U_j,B)(S).
\]
Two such flag diagrams over $R$ of the same length are isomorphic if and only if their pieces $U_j$ and $U'_j$ are isometric for every $j$.
\end{corollary}

\begin{proof}
If $B|_W$ is nonsingular, every $v\in V$ has a unique $w\in W$ with $B(v,\cdot)|_W=B(w,\cdot)|_W$, so $V=W\oplus W^\perp$, and the same holds inside any submodule containing $W$. Applied to $W_{j-1}\subseteq W_j$ this gives $W_j=W_{j-1}\perp U_j$, and induction gives the orthogonal decomposition. Nonsingularity and the decomposition are preserved by base change. An orthogonal $g$ preserving $W_{j-1}$ and $W_j$ preserves $W_{j-1}^\perp$, hence $U_j$. Conversely an element preserving every $U_j$ preserves every $W_j=U_0\perp\dots\perp U_j$. The same argument applies to $X\in\mathfrak o$, using $B(Xu,w)=-B(u,Xw)$, and \hyperref[prop:spin-diagram-group]{Proposition~\ref*{prop:spin-diagram-group}} gives the isomorphisms. For the last statement, by \hyperref[prop:spin-groupoid]{Proposition~\ref*{prop:spin-groupoid}} an isomorphism of diagrams is an isometry $g$ with $g(W_j)=W'_j$, and as above such $g$ maps $U_j$ onto $U'_j$. Conversely isometries $U_j\to U'_j$ add up to such a $g$.
\end{proof}

\begin{lemma}[Two-by-two Hermitian matrices]\label{lem:H2-spin}
Let $R\in\CAlg_{\D}$ and $a,b,c\in R$. Let $C_0=R$, $C_1$, $C_2$, $C_3=\Oo_R(a,b,c)$ be the successive Cayley--Dickson doublings of \hyperref[ex:CD]{Definition~\ref*{ex:CD}}, with conjugation $x\mapsto\bar x$, norm $N$ and polar form $n(x,y)=\tfrac12(x\bar y+y\bar x)$. For $C=C_k$, the map
\[
\begin{pmatrix}\rho+\alpha&x\\ \bar x&\rho-\alpha\end{pmatrix}\longmapsto\bigl((\alpha,x),\rho\bigr)
\]
is an isomorphism from $H_2(C)$, with $X\circ Y=\tfrac12(XY+YX)$, onto the spin factor $J(R\oplus C,B_C)$ with $B_C\big((\alpha,x),(\beta,y)\big)=\alpha\beta+n(x,y)$. It is compatible with the inclusions $C_k\subseteq C_l$, and $n(x,x)=N(x)$ is diagonal with the coefficients of \hyperref[lem:norm-coefficients]{Lemma~\ref*{lem:norm-coefficients}}.
\end{lemma}

\begin{proof}
In a Cayley--Dickson algebra the conjugation is an involutive anti-automorphism, $t(x)=x+\bar x$ lies in $R$, $t(xy)=t(yx)$, and $x\bar x=N(x)1$ \cite{GPRBook,McCrimmon}. These are polynomial identities in the coordinates and in $a,b,c$, so as in the proof of \hyperref[prop:CD-jordan]{Proposition~\ref*{prop:CD-jordan}} they hold for arbitrary parameters, including zero divisors, once they hold for universal parameters. In particular $n(x,y)=\tfrac12t(x\bar y)\in R$. Since $2$ is invertible, the self-conjugate elements are the scalars, so a Hermitian matrix has the displayed form, uniquely. Write $v$ and $w$ for the traceless matrices with entries $(\alpha,x)$ and $(\beta,y)$. The diagonal entries of $\tfrac12(vw+wv)$ are $\alpha\beta+\tfrac12t(x\bar y)$ and $\alpha\beta+\tfrac12t(\bar xy)$, which agree because $t(\bar xy)=t(y\bar x)=t(\overline{x\bar y})=t(x\bar y)$. The off-diagonal entries are $\tfrac12(\alpha y-x\beta+\beta x-y\alpha)=0$ because $\alpha,\beta$ are central scalars. Hence $v\circ w=B_C(v,w)I$, and $I$ is the unit, which is the product of \hyperref[ex:spin]{Example~\ref*{ex:spin}}. Compatibility with $C_k\subseteq C_l$ is clear, and $n(x,x)=\tfrac12t(x\bar x)=N(x)$.
\end{proof}

\begin{example}[The two-by-two Cayley--Dickson chain]\label{ex:H2-chain}
Let $a,b,c\in\D$ and let $F$ be the four-node chain
\[
H_2(C_0)\subset H_2(C_1)\subset H_2(C_2)\subset H_2(C_3)
\]
of \hyperref[lem:H2-spin]{Lemma~\ref*{lem:H2-spin}}, with terminal node $H_2(C_3)$. Then $F$ is isomorphic, via \hyperref[lem:H2-spin]{Lemma~\ref*{lem:H2-spin}}, to the spin-factor diagram of $V=\D\oplus C_3$, $B=B_{C_3}$ and the flag $W_k=\D\oplus C_k$ for $k=0,1,2$. If $a,b,c\in\D^\times$, then for every commutative $\D$-algebra $S$
\[
G_F(S)\cong O(\langle1,1\rangle)(S)\times\mu_2(S)\times O(N_{C_1})(S)\times O(N_{C_2})(S),
\]
\[
\mathfrak g_F(S)\cong\mathfrak o(\langle1,1\rangle)(S)\oplus\mathfrak o(N_{C_1})(S)\oplus\mathfrak o(N_{C_2})(S),
\]
where $\langle1,1\rangle$ is the form $\alpha\beta+x_0y_0$ on $\D^2$, $N_{C_k}$ denotes the norm form of $C_k$, and $\mu_2(S)=\{\lambda\in S:\lambda^2=1\}$. The chains for unit parameters $(a,b,c)$ and $(a',b',c')$ are isomorphic over $S$ if and only if $\langle-a\rangle\cong\langle-a'\rangle$, $-b\,N_{C_1}\cong-b'N_{C'_1}$ and $-c\,N_{C_2}\cong-c'N_{C'_2}$ over $S$. For example, over $\D$ the chains for $(-1,-2,-1)$ and $(-2,-1,-1)$ have isomorphic terminal algebras but are not isomorphic as diagrams.
\end{example}

\begin{proof}
The first statement is \hyperref[lem:H2-spin]{Lemma~\ref*{lem:H2-spin}}. By \hyperref[lem:norm-coefficients]{Lemma~\ref*{lem:norm-coefficients}}, $B$ is diagonal in the standard basis with coefficients $1$ on $\D\oplus\D1$ and the remaining norm coefficients, all units when $a,b,c$ are units, so each $B|_{W_k}$ is nonsingular. The pieces of \hyperref[cor:spin-flag]{Corollary~\ref*{cor:spin-flag}} are $U_0=W_0$ with form $\langle1,1\rangle$; $U_1=\D e_a$ with form $\langle-a\rangle$; $U_2=C_1e_b$ with form $-b\,N_{C_1}$; and $U_3=C_2e_c$ with form $-c\,N_{C_2}$, by the doubling formula $N(p+qe_\gamma)=N(p)-\gamma N(q)$ from the proof of \hyperref[lem:norm-coefficients]{Lemma~\ref*{lem:norm-coefficients}}. Scaling a form by a unit does not change its orthogonal group or Lie algebra. Since $a$ is a unit, $O(\langle-a\rangle)(S)=\{\lambda:\lambda^2=1\}=\mu_2(S)$ and $\mathfrak o(\langle-a\rangle)(S)=0$. \hyperref[cor:spin-flag]{Corollary~\ref*{cor:spin-flag}} gives the group, the Lie algebra and the isomorphism criterion, the piece $U_0$ being the same for all parameters. In the example the diagonal coefficients of the two terminal forms are $1;1,1,2,2,1,1,2,2$ and $1;1,2,1,2,1,2,1,2$, so a permutation of the basis is an isometry and the terminal algebras are isomorphic by \hyperref[lem:spin-aut]{Lemma~\ref*{lem:spin-aut}}. The pieces $\langle1\rangle$ and $\langle2\rangle$ are not isometric over $\D$, since $2\lambda^2=1$ has no solution in $\D$.
\end{proof}

\begin{remark}[The corner of the exceptional algebra]\label{rem:corner-spin}
For $a=b=c=-1$ and $S=\R$, the terminal node $H_2(C_3)=H_2(\Oo)$ of \hyperref[ex:H2-chain]{Example~\ref*{ex:H2-chain}} is the corner $A$ of \hyperref[thm:TDV]{Theorem~\ref*{thm:TDV}(a)}, and its automorphism group is $O(9)$ by \hyperref[lem:spin-aut]{Lemma~\ref*{lem:spin-aut}}. The stabilizer $\operatorname{Spin}(9)$ of \hyperref[thm:TDV]{Theorem~\ref*{thm:TDV}(a)} acts on $A$ through a connected subgroup of $SO(9)\subset O(9)$. Replacing the exceptional terminal algebra $H_3(\Oo)$ of \hyperref[sec:exceptional]{Section~\ref*{sec:exceptional}} by its corner $H_2(\Oo)$ turns a stabilizer problem in $F_4$ into one in an orthogonal group, and the diagram group of the two-by-two chain is the block group $O(2)\times O(1)\times O(2)\times O(4)$.
\end{remark}

\begin{proof}
By \hyperref[lem:H2-spin]{Lemma~\ref*{lem:H2-spin}}, $H_2(\Oo)\cong J(\R^9,B)$ with $B$ positive definite, and \hyperref[lem:spin-aut]{Lemma~\ref*{lem:spin-aut}} gives $\Aut=O(\R^9,B)\cong O(9)$. The image of the connected group $\operatorname{Spin}(9)$ in $O(9)$ is connected, hence lies in $SO(9)$. The block group is \hyperref[ex:H2-chain]{Example~\ref*{ex:H2-chain}} with $N_{C_1}$ and $N_{C_2}$ the standard Euclidean forms of ranks two and four.
\end{proof}

\begin{theorem}[Dyadic points of definite spin-factor diagrams]\label{thm:spin-dyadic}
Let $V$ be a finite free $\D$-module of rank $n\ge1$ and $B$ a symmetric bilinear form on $V$ that is positive definite on $V\otimes\R$.
\begin{enumerate}[label=(\alph*)]
\item $O(V,B)(\D)$ is finite if and only if $B\otimes\Q_2$ is anisotropic.
\item For every spin-factor diagram on $(V,B,W)$, the group $G_F(\D)$ is finite if and only if the group $\operatorname{Stab}_{O(V,B)}(W)(\Q_2)$ is compact. In particular it is finite when $B\otimes\Q_2$ is anisotropic.
\item If $B\otimes\Q_2$ is isotropic, the one-dot family $J(V,B)$ has infinite $G_F(\D)$, and the image of $G_F(\D)$ in the compact group $G_F(\R)=O(V\otimes\R,B)$ is not discrete.
\item For a flag as in \hyperref[cor:spin-flag]{Corollary~\ref*{cor:spin-flag}} over $\D$, $G_F(\D)$ is finite if and only if every nonzero $U_j\otimes\Q_2$ is anisotropic.
\end{enumerate}
\end{theorem}

\begin{proof}
The \emph{if} directions of (a), of the last sentence of (b) and of (d) are also instances of \hyperref[prop:positive-form]{Proposition~\ref*{prop:positive-form}(c)}, applied to $V$, respectively to $U_j$, with $\beta=B$.

The form $B$ is positive definite over $\R$, hence nondegenerate and anisotropic, so $O(V,B)(\R)$ is compact. By \hyperref[prop:spin-diagram-group]{Proposition~\ref*{prop:spin-diagram-group}}, $G_F=\operatorname{Stab}_{O(V,B)}(W)$, and $G_F(\R)$ is a closed subgroup of $O(V,B)(\R)$, hence compact. The nodes $W_i\oplus\D$ are free, since direct summands of finite free modules over the principal ideal domain $\D$ are free. Likewise $G_F(\Q_2)$ is a closed subgroup of $O(V,B)(\Q_2)$, so it is compact when $B\otimes\Q_2$ is anisotropic, by \hyperref[lem:anisotropic]{Lemma~\ref*{lem:anisotropic}}. \hyperref[prop:finite-iff-compact]{Proposition~\ref*{prop:finite-iff-compact}} gives (b), and (a) is the one-dot case of (b) together with \hyperref[lem:anisotropic]{Lemma~\ref*{lem:anisotropic}}. Part (c) is \hyperref[prop:finite-iff-compact]{Proposition~\ref*{prop:finite-iff-compact}} for the one-dot family. For (d), \hyperref[cor:spin-flag]{Corollary~\ref*{cor:spin-flag}} gives $G_F(\Q_2)\cong\prod_jO(U_j,B)(\Q_2)$. Each $U_j$ is a direct summand of $V$, hence free over the principal ideal domain $\D$, and positive definite. The factors with $U_j=0$ are trivial, and by \hyperref[lem:anisotropic]{Lemma~\ref*{lem:anisotropic}} the others are compact exactly when $U_j\otimes\Q_2$ is anisotropic.
\end{proof}

\begin{example}[Sums of squares]\label{ex:sums-of-squares}
Let $V=\D^n$ with $B(x,y)=\sum_ix_iy_i$.
\begin{enumerate}[label=(\alph*)]
\item $B\otimes\Q_2$ is anisotropic exactly when $n\le4$.
\item For $n\le3$ the vectors of $\D^n$ with $B(x,x)=1$ are $\pm e_i$. For $n=4$ they are $\pm e_i$ and $(\pm\tfrac12,\pm\tfrac12,\pm\tfrac12,\pm\tfrac12)$, which are the short roots of the root system of type $F_4$ in the coordinates of \cite[Plate~VIII]{Bourbaki}; scaled by $2$, they are the vertices of the standard $24$-cell \cite[Example~1.26]{Heckman}.
\item For $n\le3$, $O(V,B)(\D)$ is the hyperoctahedral group of signed permutation matrices, the Weyl group $W(B_n)$ of type $B_n$ (for $n=1$ the group $\{\pm1\}$). For $n=4$ it is the Weyl group $W(F_4)$. For $n\ge5$ it is infinite.
\item For $n=4$ and $v=(\tfrac12,\tfrac12,\tfrac12,\tfrac12)$, the line $\D v=\D(1,1,1,1)$ is a direct summand of $\D^4$, and the spin-factor diagram $J(\D v,B)\hookrightarrow J(\D^4,B)$ has $G_F(\D)\cong\{\pm1\}\times W$, where $W$ is the stabilizer of $v$ in $W(F_4)$, the reflection group of type $B_3$ of the roots orthogonal to $v$.
\item For $a=b=c=-1$, the two-by-two chain of \hyperref[ex:H2-chain]{Example~\ref*{ex:H2-chain}} has $G_F(\D)\cong W(B_2)\times\{\pm1\}\times W(B_2)\times W(F_4)$, a finite group, whereas its terminal node alone has infinite automorphism group $O(\D^9,B)(\D)$.
\item For the spin-factor diagram $J(\D^4,B)\hookrightarrow J(\D^5,B)$ induced by the coordinate inclusion, $G_F(\D)\cong W(F_4)\times\{\pm1\}$. This group is finite, so it is its own unique maximal finite subgroup in the sense of \hyperref[def:maximal-finite-type]{Definition~\ref*{def:maximal-finite-type}}, although $O(\D^5,B)(\D)$ is infinite.
\end{enumerate}
Numerically, the groups in (c) have orders $2^nn!$ for $n\le3$ and $1152$ for $n=4$; the group in (d) has order $96$; the group in (e) has order $8\cdot2\cdot8\cdot1152=147456$; and the group in (f) has order $2304$. The script \texttt{spin.py} of \hyperref[app:code]{Appendix~\ref*{app:code}} enumerates the unit vectors with denominators dividing $8$ (all of them, by (b)) and the resulting groups for $n\le4$, the stabilizer in (d), and the element of infinite order used in the proof of (c).
\end{example}

\begin{proof}
For (a), suppose $\sum_{i\le4}x_i^2=0$ with $x\in\Q_2^4$ nonzero, scaled so that all $x_i$ are $2$-adic integers and at least one is a unit. Squares of units are $\equiv1\pmod 8$ and squares of nonunits are $\equiv0\pmod4$, so the number $u$ of unit coordinates satisfies $u\equiv0\pmod4$, hence $u=4$, and then the sum is $\equiv4\pmod8$, a contradiction. For $n\ge5$, $-7\equiv1\pmod8$ is a square in $\Q_2$ by Hensel's lemma, and $(1,1,1,2,\sqrt{-7},0,\dots)$ is isotropic. Alternatively every form of rank at least five over $\Q_2$ is isotropic \cite[Ch.~IV, Theorem~6]{Serre}.

For (b), write $x=m/2^k$ with $m\in\Z^n$ and $\sum m_i^2=4^k$, $k\ge1$. The same congruences show that the number of odd $m_i$ is $0$ or $4$. If it is $0$, divide by $2$. If it is $4$, then $n=4$ and $4^k\equiv4\pmod8$, so $k=1$ and $m=(\pm1,\pm1,\pm1,\pm1)$. Hence the unit vectors are as stated. These are the short roots of $F_4$ in \cite[Plate~VIII]{Bourbaki}; scaled by $2$, they are the vertices $\pm2e_i$ and $(\pm1,\pm1,\pm1,\pm1)$ of the standard $24$-cell \cite[Example~1.26]{Heckman}.

For (c), the columns of $g\in O(V,B)(\D)$ are orthonormal unit vectors. For $n\le3$ these are signed standard vectors. For $n=4$, $g$ permutes the short roots of $F_4$. Every long root $\pm e_i\pm e_j$ is a sum of two orthogonal short roots, and every such sum is an integer vector of norm $2$, hence a long root; so $g$ preserves the root system. Conversely, the automorphism group of the $F_4$ root system is $W(F_4)$, of order $1152$ \cite[Plate~VIII]{Bourbaki}. It is generated by orthogonal reflections, so it consists of orthogonal maps, which send each $e_i$ to a short root and therefore have dyadic entries. Hence $O(V,B)(\D)=W(F_4)$. For $n\ge5$, \hyperref[thm:spin-dyadic]{Theorem~\ref*{thm:spin-dyadic}(a)} and part (a) give infiniteness. Explicitly, for $w=(1,1,1,1,0,\dots)$ and $w'=(1,1,1,0,1,0,\dots)$ the reflections $s_w(x)=x-\tfrac12B(x,w)w$ and $s_{w'}$ have dyadic entries, and $s_ws_{w'}$ acts on $\operatorname{span}(w,w')$ by a rotation through $2\theta$ with $\cos\theta=\tfrac34$. Since $2\cos2\theta=\tfrac14$ is not an algebraic integer, $e^{2i\theta}$ is not a root of unity, so $s_ws_{w'}$ has infinite order.

For (d), $(1,1,1,1),e_2,e_3,e_4$ is a basis of $\D^4$, so $\D v$ is a direct summand. \hyperref[prop:spin-diagram-group]{Proposition~\ref*{prop:spin-diagram-group}} identifies the diagram group with $\{g\in W(F_4):gv=\pm v\}$, since an orthogonal $g$ with $g(\D v)=\D v$ has $gv=\lambda v$ with $\lambda^2=1$. As $-1\in W(F_4)$, this is $\{\pm1\}\times\operatorname{Stab}(v)$. The stabilizer of a vector in a finite reflection group is generated by the reflections fixing it \cite[Ch.~V, Section~3.3, Proposition~2]{Bourbaki}. The roots orthogonal to $v$ are the $12$ roots $e_i-e_j$ and the $6$ short roots with two coordinates $+\tfrac12$ and two $-\tfrac12$, forming a root system of type $B_3$.

For (e), \hyperref[ex:H2-chain]{Example~\ref*{ex:H2-chain}} gives the four factors $O(\langle1,1\rangle)$, $\mu_2$, $O(N_{C_1})$ and $O(N_{C_2})$, which for $a=b=c=-1$ are the orthogonal groups of the sums of $2$, $1$, $2$ and $4$ squares, and (c) identifies their $\D$-points. The terminal node is the sum of $9$ squares by \hyperref[lem:H2-spin]{Lemma~\ref*{lem:H2-spin}}, so (c) gives an infinite group.

For (f), \hyperref[cor:spin-flag]{Corollary~\ref*{cor:spin-flag}} with $W_0=\D^4$ gives the pieces $U_0=\D^4$ and $U_1=\D e_5$, so $G_F(\D)\cong O_4(\D)\times O_1(\D)=W(F_4)\times\{\pm1\}$ by (c); $O(\D^5,B)(\D)$ is infinite by (c).

The orders are $|W(B_n)|=2^nn!$ and $|W(F_4)|=1152$; $W(F_4)$ is transitive on the $24$ short roots, so $|\operatorname{Stab}(v)|=1152/24=48$, which is also $|W(B_3)|$.
\end{proof}

\subsection{Forms of spin-factor diagrams}

\begin{remark}[Why specialize to fields]\label{rem:why-fields}
Let $R\in\CAlg_{\D}$ and let $F=F_{V,B,W}$ be a spin-factor diagram over $R$. By \hyperref[prop:forms-torsors]{Proposition~\ref*{prop:forms-torsors}} the $R$-forms of $F$ correspond to $H^1_{\mathrm{\acute et}}(R,G_F)$ with $G_F=\operatorname{Stab}_{O(V,B)}(W)$. Their modules are finite projective but need not be free, so a form need not be a spin-factor diagram in the sense of \hyperref[def:spin-diagram]{Definition~\ref*{def:spin-diagram}}, and the standard invariants of nonsingular symmetric bilinear forms, such as signature, discriminant and Hasse invariants, are developed, and classify forms, over fields. Base change along ring maps $R\to k$ to fields gives invariants of $R$-forms, so the rest of this subsection works over a field, where for $\R$, finite fields, $\Q_p$ and $\Q$ the classification is given by finitely many standard invariants.
\end{remark}

\begin{proof}
The first statement is \hyperref[prop:forms-torsors]{Proposition~\ref*{prop:forms-torsors}} with \hyperref[prop:spin-diagram-group]{Proposition~\ref*{prop:spin-diagram-group}}. The module descended from a finite free module is finite projective \cite[Exp.~VIII]{SGA1}. Base change of descent data along $R\to k$ is again descent data, and the last statement is \hyperref[prop:spin-forms]{Proposition~\ref*{prop:spin-forms}}.
\end{proof}

\begin{proposition}[Forms of spin-factor diagrams over a field]\label{prop:spin-forms}
Let $k\in\CAlg_{\D}$ be a field and $F=F_{V,B,W}$ a spin-factor diagram over $k$ (\hyperref[def:spin-diagram]{Definition~\ref*{def:spin-diagram}}).
\begin{enumerate}[label=(\alph*)]
\item Every $k$-form of $F$ is isomorphic to a spin-factor diagram $F_{V',B',W'}$ over $k$ whose configuration becomes isometric to $(V,B,W)$ over $k^{\mathrm s}$, and two such diagrams are isomorphic exactly when their configurations are isometric. The isomorphism classes of $k$-forms are in bijection with $H^1(k,G_F)$ by \hyperref[prop:forms-torsors]{Proposition~\ref*{prop:forms-torsors}}, where $G_F=\operatorname{Stab}_{O(V,B)}(W)$ as in \hyperref[prop:spin-diagram-group]{Proposition~\ref*{prop:spin-diagram-group}}.
\item If $W=(W_0\subset\dots\subset W_m)$ is a flag with $B|_{W_j}$ nonsingular for $0\le j\le m$ and $B$ nonsingular on $V$, with pieces $U_0,\dots,U_{m+1}$ as in \hyperref[cor:spin-flag]{Corollary~\ref*{cor:spin-flag}}, the $k$-forms of $F$ correspond to tuples $(U'_j,B'_j)_{0\le j\le m+1}$ of isometry classes of nonsingular symmetric bilinear spaces over $k$ with $\dim U'_j=\dim U_j$, and $H^1(k,G_F)=\prod_jH^1(k,O(U_j,B))$.
\item Consequently the forms of such a flag diagram are classified by the standard invariants of the pieces $(U'_j,B'_j)$: over $\R$ by their signatures; over a finite field by their discriminants; over $\Q_p$ by their discriminants and Hasse invariants; and over $\Q$ by their discriminants, their Hasse invariants at all primes and their signatures.
\end{enumerate}
\end{proposition}

\begin{proof}
For (a), by \hyperref[prop:spin-diagram-group]{Propositions~\ref*{prop:spin-diagram-group}} and~\ref{prop:spin-groupoid} every automorphism of $F\otimes k^{\mathrm s}$ is $g\oplus\id$ with $g$ an isometry of $V\otimes k^{\mathrm s}$ preserving $W\otimes k^{\mathrm s}$. By \hyperref[prop:forms-torsors]{Proposition~\ref*{prop:forms-torsors}} a $k$-form $F'$ is obtained by descent along $k\to k^{\mathrm s}$, through a Galois action on $F\otimes k^{\mathrm s}$ twisted by a cocycle in $G_F(k^{\mathrm s})$. This action preserves the decomposition $k^{\mathrm s}1\oplus V\otimes k^{\mathrm s}$, the form and the subspaces, so its invariants are a configuration $(V',B',W')$ over $k$ with $F'\cong F_{V',B',W'}$. The isomorphism statement is \hyperref[prop:spin-groupoid]{Proposition~\ref*{prop:spin-groupoid}}, and the bijection with $H^1(k,G_F)$ is \hyperref[prop:forms-torsors]{Proposition~\ref*{prop:forms-torsors}}.

For (b), every piece $U_j$ is nonsingular, the last one $U_{m+1}=W_m^{\perp}$ because $B$ is nonsingular on $V$ and on $W_m$. Nonsingular symmetric bilinear spaces of the same dimension are isometric over $k^{\mathrm s}$, so every tuple $(U'_j,B'_j)$ of the given dimensions defines a form $F_{V',B',W'}$ with $V'=U'_0\perp\dots\perp U'_{m+1}$ and $W'_j=U'_0\perp\dots\perp U'_j$, and every form arises in this way by (a) and the orthogonal decomposition of \hyperref[cor:spin-flag]{Corollary~\ref*{cor:spin-flag}}. Two such diagrams are isomorphic exactly when the tuples are isometric piece by piece, by the same corollary, which also gives $G_F\cong\prod_jO(U_j,B)$ and hence the product formula.

For (c), these are the classifications of nonsingular symmetric bilinear forms over the respective fields: Sylvester's law of inertia over $\R$, and \cite[Ch.~IV]{Serre} over finite fields, $\Q_p$ and $\Q$, the last by the Hasse--Minkowski theorem.
\end{proof}

\begin{example}[Forms of the two-by-two Cayley--Dickson chain]\label{ex:H2-chain-forms}
Let $k\in\CAlg_{\D}$ be a field, $a,b,c\in k^\times$, and let $F$ be the chain $H_2(C_0)\subset H_2(C_1)\subset H_2(C_2)\subset H_2(C_3)$ of \hyperref[lem:H2-spin]{Lemma~\ref*{lem:H2-spin}} over $k$, as in \hyperref[ex:H2-chain]{Example~\ref*{ex:H2-chain}}. The $k$-forms of $F$ correspond to quadruples of nonsingular symmetric bilinear spaces of dimensions $2,1,2,4$, and two such chains are isomorphic exactly when their pieces $\langle1,1\rangle$, $\langle-a\rangle$, $-b\,N_{C_1}$ and $-c\,N_{C_2}$ are isometric piece by piece. For instance, the comparison of \hyperref[ex:H2-chain]{Example~\ref*{ex:H2-chain}} persists over $\Q$: the chains for $(a,b,c)=(-1,-2,-1)$ and $(-2,-1,-1)$ are not isomorphic, since their rank-one pieces $\langle1\rangle$ and $\langle2\rangle$ have different discriminants, whereas over $\R$ they are isomorphic.
\end{example}

\begin{proof}
By \hyperref[lem:H2-spin]{Lemma~\ref*{lem:H2-spin}} and the proof of \hyperref[ex:H2-chain]{Example~\ref*{ex:H2-chain}}, which only uses that $a,b,c$ are units, $F$ is a flag diagram with nonsingular members and the stated pieces. The claims are \hyperref[prop:spin-forms]{Proposition~\ref*{prop:spin-forms}(b)} and \hyperref[cor:spin-flag]{Corollary~\ref*{cor:spin-flag}}. Over $\Q$ the square classes of $1$ and $2$ differ. Over $\R$ all four pairs of pieces are positive definite of equal dimensions, hence isometric.
\end{proof}

\begin{remark}[Finiteness as a $2$-adic invariant]\label{rem:finite-2-adic}
When $G_F(\R)$ is compact, \hyperref[prop:finite-iff-compact]{Proposition~\ref*{prop:finite-iff-compact}} shows that whether $G_F(\D)$ is finite depends only on the diagram $F\otimes\Q_2$. For a flag with nonsingular members over $\D$, positive definite over $\R$, \hyperref[thm:spin-dyadic]{Theorem~\ref*{thm:spin-dyadic}(d)} and \hyperref[prop:spin-forms]{Proposition~\ref*{prop:spin-forms}(c)} make this explicit: $G_F(\D)$ is finite exactly when each nonzero piece $U_j\otimes\Q_2$ is anisotropic, which depends only on its dimension $n$, discriminant $d$ and Hasse invariant $\varepsilon$, in the conventions of \cite[Ch.~IV]{Serre}. The piece is anisotropic always for $n=1$; for $n=2$ exactly when $-d$ is not a square; for $n=3$ exactly when $\varepsilon\ne(-1,-d)$; for $n=4$ exactly when $d$ is a square and $\varepsilon\ne(-1,-1)$; and never for $n\ge5$.
\end{remark}

\begin{proof}
The first two statements are the cited results. The criterion is \cite[Ch.~IV, Section~2.2, Theorem~6]{Serre}, which states when a nondegenerate form of rank $n$ over $\Q_2$ represents $0$, read in the negative.
\end{proof}

\subsection{The genus of a lattice flag}\label{sec:genus}

\begin{remark}[Genera and masses in the literature]\label{rem:genus-literature}
Genera and masses of positive definite lattices go back to Siegel \cite{Siegel}, and the Smith--Minkowski--Siegel mass formula is in \cite{ConwaySloaneMass}. A genus is a double coset space $G(\Q)\backslash G(\mathbb A_f)/K$ of the adelic points of an algebraic group $G$ over $\Q$, for a compact open subgroup $K$ of $G(\mathbb A_f)$. Its mass is the sum of $1/|G(\Q)\cap gKg^{-1}|$ over the double cosets $G(\Q)gK$ \cite[Ch.~8]{PlatonovRapinchuk}. For groups whose arithmetic subgroups are finite, this is the setting of \cite{GrossAMF}. In that description the mass is multiplied by the index under passage to an open subgroup of finite index, and \hyperref[prop:flag-mass]{Proposition~\ref*{prop:flag-mass}} is this index formula for the diagram groups of lattice flags. A sublattice of smaller rank and its orthogonal complement are glued along a finite group \cite{Nikulin}, \cite[Ch.~4]{SPLAG}, and the local factor in \hyperref[ex:mass-two-rank]{Example~\ref*{ex:mass-two-rank}} can be read as a count of such gluings. The distribution of a sublattice and of its orthogonal complement as the discriminant grows is studied in \cite{SchmidtSublattices,AkaEinsiedlerShapira,AkaEinsiedlerWieser}. This subsection restates these facts for diagrams over $\D$.
\end{remark}

\begin{proof}
The cited sources contain the statements attributed to them. The index formula is the orbit count of the proof of \hyperref[prop:flag-mass]{Proposition~\ref*{prop:flag-mass}}, and the relation between the double coset space and the genus is \hyperref[rem:genus-class-set]{Remark~\ref*{rem:genus-class-set}}.
\end{proof}

\begin{definition}[Lattice flags and their genus]\label{def:lattice-flag}
For $R=\D$, respectively $R=\Z_p$ with $p$ odd, an \emph{$R$-lattice} in a finite-dimensional vector space $U$ over $\Q$, respectively over $\Q_p$, is a finitely generated $R$-submodule that spans $U$. A \emph{lattice flag} over $\D$ is a chain $\mathcal L=(L_1\subseteq\dots\subseteq L_m)$ of $\D$-submodules of a finitely generated torsion-free $\D$-module $L_m$, together with a symmetric bilinear form $B$ on $L_m$ whose extension to $L_{m,\R}=L_m\otimes_{\D}\R$ is positive definite. Each $L_i$ carries the restriction of $B$ and is a $\D$-lattice in $L_{i,\Q}=L_i\otimes_{\D}\Q$. Unlike the flags of \hyperref[def:spin-diagram]{Definition~\ref*{def:spin-diagram}}, the $L_i$ need not be direct summands: an inclusion may raise the rank or have finite index. Let $W_0\subsetneq\dots\subsetneq W_s=L_{m,\Q}$ be the distinct subspaces among the $L_{i,\Q}$, put $W_{-1}=0$ and $U_j=W_j\cap W_{j-1}^{\perp}$ for $0\le j\le s$, as in \hyperref[cor:spin-flag]{Corollary~\ref*{cor:spin-flag}}, and call the $\D$-lattices $P_j=L_m\cap U_j$ in $U_j$ the \emph{pieces} of $\mathcal L$. The \emph{split flag} $\mathcal L^{\mathrm{sp}}$ is the lattice flag with members $L^{\mathrm{sp}}_i=\bigoplus_{U_j\subseteq L_{i,\Q}}P_j$ and the restriction of $B$.

For a flat $\D$-algebra $S$, write $L_{i,S}=L_i\otimes_{\D}S\subseteq L_{m,S}$ and $\mathcal L_S$ for the chain of the $L_{i,S}$ with the extension of $B$. The diagram $J(\mathcal L)$ has the chain shape $1\to\dots\to m$, nodes $J(L_i,B|_{L_i})$, and arrows induced by the inclusions. For lattice flags $\mathcal L,\mathcal L'$ of the same length, an \emph{isometry} $\mathcal L_S\to\mathcal L'_S$ is an isometry $L_{m,S}\to L'_{m,S}$ carrying each $L_{i,S}$ onto $L'_{i,S}$. We write $\Aut(\mathcal L_S)$ for the group of isometries $\mathcal L_S\to\mathcal L_S$ and $\Aut(\mathcal L)=\Aut(\mathcal L_{\D})$. The \emph{genus} $\operatorname{Gen}(\mathcal L)$ is the groupoid of lattice flags $\mathcal L'$ over $\D$ of the same length such that $\mathcal L'_{\R}$ is isometric to $\mathcal L_{\R}$ and $\mathcal L'_{\Z_p}$ to $\mathcal L_{\Z_p}$ for every odd prime $p$, with isometries over $\D$ as morphisms. When $\operatorname{Gen}(\mathcal L)$ has finitely many isomorphism classes, each with finite automorphism group, its \emph{mass} is
\[
\operatorname{mass}(\mathcal L)=\sum_{[\mathcal L']}\frac{1}{|\Aut(\mathcal L')|},
\]
the sum running over the isomorphism classes of $\operatorname{Gen}(\mathcal L)$.
\end{definition}

\begin{proof}
A finitely generated torsion-free module over the principal ideal domain $\D$ is free, and so are its submodules. A $\D$-lattice $L$ in $U$ is the analogue of the lattices of \hyperref[prop:finite-lattice]{Proposition~\ref*{prop:finite-lattice}} for the places $\infty$ and $2$: in a $\D$-basis it is $\D^n$, which is discrete in $(\R\times\Q_2)^n$ by the proof of \hyperref[prop:finite-iff-compact]{Proposition~\ref*{prop:finite-iff-compact}}, and cocompact, since $\Q_2=\D+\Z_2$ and $\R=\Z+[0,1]$ make $[0,1]^n\times\Z_2^n$ surject onto the quotient. The module $P_j$ is finitely generated, and it spans $U_j$, since every vector of $L_{m,\Q}$ has a nonzero integer multiple in $L_m$. Likewise $L^{\mathrm{sp}}_i$ spans $L_{i,\Q}=\bigoplus_{U_j\subseteq L_{i,\Q}}U_j$, the sum being orthogonal, so $\mathcal L^{\mathrm{sp}}$ is a lattice flag with $L^{\mathrm{sp}}_{i,\Q}=L_{i,\Q}$. The algebras $\R$ and $\Z_p$ for odd $p$ are flat over $\D$, so the $L_{i,S}$ are submodules of $L_{m,S}$. The map $J(L_i,B|_{L_i})\to J(L_{i+1},B|_{L_{i+1}})$ that is the inclusion on $L_i$ and the identity on $\D$ preserves the product of \hyperref[ex:spin]{Example~\ref*{ex:spin}}, so $J(\mathcal L)$ is a diagram in $\Jord_{\D}$. By \hyperref[lem:spin-aut]{Lemma~\ref*{lem:spin-aut}} a Jordan isomorphism $J(\mathcal L')\to J(\mathcal L'')$ consists, node by node, of $g_i\oplus\id_{\D}$ for isometries $g_i$, and naturality along the injective arrows says that $g_m$ restricts to every $g_i$. So isomorphisms of the diagrams are exactly isometries of the flags, and $\operatorname{Gen}(\mathcal L)$ is a full subgroupoid of the groupoid of diagrams over $\D$.
\end{proof}

\begin{lemma}[The diagram group of a lattice flag]\label{lem:flag-group}
Let $\mathcal L$ be a lattice flag over $\D$ with pieces $P_j$ and split flag $\mathcal L^{\mathrm{sp}}$, and put $G=G_{J(\mathcal L)}$ and $G^{\mathrm{sp}}=G_{J(\mathcal L^{\mathrm{sp}})}$.
\begin{enumerate}[label=(\alph*)]
\item For every flat $\D$-algebra $S$, $G(S)=\Aut(\mathcal L_S)$; in particular $G(\D)=\Aut(\mathcal L)$.
\item For $k=\Q,\R$ and $k=\Q_p$ for every prime $p$, $G(k)=G^{\mathrm{sp}}(k)$ inside $\mathrm{GL}(L_{m,k})$, and restriction to the $U_j\otimes_{\Q}k$ gives $G(k)\cong\prod_{j=0}^{s}O(U_j,B)(k)$.
\item For every odd prime $p$, restriction to the pieces identifies $G^{\mathrm{sp}}(\Z_p)$ with $\prod_jO(P_j,B)(\Z_p)$, and $G(\Z_p)$ with the subgroup of elements of $\prod_jO(P_j,B)(\Z_p)$, acting on $L_{m,\Q_p}=\bigoplus_jU_j\otimes_{\Q}\Q_p$, that carry every $L_{i,\Z_p}$ onto itself.
\end{enumerate}
\end{lemma}

\begin{proof}
For (a), $J(\mathcal L)\otimes_{\D}S=J(\mathcal L_S)$, since the spin-factor product commutes with base change, and its arrows are injective because $S$ is flat. The argument of the proof of \hyperref[def:lattice-flag]{Definition~\ref*{def:lattice-flag}} over $S$ identifies its automorphisms with $\Aut(\mathcal L_S)$. For (b), $\Q$, $\R$ and $\Q_p$ are flat over $\D$, and the members $L_{i,k}$ are the subspaces $W_j\otimes_{\Q}k$. The form $B$ is positive definite on each $W_j$, hence nonsingular there, and nonsingularity is preserved by base change. So by (a) $G(k)$ is the stabilizer in $O(L_{m,k},B)$ of the chain of the $W_j\otimes_{\Q}k$, which is the group of the spin-factor diagram of \hyperref[def:spin-diagram]{Definition~\ref*{def:spin-diagram}} over $k$ for this chain (\hyperref[prop:spin-diagram-group]{Proposition~\ref*{prop:spin-diagram-group}}), and \hyperref[cor:spin-flag]{Corollary~\ref*{cor:spin-flag}} gives the product, whose last piece $W_s^{\perp}$ in $L_{m,k}$ is $0$. The same holds for $\mathcal L^{\mathrm{sp}}$, whose members span the same subspaces. For (c), flatness of $\Z_p$ over $\D$ gives $P_{j,\Z_p}=L_{m,\Z_p}\cap(U_j\otimes_{\Q}\Q_p)$ inside $L_{m,\Q_p}$. An element of $G(\Z_p)$ preserves $L_{m,\Z_p}$ and every $W_j\otimes_{\Q}\Q_p$, hence every $U_j\otimes_{\Q}\Q_p$, the orthogonal complement of $W_{j-1}\otimes_{\Q}\Q_p$ in $W_j\otimes_{\Q}\Q_p$, and hence every $P_{j,\Z_p}$; since the pieces span $L_{m,\Q_p}$, restriction is injective, and its image consists of elements carrying every $L_{i,\Z_p}$ onto itself. Conversely such an element carries $L_{m,\Z_p}$ onto itself and is an isometry, so it lies in $G(\Z_p)$. For $\mathcal L^{\mathrm{sp}}$, whose pieces are the same $P_j$ because $L^{\mathrm{sp}}_m=\bigoplus_jP_j$, every element of $\prod_jO(P_j,B)(\Z_p)$ preserves every $L^{\mathrm{sp}}_{i,\Z_p}=\bigoplus_{U_j\subseteq L_{i,\Q}}P_{j,\Z_p}$.
\end{proof}

\begin{proposition}[Rational pieces and finiteness in a genus]\label{prop:genus-aut}
Let $\mathcal L=(L_1\subseteq\dots\subseteq L_m)$ be a lattice flag over $\D$, with $W_j$ and $U_j$ as in \hyperref[def:lattice-flag]{Definition~\ref*{def:lattice-flag}}.
\begin{enumerate}[label=(\alph*)]
\item Every $\mathcal L'$ in $\operatorname{Gen}(\mathcal L)$ has $L'_{i,\Q}=L'_{i',\Q}$ exactly when $L_{i,\Q}=L_{i',\Q}$, and with $U'_j$ defined in the same way, $U'_j$ is isometric to $U_j$ over $\Q$ for every $j$.
\item The group $\Aut(\mathcal L')$ is finite for one, equivalently for every, $\mathcal L'$ in $\operatorname{Gen}(\mathcal L)$ if and only if $U_j\otimes_{\Q}\Q_2$ is anisotropic for every $j$.
\end{enumerate}
Part (b) extends \hyperref[thm:spin-dyadic]{Theorem~\ref*{thm:spin-dyadic}(d)} to members that need not be direct summands and need not be nonsingular over $\D$.
\end{proposition}

\begin{proof}
For (a), the isometry $\mathcal L_{\R}\to\mathcal L'_{\R}$ shows that $L_{i,\Q}$ and $L'_{i,\Q}$ have the same dimension for every $i$, which gives the first statement, since the members form a chain. An isometry $\mathcal L_{\Z_p}\to\mathcal L'_{\Z_p}$ carries each $W_j\otimes_{\Q}\Q_p$ onto $W'_j\otimes_{\Q}\Q_p$, hence each $U_j\otimes_{\Q}\Q_p$, an orthogonal complement inside $W_j\otimes_{\Q}\Q_p$, onto $U'_j\otimes_{\Q}\Q_p$. So $U_j$ and $U'_j$ are isometric over $\Q_p$ for every odd $p$, and over $\R$, where both are positive definite of the same dimension. Hence the ratio $\delta\in\Q^\times$ of their discriminants is a square in $\Q_v$ at every place $v\neq2$. For every $x\in\Q^\times$ the Hilbert symbol $(\delta,x)_v$ is then $1$ for $v\neq2$, hence $(\delta,x)_2=1$ by the product formula; since $\Q^\times$ is dense in $\Q_2^\times$ and the Hilbert symbol of $\Q_2$ is locally constant and nondegenerate \cite[Ch.~III]{Serre}, $\delta$ is a square in $\Q_2$, so a square at every place and hence in $\Q$. The Hasse invariants of $U_j$ and $U'_j$ agree at every place other than $2$, hence also at $2$ by the product formula. By the Hasse--Minkowski theorem \cite[Ch.~IV]{Serre}, $U_j$ is isometric to $U'_j$ over $\Q$.

For (b), by (a) the condition on the $U_j$ is the same for every $\mathcal L'$, so it suffices to treat one $\mathcal L'$, with $G=G_{J(\mathcal L')}$. The nodes of $J(\mathcal L')$ are finite free over $\D$, and $J(\mathcal L')$ determines a family by \hyperref[lem:family-from-D]{Lemma~\ref*{lem:family-from-D}}. By \hyperref[lem:flag-group]{Lemma~\ref*{lem:flag-group}(b)}, $G(\R)\cong\prod_jO(U'_j,B)(\R)$, which is compact because $B$ is positive definite, and $G(\Q_2)\cong\prod_jO(U'_j,B)(\Q_2)$, which by \hyperref[lem:anisotropic]{Lemma~\ref*{lem:anisotropic}} is compact exactly when every nonzero $U'_j\otimes_{\Q}\Q_2$ is anisotropic, the factors with $U'_j=0$ being trivial. By \hyperref[prop:finite-iff-compact]{Proposition~\ref*{prop:finite-iff-compact}}, $G(\D)$ is finite exactly when $G(\Q_2)$ is compact, and $G(\D)=\Aut(\mathcal L')$ by \hyperref[lem:flag-group]{Lemma~\ref*{lem:flag-group}(a)}. This is the argument for \hyperref[thm:spin-dyadic]{Theorem~\ref*{thm:spin-dyadic}(d)}, with \hyperref[lem:flag-group]{Lemma~\ref*{lem:flag-group}} in place of \hyperref[cor:spin-flag]{Corollary~\ref*{cor:spin-flag}}.
\end{proof}

\begin{lemma}[The genus of one lattice]\label{lem:genus-one}
Let $P$ be a finite free $\D$-module with a symmetric bilinear form $B$ such that $B\otimes\R$ is positive definite and $B\otimes\Q_2$ is anisotropic, regarded as a lattice flag of length one, whose genus and mass we write $\operatorname{Gen}(P)$ and $\operatorname{mass}(P)$. After rescaling $B$ by a power of $2$, the groupoid $\operatorname{Gen}(P)$ is equivalent to the genus of a positive definite integral lattice over $\Z$. In particular $\operatorname{Gen}(P)$ has finitely many isomorphism classes, each with finite automorphism group, and $\operatorname{mass}(P)$ is the mass of that integral genus, computed by the Smith--Minkowski--Siegel mass formula \cite{ConwaySloaneMass}.
\end{lemma}

\begin{proof}
The group $O(P,B)(\Q_2)$ is compact by \hyperref[lem:anisotropic]{Lemma~\ref*{lem:anisotropic}}, and the stabilizer of a $\Z_2$-lattice in $P_{\Q_2}$ is open in it. So a $\Z_2$-lattice has finitely many images under $O(P,B)(\Q_2)$, and their sum is a $\Z_2$-lattice $\Omega_2\subseteq P_{\Q_2}$ invariant under $O(P,B)(\Q_2)$. Rescaling $B$ by a power of $2$, which changes neither the groupoid nor the isometries, makes $B$ integral on $\Omega_2$ and on every $P_{\Z_p}$. Let $P_{\Z}\subseteq P_{\Q}$ be the $\Z$-lattice with $P_{\Z}\otimes\Z_2=\Omega_2$ and $P_{\Z}\otimes\Z_p=P_{\Z_p}$ for odd $p$. Inverting $2$ is a functor from the integral genus of $P_{\Z}$ to $\operatorname{Gen}(P)$. It is essentially surjective: for $P'$ in $\operatorname{Gen}(P)$ there is an isometry $P_{\Q}\to P'_{\Q}$ by \hyperref[prop:genus-aut]{Proposition~\ref*{prop:genus-aut}(a)}, the image of $\Omega_2$ under an isometry $P_{\Q_2}\to P'_{\Q_2}$ does not depend on that isometry, because $\Omega_2$ is invariant under $O(P,B)(\Q_2)$, and together with the $P'_{\Z_p}$ for odd $p$ it defines an integral lattice in the genus of $P_{\Z}$ whose image is $P'$. It is fully faithful for the same reason: an isometry over $\D$ carries the invariant lattice at $2$ onto the invariant lattice at $2$. Positive definite integral lattices in a genus form finitely many classes with finite automorphism groups \cite{ConwaySloaneMass}.
\end{proof}

\begin{proposition}[Mass of a lattice flag]\label{prop:flag-mass}
Let $\mathcal L$ be a lattice flag over $\D$ with every $U_j\otimes_{\Q}\Q_2$ anisotropic, with pieces $P_j$, split flag $\mathcal L^{\mathrm{sp}}$, and $G$, $G^{\mathrm{sp}}$ as in \hyperref[lem:flag-group]{Lemma~\ref*{lem:flag-group}}, and let $\Phi:\operatorname{Gen}(\mathcal L)\to\prod_j\operatorname{Gen}(P_j)$ send $\mathcal L'$ to its pieces $(L'_m\cap U'_j)_j$.
\begin{enumerate}[label=(\alph*)]
\item For every odd prime $p$, $G(\Z_p)$ is an open subgroup of the compact group $G^{\mathrm{sp}}(\Z_p)$, inside $\prod_jO(P_j,B)(\Z_p)$, so the index $[G^{\mathrm{sp}}(\Z_p):G(\Z_p)]$ is finite; it is $1$ for almost all $p$.
\item The groupoid $\operatorname{Gen}(\mathcal L)$ has finitely many isomorphism classes, each with finite automorphism group, and for every object $\mathbf T=(T_j)_j$ of $\prod_j\operatorname{Gen}(P_j)$
\[
\sum_{[\mathcal L']:\,\Phi(\mathcal L')\cong\mathbf T}\frac1{|\Aut(\mathcal L')|}=\frac{\prod_{p\neq2}[G^{\mathrm{sp}}(\Z_p):G(\Z_p)]}{\prod_j|\Aut(T_j)|},
\]
the product running over the odd primes. So $\Phi$ carries the mass of $\operatorname{Gen}(\mathcal L)$ to a constant multiple of the product of the masses of the $\operatorname{Gen}(P_j)$: the classes of the pieces are distributed independently.
\item $\operatorname{mass}(\mathcal L^{\mathrm{sp}})=\prod_j\operatorname{mass}(P_j)$ and $\operatorname{mass}(\mathcal L)=\operatorname{mass}(\mathcal L^{\mathrm{sp}})\cdot\prod_{p\neq2}[G^{\mathrm{sp}}(\Z_p):G(\Z_p)]$.
\end{enumerate}
\end{proposition}

\begin{proof}
For (a), $G^{\mathrm{sp}}(\Z_p)=\prod_jO(P_j,B)(\Z_p)$ is compact and acts continuously on every $L_{i,\Q_p}=\bigoplus_{U_j\subseteq L_{i,\Q}}U_j\otimes_{\Q}\Q_p$. By \hyperref[lem:flag-group]{Lemma~\ref*{lem:flag-group}(c)}, $G(\Z_p)$ is the intersection of the preimages of the stabilizers of the $\Z_p$-lattices $L_{i,\Z_p}$, which are open in $\mathrm{GL}(L_{i,\Q_p})$. So $G(\Z_p)$ is open, hence of finite index. The members $L_i$ and $L^{\mathrm{sp}}_i$ are $\D$-lattices in the same space $L_{i,\Q}$, so $L_{i,\Z_p}=L^{\mathrm{sp}}_{i,\Z_p}$ for all $i$ and all $p$ outside a finite set, and there $G(\Z_p)=G^{\mathrm{sp}}(\Z_p)$.

For (b), an isometry $\mathcal L_{\Z_p}\to\mathcal L'_{\Z_p}$ carries $P_{j,\Z_p}$ onto $(L'_m\cap U'_j)\otimes_{\D}\Z_p$, as in the proof of \hyperref[prop:genus-aut]{Proposition~\ref*{prop:genus-aut}(a)}, so $\Phi$ is a functor; it is faithful, since the pieces span. For an object $\mathbf T$ of the target, let $\mathcal X(\mathbf T)$ be the set of lattice flags $\mathcal L'$ in the orthogonal sum $\bigoplus_jT_{j,\Q}$ that lie in $\operatorname{Gen}(\mathcal L)$, whose subspaces $L'_{i,\Q}$ are the sums of the $T_{j,\Q}$ with $U_j\subseteq L_{i,\Q}$, and whose pieces $L'_m\cap T_{j,\Q}$ are the $T_j$. Every flag of the genus with pieces isometric to the $T_j$ is isometric to one in $\mathcal X(\mathbf T)$, by adding up isometries of the pieces. The group $\prod_j\Aut(T_j)$ acts on $\mathcal X(\mathbf T)$. Its orbits are the isomorphism classes of flags $\mathcal L'$ with $\Phi(\mathcal L')$ isomorphic to $\mathbf T$, and the stabilizer of a flag $\mathcal L'$ is $\Aut(\mathcal L')$. Hence these classes contribute $|\mathcal X(\mathbf T)|\big/\prod_j|\Aut(T_j)|$ to the mass.

A $\D$-lattice in $\bigoplus_jT_{j,\Q}$ is the same as a choice of $\Z_p$-lattices at the odd primes $p$, almost all equal to $\bigoplus_jT_{j,\Z_p}$. After fixing isometries $T_{j,\Z_p}\to P_{j,\Z_p}$, which exist because $T_j$ lies in the genus of $P_j$, a flag in $\mathcal X(\mathbf T)$ is therefore a choice, at every odd $p$, of a flag of $\Z_p$-lattices in $L_{m,\Q_p}$ isometric to $\mathcal L_{\Z_p}$, with subspaces the $W_j\otimes_{\Q}\Q_p$ and pieces the $P_{j,\Z_p}$. An isometry between two such local flags preserves the subspaces and the pieces, so it lies in $G^{\mathrm{sp}}(\Z_p)$. These local flags form the orbit of $\mathcal L_{\Z_p}$ under $G^{\mathrm{sp}}(\Z_p)$, whose stabilizer is $G(\Z_p)$ by \hyperref[lem:flag-group]{Lemma~\ref*{lem:flag-group}(c)}. Thus $|\mathcal X(\mathbf T)|=\prod_{p\neq2}[G^{\mathrm{sp}}(\Z_p):G(\Z_p)]$ for every $\mathbf T$, which gives the displayed formula. The classes of $\prod_j\operatorname{Gen}(P_j)$ are finite in number by \hyperref[lem:genus-one]{Lemma~\ref*{lem:genus-one}}, so $\operatorname{Gen}(\mathcal L)$ has finitely many classes, and their automorphism groups are finite by \hyperref[prop:genus-aut]{Proposition~\ref*{prop:genus-aut}(b)}.

For (c), summing (b) over the classes of $\prod_j\operatorname{Gen}(P_j)$ gives $\operatorname{mass}(\mathcal L)=\prod_{p\neq2}[G^{\mathrm{sp}}(\Z_p):G(\Z_p)]\cdot\prod_j\operatorname{mass}(P_j)$. The split flag of $\mathcal L^{\mathrm{sp}}$ is $\mathcal L^{\mathrm{sp}}$ itself, with the same pieces, so for it every index is $1$ and $\operatorname{mass}(\mathcal L^{\mathrm{sp}})=\prod_j\operatorname{mass}(P_j)$.
\end{proof}

\begin{remark}[The genus as a class set, and the place $2$]\label{rem:genus-class-set}
Let $\mathcal L$ be a lattice flag over $\D$, $G=G_{J(\mathcal L)}$, $\mathbb A_f$ the finite adeles of $\Q$, and $K=G(\Q_2)\times\prod_{p\neq2}G(\Z_p)\subseteq G(\mathbb A_f)$. Sending $g=(g_p)_p$ to the lattice flag in $L_{m,\Q}$ whose completion at every odd $p$ is $g_p(\mathcal L_{\Z_p})$ identifies the isomorphism classes of $\operatorname{Gen}(\mathcal L)$ with the double coset space $G(\Q)\backslash G(\mathbb A_f)/K$, the automorphism group of the class of $g$ being $G(\Q)\cap gKg^{-1}$; so $\operatorname{mass}(\mathcal L)$ is the sum of $1/|G(\Q)\cap gKg^{-1}|$ over the double cosets. In this description the place $2$ enters together with $\infty$. There is no local condition at $2$, since $2$ is a unit of $\D$, and isometry over $\Q_2$ follows from isometry at the other places (\hyperref[prop:genus-aut]{Proposition~\ref*{prop:genus-aut}(a)}). The group $K$ is compact exactly when $G(\Q_2)$ is, that is, when every $U_j\otimes_{\Q}\Q_2$ is anisotropic, and together with compactness of $G(\R)$ this is what makes the groups $G(\Q)\cap gKg^{-1}$ finite and the mass defined (\hyperref[prop:genus-aut]{Proposition~\ref*{prop:genus-aut}(b)}). Compactness at $2$ also provides the invariant $\Z_2$-lattice through which a genus over $\D$ is the genus of an integral lattice (\hyperref[lem:genus-one]{Lemma~\ref*{lem:genus-one}}). The integral data lives at the odd primes: the indices $[L_m\cap L_{i,\Q}:L_i]$ and the order of $L_m/\bigoplus_jP_j$ are odd, and they produce the local indices of \hyperref[prop:flag-mass]{Proposition~\ref*{prop:flag-mass}}.
\end{remark}

\begin{proof}
By \hyperref[prop:genus-aut]{Proposition~\ref*{prop:genus-aut}(a)}, every $\mathcal L'$ in the genus is isometric to a flag in $L_{m,\Q}$ with the same subspaces $L_{i,\Q}$: isometries $U'_j\to U_j$ add up to an isometry $L'_{m,\Q}\to L_{m,\Q}$ carrying each $W'_j$ onto $W_j$. A $\D$-lattice in a $\Q$-space is the same as a choice of $\Z_p$-lattices at the odd primes, almost all equal to the completions of a given one. An isometry between the completions at $p$ of two flags in $L_{m,\Q}$ with the same subspaces preserves the subspaces, so it lies in $G(\Q_p)$ by \hyperref[lem:flag-group]{Lemma~\ref*{lem:flag-group}(a)}, and where the completions agree it can be taken to be $1$. So the flags in $L_{m,\Q}$ with the same subspaces that lie in the genus are the $g(\mathcal L)$ for $g\in G(\mathbb A_f)$, with stabilizer $K$, since $G(\Z_p)$ is the stabilizer of $\mathcal L_{\Z_p}$ in $G(\Q_p)$ and the flags impose no condition at $2$; two of them are isometric exactly when they differ by an element of $G(\Q)$, again by \hyperref[lem:flag-group]{Lemma~\ref*{lem:flag-group}(a)}, and the automorphism group of $g(\mathcal L)$ is $G(\Q)\cap gKg^{-1}$. This is the description of class sets in \cite[Ch.~8]{PlatonovRapinchuk}. By \hyperref[lem:flag-group]{Lemma~\ref*{lem:flag-group}(b)}, $G(\Q_2)\cong\prod_jO(U_j,B)(\Q_2)$, compact exactly when every $U_j\otimes_{\Q}\Q_2$ is anisotropic (\hyperref[lem:anisotropic]{Lemma~\ref*{lem:anisotropic}}), and the groups $G(\Z_p)$ for odd $p$ are compact. A finitely generated torsion $\D$-module has odd order, since $2$ acts invertibly on it, which gives the last statement.
\end{proof}

\begin{example}[One member]\label{ex:mass-one}
For a lattice flag $\mathcal L=(L_1)$ of length one there is one piece, $U_0=L_{1,\Q}$ and $P_0=L_1$, and $\mathcal L^{\mathrm{sp}}=\mathcal L$, so \hyperref[prop:flag-mass]{Proposition~\ref*{prop:flag-mass}} reduces to $\operatorname{mass}(\mathcal L)=\operatorname{mass}(L_1)$, which by \hyperref[lem:genus-one]{Lemma~\ref*{lem:genus-one}} is the mass of a positive definite integral genus. For rank one, $L_1=\D v$ with $B(v,v)=d_v\in\D_{>0}$, the genus has one class and $\operatorname{mass}(\D v)=\tfrac12$.
\end{example}

\begin{proof}
With one member, the only subspace is $W_0=L_{1,\Q}$, so $s=0$, $U_0=W_0$ and $P_0=L_1\cap U_0=L_1$, and the split flag has the member $P_0=L_1$. For rank one, let $\D v'$ be in the genus, with $B(v',v')=d_{v'}$. An isometry over $\Z_p$ sends $v$ to a unit multiple of $v'$, so the ratio $d_{v'}/d_v$ is a unit square in $\Z_p$ for every odd $p$. Being positive with valuation $0$ at every odd prime, it is $2^{a}$ for an integer $a$, and by \hyperref[prop:genus-aut]{Proposition~\ref*{prop:genus-aut}(a)} it is a square in $\Q$, so $a$ is even. Then $2^{-a/2}v'$ is a generator of $\D v'$ with $B(2^{-a/2}v',2^{-a/2}v')=d_v$, so $\D v'$ is isometric to $\D v$. Its automorphism group is $\{\pm1\}$, since an isometry multiplies the generator by a unit $u\in\D^\times$ with $u^2=1$.
\end{proof}

\begin{example}[Two members of equal rank]\label{ex:mass-two-index}
Let $\mathcal L=(L_1\subseteq L_2)$ be a lattice flag of length two satisfying the hypotheses of \hyperref[prop:flag-mass]{Proposition~\ref*{prop:flag-mass}}, with $L_1$ of finite index in $L_2$. There is one piece, $P_0=L_2$, and
\[
\operatorname{mass}(\mathcal L)=\operatorname{mass}(L_2)\cdot\prod_{p\mid[L_2:L_1]}\big|\,O(L_2,B)(\Z_p)\cdot L_{1,\Z_p}\big|,
\]
where $O(L_2,B)(\Z_p)\cdot L_{1,\Z_p}$ is the orbit of $L_{1,\Z_p}$ among the $\Z_p$-sublattices of $L_{2,\Z_p}$. For $L_2=\D^2$ with $B(x,y)=x_1y_1+x_2y_2$ and $L_1=\{x\in\D^2:x_1-x_2\in3\D\}$, the only factor is at $p=3$ and equals $2$, and $\operatorname{mass}(\D^2)=\tfrac18$, so $\operatorname{mass}(\mathcal L)=\tfrac14$. The automorphism group of $\mathcal L$ is $\{\pm1,\pm\sigma\}$, with $\sigma$ the exchange of the coordinates, so this genus consists of the single class of $\mathcal L$.
\end{example}

\begin{proof}
Here $L_{1,\Q}=L_{2,\Q}$, so $s=0$, $P_0=L_2$, $\mathcal L^{\mathrm{sp}}=(L_2\subseteq L_2)$, whose genus is that of $L_2$, and $G^{\mathrm{sp}}(\Z_p)=O(L_2,B)(\Z_p)$. By \hyperref[lem:flag-group]{Lemma~\ref*{lem:flag-group}(c)}, $G(\Z_p)$ is the stabilizer of $L_{1,\Z_p}$, so the index is the size of its orbit, and it is $1$ when $p\nmid[L_2:L_1]$, where $L_{1,\Z_p}=L_{2,\Z_p}$. In the instance, $B\otimes\Q_2$ is anisotropic by \hyperref[ex:sums-of-squares]{Example~\ref*{ex:sums-of-squares}(a)} and $[L_2:L_1]=3$. The lattice $L_{1,\Z_3}$ contains $3L_{2,\Z_3}$ and corresponds to the line of $\mathbb{F}_3^2$ spanned by $(1,1)$. The reduction $O(L_2,B)(\Z_3)\to O(L_2,B)(\mathbb{F}_3)$ is surjective by Hensel's lemma, since $O(L_2,B)$ is smooth over $\Z_3$, so the orbit of $L_{1,\Z_3}$ corresponds to the orbit of this line under $O(L_2,B)(\mathbb{F}_3)$. Isometries preserve the value $x_1^2+x_2^2=2$ on the lines spanned by $(1,1)$ and $(1,-1)$, and the value $1$ on the other two lines of $\mathbb{F}_3^2$. The reflection $(x_1,x_2)\mapsto(x_1,-x_2)$ exchanges the first two. So the orbit has two elements.

For $\operatorname{mass}(\D^2)$, if $x\in\Q_2^2$ has coordinates of minimal valuation $-k$ with $k\ge1$, then $x_1^2+x_2^2$ has valuation $-2k$ or $1-2k$, according as one or both coordinates have valuation $-k$, so $\{x\in\Q_2^2:B(x,x)\in\Z_2\}=\Z_2^2$, which is therefore invariant under $O(L_2,B)(\Q_2)$. By \hyperref[lem:genus-one]{Lemma~\ref*{lem:genus-one}} with $\Omega_2=\Z_2^2$, $\operatorname{Gen}(\D^2)$ is equivalent to the genus of $\Z^2$. A positive definite unimodular integral binary lattice has a basis with Gram matrix $\left(\begin{smallmatrix}a&b\\b&c\end{smallmatrix}\right)$, $2|b|\le a\le c$, by reduction, and $1=ac-b^2\ge\tfrac34a^2$ forces $a=c=1$ and $b=0$. That genus consists of the class of $\Z^2$, whose automorphism group is the group of signed permutation matrices, of order $8$. Hence $\operatorname{mass}(\D^2)=\tfrac18$. By \hyperref[ex:sums-of-squares]{Example~\ref*{ex:sums-of-squares}(c)}, $O(\D^2,B)(\D)$ is the same group; $\pm1$ and $\pm\sigma$ preserve $L_1$, while $(x_1,x_2)\mapsto(x_1,-x_2)$ sends $(1,1)\in L_1$ to $(1,-1)\notin L_1$. So $|\Aut(\mathcal L)|=4$, and since $\operatorname{mass}(\mathcal L)=\tfrac14$ is a sum of positive terms of which $1/|\Aut(\mathcal L)|$ is one, it has no other term.
\end{proof}

\begin{example}[Sublattices of $A_2$ with $2$ inverted]\label{ex:mass-A2}
Let $L_2=\D e_1\oplus\D e_2$ with the symmetric bilinear form $B$ given by $B(e_1,e_1)=B(e_2,e_2)=2$ and $B(e_1,e_2)=-1$, the root lattice $A_2$ with $2$ inverted, so that $B(x,x)=2(x_1^2-x_1x_2+x_2^2)$ for $x=x_1e_1+x_2e_2$. Like the sum of two squares of \hyperref[ex:mass-two-index]{Example~\ref*{ex:mass-two-index}}, $B$ is positive definite and anisotropic over $\Q_2$; but its determinant $3$ is not a square times a unit of $\D$, so $L_2$ is not isometric over $\D$ to a sum of squares. Its local factors involve the Legendre symbol $\big(\frac{-3}{p_0}\big)$. For an odd prime $p_0\neq3$ let
\[
L_1^{(p_0)}=\D e_1\oplus p_0\D e_2\subseteq L_2,
\]
of index $p_0$, with lattice flag $\mathcal L^{(p_0)}=(L_1^{(p_0)}\subseteq L_2)$, and let $\psi$ be the isometry of $L_2$ with $\psi(e_1)=e_1$ and $\psi(e_2)=-e_1-e_2$. Then $\operatorname{mass}(L_2)=\tfrac1{12}$, the only local factor of \hyperref[ex:mass-two-index]{Example~\ref*{ex:mass-two-index}} is at $p_0$ and equals $\tfrac12(p_0-\big(\tfrac{-3}{p_0}\big))$, and $\Aut(\mathcal L^{(p_0)})=\{\pm1,\pm\psi\}$, so
\[
\operatorname{mass}(\mathcal L^{(p_0)})=\frac{p_0-\big(\tfrac{-3}{p_0}\big)}{24},\qquad\frac1{|\Aut(\mathcal L^{(p_0)})|}=\frac14.
\]
The genus of $\mathcal L^{(p_0)}$ therefore consists of the single class of $\mathcal L^{(p_0)}$ exactly when $p_0-\big(\tfrac{-3}{p_0}\big)=6$, that is, for $p_0=5$ and $p_0=7$. For larger $p_0$ the formula detects further classes, of total mass $(p_0-\big(\tfrac{-3}{p_0}\big)-6)/24$. For $p_0=11$ there is exactly one further class, told apart from $\mathcal L^{(11)}$ by the roots of $A_2$: $L_1^{(11)}$ contains the root $e_1$, whereas the other class is the flag $(L_1^{\sharp}\subseteq L_2)$ with
\[
L_1^{\sharp}=\D(e_1+2e_2)\oplus11\D e_1,
\]
which contains no vector $x$ with $B(x,x)=2\cdot4^k$ for an integer $k$. Its automorphism group is again $\{\pm1,\pm\psi\}$.
\end{example}

\begin{proof}
A sum of squares has determinant $1$, and the determinants of isometric $\D$-lattices differ by the square of a unit $\pm2^k$. The binary form $x_1^2-x_1x_2+x_2^2$ takes the value $1$ at $(1,0)$, $(0,1)$ and $(1,1)$, so it has no nontrivial zero modulo $2$. Hence if $x\in\Q_2^2$ has coordinates of minimal valuation $-k$, then $2^kx$ is a primitive integral vector with $\tfrac12B(2^kx,2^kx)$ a unit, so $B(x,x)$ has valuation $1-2k$. In particular $B\otimes\Q_2$ is anisotropic, and
\[
\{x\in\Q_2^2:B(x,x)\in2\Z_2\}=\Z_2e_1\oplus\Z_2e_2.\tag{$\ast$}
\]

For $\operatorname{mass}(L_2)$, apply \hyperref[lem:genus-one]{Lemma~\ref*{lem:genus-one}} with $\Omega_2=\Z_2e_1\oplus\Z_2e_2$, which is invariant under $O(L_2,B)(\Q_2)$ by $(\ast)$, and on which $B$ is integral. The integral lattice with these completions at $2$ and at the odd primes is $\Z e_1\oplus\Z e_2=A_2$, so $\operatorname{Gen}(L_2)$ is equivalent to the genus of $A_2$. That genus consists of $A_2$ alone, and $\Aut(A_2)$ is the dihedral group $W(A_2)\times\{\pm1\}$ of order $12$ \cite{SPLAG}; so $\operatorname{mass}(L_2)=\tfrac1{12}$. The same group is $O(L_2,B)(\D)$: if $x\in L_2$ has $B(x,x)=2\cdot4^k$, then by the valuation computation above $2^{-k}x$ has coordinates in $\D\cap\Z_2=\Z$ and $B(2^{-k}x,2^{-k}x)=2$, so $2^{-k}x$ is one of the six roots $\pm e_1,\pm e_2,\pm(e_1+e_2)$. So $O(L_2,B)(\D)$ permutes the six roots, which span $L_2$, and it is the automorphism group of the root system.

At $p_0$, the lattice $L^{(p_0)}_{1,\Z_{p_0}}$ contains $p_0L_{2,\Z_{p_0}}$ and corresponds to the line $\mathbb{F}_{p_0}e_1$ of the plane $\overline L=L_2/p_0L_2$ over $\mathbb{F}_{p_0}$, on which $B$ induces a nondegenerate symmetric bilinear form $\overline B$ of determinant $3$, since $p_0\nmid6$. A nonzero vector $x$ with $\overline B(x,x)=0$ exists exactly when $-3$ is a square, so $\overline L$ has $1+\big(\tfrac{-3}{p_0}\big)$ isotropic lines among its $p_0+1$ lines. The reduction $O(L_2,B)(\Z_{p_0})\to O(\overline B)(\mathbb{F}_{p_0})$ is surjective by Hensel's lemma, since the orthogonal group of a nondegenerate form is smooth over $\Z_{p_0}$, so the local orbit is the orbit of $\mathbb{F}_{p_0}e_1$ under $O(\overline B)(\mathbb{F}_{p_0})$. For each $c\in\mathbb{F}_{p_0}^\times$ the group $SO(\overline B)(\mathbb{F}_{p_0})$ acts simply transitively on $\{x:\overline B(x,x)=c\}$: by Witt's theorem an isometry carries any such $x$ to any other such $y$, and composing with the reflection of the plane fixing $y$ makes it special; an element of $SO$ fixing $x$ fixes the line $\mathbb{F}_{p_0}x$ and acts on its orthogonal complement with determinant $1$, so it is the identity. Counting the $p_0^2$ vectors as $0$, the $(1+\big(\tfrac{-3}{p_0}\big))(p_0-1)$ nonzero isotropic ones, and the $p_0-1$ sets of fixed nonzero value gives $|SO(\overline B)(\mathbb{F}_{p_0})|=p_0-\big(\tfrac{-3}{p_0}\big)$. An element of $SO$ preserving a nonisotropic line acts on it and on its orthogonal complement by scalars whose product is $1$ and whose squares are $1$, so it is $\pm1$. Hence the $SO$-orbits of nonisotropic lines have $\tfrac12(p_0-\big(\tfrac{-3}{p_0}\big))$ elements, and there are two of them, covering the $p_0-\big(\tfrac{-3}{p_0}\big)$ nonisotropic lines. Isometries preserve the square class of $\overline B(x,x)$ on a line, since $\overline B(\lambda x,\lambda x)=\lambda^2\overline B(x,x)$, and both classes occur, since every nonzero value is taken. So the two orbits are the two square classes, and the full orthogonal group has the same orbits. The local factor is $\tfrac12(p_0-\big(\tfrac{-3}{p_0}\big))$.

The six roots give the three lines $\mathbb{F}_{p_0}e_1$, $\mathbb{F}_{p_0}e_2$ and $\mathbb{F}_{p_0}(e_1+e_2)$ of $\overline L$, which are distinct, and the group of order $12$ permutes them with kernel $\{\pm1\}$. An element of $O(L_2,B)(\D)$ preserves $L^{(p_0)}_1$ exactly when it preserves $\mathbb{F}_{p_0}e_1$ modulo $p_0$, that is, when it maps $e_1$ to $\pm e_1$; these are $\pm1$ and $\pm\psi$, where $\psi$ fixes $e_1$ and sends $e_2$ to the other root $-e_1-e_2$ with $B(e_1,-e_1-e_2)=-1$. So $\Aut(\mathcal L^{(p_0)})=\{\pm1,\pm\psi\}$. Since $\operatorname{mass}(\mathcal L^{(p_0)})$ is a sum of positive terms of which $1/|\Aut(\mathcal L^{(p_0)})|=\tfrac14$ is one, the genus is a single class exactly when $(p_0-\big(\tfrac{-3}{p_0}\big))/24=\tfrac14$. Among odd $p_0\neq3$ this happens for $p_0=5$, where $-3\equiv2$ is a nonsquare, and $p_0=7$, where $-3\equiv2^2$.

For $p_0=11$, where $-3\equiv8$ is a nonsquare, the mass is $\tfrac12$. A flag in the genus has an ambient lattice in $\operatorname{Gen}(L_2)$, which is one class, so it is isometric to a flag $(L'_1\subseteq L_2)$ with $L'_1\supseteq11L_2$ corresponding to a line of $\overline L$ in the orbit of $\mathbb{F}_{11}e_1$, that is, a line on which $\overline B$ takes values in the square class of $\overline B(e_1,e_1)=2$; there are six such lines, and the classes of the genus are the orbits of $O(L_2,B)(\D)$ on them, with the stabilizers as automorphism groups. An element of order $3$ of $O(L_2,B)(\D)$ has characteristic polynomial $x^2+x+1$, whose roots are the primitive cube roots of unity; they do not lie in $\mathbb{F}_{11}$, since $3\nmid10$, so the element fixes no line of $\overline L$, and every orbit has $3$ or $6$ elements. The three root lines form one orbit, with stabilizer $\{\pm1,\pm\psi\}$. The line $\mathbb{F}_{11}(e_1+2e_2)$ is not a root line, has $\overline B(e_1+2e_2,e_1+2e_2)=6=2\cdot5^2$, and is preserved by $\psi$, since $\psi(e_1+2e_2)=-(e_1+2e_2)$; so its stabilizer contains $\{\pm1,\pm\psi\}$, its orbit has $3$ elements, the remaining three lines, and its stabilizer is $\{\pm1,\pm\psi\}$. Hence there are exactly two classes, of mass $\tfrac14$ each. The preimage of $\mathbb{F}_{11}(e_1+2e_2)$ is $\D(e_1+2e_2)+11L_2$, which equals $L_1^{\sharp}=\D(e_1+2e_2)\oplus11\D e_1$ because $11e_2=\tfrac{11}2(e_1+2e_2)-\tfrac{11}2e_1$. In these bases $L_1^{\sharp}=\D(e_1+2e_2)\perp\D\cdot11e_1$ has Gram matrix $\operatorname{diag}(6,242)$, and $L_1^{(11)}=\D e_1\perp\D\cdot\tfrac{11}2(e_1+2e_2)$ has Gram matrix $\operatorname{diag}(2,\tfrac{363}2)$. Finally, a vector $x\in L_2$ with $B(x,x)=2\cdot4^k$ is $2^k$ times a root, as shown above, so its line modulo $11$ is a root line. Hence $L_1^{\sharp}$ contains no such vector, while $e_1\in L_1^{(11)}$.
\end{proof}

\begin{example}[Two members of different rank]\label{ex:mass-two-rank}
Let $\mathcal L=(L_1\subseteq L_2)$ be a lattice flag of length two satisfying the hypotheses of \hyperref[prop:flag-mass]{Proposition~\ref*{prop:flag-mass}}, with $L_1$ nonzero and of smaller rank than $L_2$. There are two pieces, $P_0=L_2\cap L_{1,\Q}$, which contains $L_1$ with finite index, and $P_1=L_2\cap L_{1,\Q}^{\perp}$, and
\[
\operatorname{mass}(\mathcal L)=\operatorname{mass}(P_0)\cdot\operatorname{mass}(P_1)\cdot\prod_{p\mid[P_0:L_1]\,[L_2:P_0\oplus P_1]}[G^{\mathrm{sp}}(\Z_p):G(\Z_p)].
\]
For $L_2=\D^2$ with $B(x,y)=x_1y_1+x_2y_2$ and $L_1=\D(1,2)$, the pieces are $P_0=\D(1,2)=L_1$ and $P_1=\D(2,-1)$, so $[P_0:L_1]=1$ and the only contribution comes from the index $[L_2:P_0\oplus P_1]=5$. The factor at $p=5$ is $2$, and
\[
\operatorname{mass}(\mathcal L)=\tfrac12\cdot\tfrac12\cdot2=\tfrac12=\frac{1}{|\Aut(\mathcal L)|},
\]
so this genus consists of the single class of $\mathcal L$. When both indices are $1$, that is, $L_1=P_0$ and $L_2=P_0\oplus P_1$, the flag is its own split flag, the product over $p$ is empty and $\operatorname{mass}(\mathcal L)=\operatorname{mass}(P_0)\cdot\operatorname{mass}(P_1)$: the flags in $\operatorname{Gen}(\mathcal L)$ are then the flags $(T_0\subseteq T_0\perp T_1)$ with $T_j$ in $\operatorname{Gen}(P_j)$, with automorphism group $\Aut(T_0)\times\Aut(T_1)$.
\end{example}

\begin{proof}
Here $W_0=L_{1,\Q}$ and $W_1=L_{2,\Q}$, so $s=1$, $U_0=L_{1,\Q}$ and $U_1=U_0^{\perp}$ in $L_{2,\Q}$, which gives $P_0$ and $P_1$. $L_1\subseteq P_0$ with equal rank, and the split flag is $(P_0\subseteq P_0\oplus P_1)$. For $p$ prime to $[P_0:L_1]\,[L_2:P_0\oplus P_1]$, the lattices $L_{1,\Z_p}=P_{0,\Z_p}$ and $L_{2,\Z_p}=P_{0,\Z_p}\oplus P_{1,\Z_p}$ agree with those of the split flag, so $G(\Z_p)=G^{\mathrm{sp}}(\Z_p)$. In particular the product over $p$ is empty when both indices are $1$. In that case, for $\mathcal L'$ in the genus the indices $[P'_0:L'_1]$ and $[L'_2:P'_0\oplus P'_1]$ are $1$ as well, since they are the products of the corresponding local indices at the odd primes, which agree with those of $\mathcal L$. So $\mathcal L'=(P'_0\subseteq P'_0\perp P'_1)$ with $P'_j$ in $\operatorname{Gen}(P_j)$, and every such pair arises, since local isometries of the pieces add up to local isometries of the flags. An isometry of two such flags carries the first member onto the first member and hence its orthogonal complement in the second member onto the orthogonal complement, so isometries of flags are exactly pairs of isometries of the pieces, and summing $1/(|\Aut(P'_0)|\,|\Aut(P'_1)|)$ over pairs of classes gives $\operatorname{mass}(P_0)\cdot\operatorname{mass}(P_1)$.

In the instance, $L_2\cap\Q(1,2)=\D(1,2)$ and $L_2\cap\Q(2,-1)=\D(2,-1)$, with $B(v,v)=5$ for both generators $v$, so their masses are $\tfrac12$ by \hyperref[ex:mass-one]{Example~\ref*{ex:mass-one}}, and the determinant of the two vectors is $-5$. At $p=5$, $G^{\mathrm{sp}}(\Z_5)=\{\pm1\}\times\{\pm1\}$ by \hyperref[lem:flag-group]{Lemma~\ref*{lem:flag-group}(c)}, and $(1,0)=\tfrac15\big((1,2)+2(2,-1)\big)$. The element $(\varsigma_0,\varsigma_1)$ sends it to $\tfrac15\big(\varsigma_0(1,2)+2\varsigma_1(2,-1)\big)$, which lies in $\Z_5^2$ exactly when $\varsigma_0=\varsigma_1$, so $G(\Z_5)=\{(1,1),(-1,-1)\}$ has index $2$. Finally, $O(\D^2,B)(\D)$ is the group of signed permutation matrices by \hyperref[ex:sums-of-squares]{Example~\ref*{ex:sums-of-squares}(c)}, and those preserving $\D(1,2)$ are $\pm\id$, so $|\Aut(\mathcal L)|=2$. Since $\operatorname{mass}(\mathcal L)$ is a sum of positive terms of which $1/|\Aut(\mathcal L)|$ is one, it has no other term.
\end{proof}

\section{An optional ordered refinement}\label{sec:ordered}

\subsection{The ordered scalar category}

\begin{definition}\label{def:TOrd}
Let $\TOrd$ be the category whose objects are triples
\[
(R,\leq,\iota_R)
\]
where the order on the additive group of the commutative ring $R$ is total and translation invariant, $0<1$, and $x,y>0$ imply $xy>0$. The specified order-preserving unital map $\iota_R:\D\to R$ makes $2$ invertible. A morphism
\[
f:(R,\leq,\iota_R)\longrightarrow(S,\leq,\iota_S)
\]
is a unital ring homomorphism preserving the weak order ($x\leq y$ implies $f(x)\leq f(y)$), satisfying
\[
f\circ\iota_R=\iota_S
\]
and continuous for the order topologies.
\end{definition}

\begin{remark}[Why continuity]\label{rem:why-continuity}
We add order only because later questions require it. Continuity is part of the choice of category rather than an ingredient of a particular proof. Requiring morphisms to be continuous for the order topologies keeps only scalar maps that respect the infinitesimal structure. The resulting category has fewer and better-behaved morphisms, and it limits the comparisons that the ordered symmetry functors can make. For an injective morphism $f:R\to S$, continuity forces $f(R_{>0})$ to be coinitial in $S_{>0}$. So the admitted embeddings never adjoin elements infinitesimal relative to $R$, while non-injective morphisms such as the constant-term map may specialize infinitesimals to zero (\hyperref[lem:TOrd-structure]{Lemma~\ref*{lem:TOrd-structure}} and \hyperref[prop:finite-specialization]{Proposition~\ref*{prop:finite-specialization}}).
\end{remark}

\begin{proof}
Let $f:R\to S$ be an injective morphism and $s\in S_{>0}$. Continuity at $0$ gives $d\in R_{>0}$ with $f(I_d)\subseteq I_s$ for the open intervals $I_d=\{r\in R:-d<r<d\}$ and $I_s=\{y\in S:-s<y<s\}$, so $f(d/2)<s$, and $f(d/2)>0$ because $f$ is injective and order-preserving. The constant-term map is a morphism by \hyperref[lem:TOrd-structure]{Lemma~\ref*{lem:TOrd-structure}(c)}.
\end{proof}

\begin{definition}[Lowest-coefficient order]\label{def:power-series-order}
For a totally ordered ring $A$, order $A[[t]]$ by declaring a nonzero series positive when its lowest-degree nonzero coefficient is positive. We call this the \emph{lowest-coefficient order}. In this order $0<t<a$ for every $a\in A_{>0}$. $\D[[t]]$ with this order is an object of $\TOrd$.
\end{definition}

\begin{lemma}\label{lem:TOrd-structure}
\begin{enumerate}[label=(\alph*)]
\item In every object of $\TOrd$ the map $\iota_R$ is unique and order-preserving, so the conditions on $\iota_R$ and $f\circ\iota_R=\iota_S$ impose nothing.
\item The constant-series inclusion $\D\to\D[[t]]$, for the lowest-coefficient order of \hyperref[def:power-series-order]{Definition~\ref*{def:power-series-order}}, is not a morphism of $\TOrd$. In particular $\D$ is an object but not an initial object of $\TOrd$.
\item The constant-term map $\D[[t]]\to\D$ is a morphism of $\TOrd$.
\end{enumerate}
\end{lemma}

\begin{proof}
For (a), uniqueness is \hyperref[lem:structure-map-unique]{Lemma~\ref*{lem:structure-map-unique}}, and $2^{-k}>0$ because $2^k>0$ and positive elements have positive inverses. For (b), the interval $(-t,t)$ pulls back to $\{0\}$, which is not open in $\D$. Part (c) is proved at the start of the proof of \hyperref[prop:finite-specialization]{Proposition~\ref*{prop:finite-specialization}}.
\end{proof}

\begin{definition}[Ordered symmetry functors]\label{def:ordered-symmetry}
Let $U:\TOrd\to\CAlg_{\D}$ be the forgetful functor. The \emph{ordered symmetry functors} of a family are $G_F\circ U$ and $\mathfrak g_F\circ U$. They are defined on ordered rings and continuous order-preserving scalar maps, and they retain the specified diagram and terminal object.
\end{definition}

\begin{example}[Kernels and the real spectrum]\label{ex:real-spectrum}
A construction related to the ordered scalar category is the real spectrum $\operatorname{Sper} R$ of the underlying ring: for a morphism $f:R\to S$ the target order pulls back to a point with support $\ker f$ \cite[Sections~4.3 and~7.1]{BochnakCosteRoy}. This describes the order on $R/\ker f$, but continuity of the induced embedding $R/\ker f\hookrightarrow S$ requires a separate check. For the endomorphism of $\D[[t]]$ taking each series to its constant term, the endomorphism is continuous while the induced embedding is not.
\end{example}

\begin{proof}
The endomorphism is the composite of the constant-term map and the constant-series inclusion. The kernel $(t)$ contains $(-t,t)$, so it is locally constant and hence continuous. The induced embedding $\D\cong\D[[t]]/(t)\hookrightarrow\D[[t]]$ is the constant-series inclusion, discontinuous by \hyperref[lem:TOrd-structure]{Lemma~\ref*{lem:TOrd-structure}(b)}.
\end{proof}

\subsection{Formal reality as an additional property}\label{sec:formal-reality}

\begin{definition}\label{def:formally-real}
A Jordan algebra $J$ is formally real if, for every finite family $x_1,\dots,x_n\in J$,
\[
x_1^2+\cdots+x_n^2=0
\quad\Longrightarrow\quad
x_1=\cdots=x_n=0.
\]
\end{definition}

\begin{remark}\label{rem:formal-reality-optional}
Formal reality is not part of the definition of the terminal algebra $J_R$ of a family. It can be asked afterward, and the implication makes sense algebraically. Over $\R$, formal reality of the terminal algebra is positivity of its trace form, which is the hypothesis of \hyperref[prop:positive-form]{Proposition~\ref*{prop:positive-form}} (\hyperref[ex:trace-form]{Example~\ref*{ex:trace-form}}). Over other ordered rings the given order supplies the positivity arguments.
\end{remark}

\begin{proof}
\hyperref[def:formally-real]{Definition~\ref*{def:formally-real}} uses only the Jordan product. The statement over $\R$ is \hyperref[ex:trace-form]{Example~\ref*{ex:trace-form}}. The positivity arguments of \hyperref[lem:spin-formally-real]{Lemma~\ref*{lem:spin-formally-real}} and \hyperref[prop:formally-real]{Proposition~\ref*{prop:formally-real}} use the order of $R$.
\end{proof}

\begin{lemma}[Formal reality of spin factors]\label{lem:spin-formally-real}
Let $R$ be an object of $\TOrd$, $V$ a finite free $R$-module and $B$ a symmetric bilinear form with $B(v,v)>0$ for every nonzero $v\in V$. Then $J(V,B)$ is formally real. If $R$ is a real closed field, $J(V,B)$ is formally real if and only if $B$ is positive definite. In particular the spin factors of \hyperref[thm:spin-dyadic]{Theorem~\ref*{thm:spin-dyadic}} are formally real over every ordered $R$ containing $\D$, since a form positive definite over $\R$ is diagonal over $\Q$ with positive entries.
\end{lemma}

\begin{proof}
For $x_j=(v_j,r_j)$ the scalar component of $\sum_jx_j^2$ is $\sum_j(r_j^2+B(v_j,v_j))$, a sum of nonnegative terms that vanishes only if every $r_j$ and every $v_j$ is zero. Conversely, over a real closed field, if $B(v,v)=0$ for some $v\neq0$ then $v^2=0$; if $B(v,v)=-s^2<0$ then $v^2+(s1)^2=0$ with $v\neq0$. For the last statement, let $R$ be an object of $\TOrd$ and $K=\Frac(R)$ with its order (\hyperref[lem:fraction-field]{Lemma~\ref*{lem:fraction-field}}), an ordered field containing $\Q$; since $V$ is free, $V_R\subseteq V_K$. The form $B\otimes\Q$ is positive definite over $\R$, so it has an orthogonal basis over $\Q$ with positive diagonal entries $d_i$, which is also a $K$-basis of $V_K$, and $\sum_id_ix_i^2>0$ for nonzero $x\in K^n$. Hence $B(v,v)>0$ for nonzero $v\in V_R$, and the first statement applies.
\end{proof}

\section{Scott completion, real closure, and Jordan symmetries}\label{sec:closure-symmetries}

\subsection{The comparison map}

\begin{lemma}\label{lem:fraction-field}
An object $R$ of $\TOrd$ is an integral domain, and its fraction field $K=\Frac(R)$ has a unique order extending that of $R$.
\end{lemma}

\begin{proof}
Positive times positive is positive, and the sign rules then show that a product of nonzero elements is nonzero. The order on $K$ must be given by $f/g>0$ if and only if $fg>0$, and this defines a field order.
\end{proof}

\begin{definition}[Comparison fields]\label{def:comparison-fields}
Let $R\in\TOrd$ and $K=\Frac(R)$. The comparison field $E$ is one of the following.
\begin{itemize}
\item The Scott completion $E=\Sc(K)$: an ordered field containing $K$ as an order-dense subfield and Scott complete, unique up to unique isomorphism \cite{Scott,MoniriEivazloo}.
\item The real closure $E=K^{\mathrm{rc}}$: algebraic over $K$ and real closed in the given order.
\end{itemize}
For either choice, write $\eta_R$ for the composite ordered ring embedding $R\hookrightarrow K\hookrightarrow E$.
\end{definition}

\begin{remark}\label{rem:comparison-objects}
For $R\in\TOrd$ and $E$ a comparison field of $\Frac(R)$ as in \hyperref[def:comparison-fields]{Definition~\ref*{def:comparison-fields}}, both $R$ and $E$ are objects of $\TOrd$: an ordered field is a totally ordered ring in the sense of \hyperref[def:TOrd]{Definition~\ref*{def:TOrd}}, and $\D\subset\Q\subseteq E$.
\end{remark}

\begin{proof}
An ordered field satisfies the axioms of \hyperref[def:TOrd]{Definition~\ref*{def:TOrd}}. An ordered field has characteristic $0$, so it contains $\Q$, and the inclusion of $\D$ is order-preserving and unique by \hyperref[lem:TOrd-structure]{Lemma~\ref*{lem:TOrd-structure}(a)}.
\end{proof}

\begin{lemma}\label{lem:archimedean}
If $K$ is Archimedean, then $\Sc(K)\cong\R$.
\end{lemma}

\begin{proof}
An Archimedean ordered field has a unique order embedding into $\R$, and its image is dense since it contains $\Q$. As $\R$ is Scott complete, uniqueness of the Scott completion gives the claim \cite{Scott}.
\end{proof}

\begin{proposition}[Continuity criterion]\label{prop:continuity}
Let $R\in\TOrd$, $K=\Frac(R)$ and $E$ a comparison field as in \hyperref[def:comparison-fields]{Definition~\ref*{def:comparison-fields}}. For either choice of $E$, the map $\eta_R$ is continuous for the order topologies if and only if
\begin{equation}\label{eq:comparison-continuity}
\text{for every }\varepsilon\in K_{>0}\text{ there exists }r\in R\text{ with }0<r<\varepsilon .
\end{equation}
\end{proposition}

\begin{proof}
By translation it suffices to test continuity at zero. If $\eta_R$ is continuous, the inverse image of $(-\varepsilon,\varepsilon)$ contains some $(-d,d)$ in $R$ with $d>0$. Taking $r=d/2$ proves \eqref{eq:comparison-continuity}.

Conversely, every $e\in E_{>0}$ lies above some positive element of $K$. For the Scott completion this follows from order density. For the real closure take a monic polynomial over $K$ with root $e^{-1}$. If its lower coefficients are $a_0,\dots,a_{n-1}$, the elementary root bound gives $e^{-1}<2+\sum_{i=0}^{n-1}|a_i|$. The reciprocal of this bound lies in $K$ strictly between $0$ and $e$. Now \eqref{eq:comparison-continuity} supplies $r\in R$ with $0<r<e$. The interval $(-r,r)$ in $R$ maps into $(-e,e)$.
\end{proof}

\begin{example}\label{ex:polynomial-discontinuous}
Let $R=\D[X]$, ordered by the sign of the highest-degree coefficient, so that $X$ is positive infinite. Then $\eta_R$ is discontinuous for either choice of $E$.
\end{example}

\begin{proof}
In either closure of $K=\Q(X)$, the interval $(-1/X,1/X)$ meets $R$ only in $0$. Since every interval $(-d,d)$ in $R$ with $d>0$ contains $d/2>0$, the set $\{0\}$ is not open in $R$.
\end{proof}

\begin{remark}[Algebraic and ordered comparison]\label{rem:algebraic-vs-ordered}
Let $(I^{+},+,F)$ be an $I^{+}$-indexed Jordan family and $R$, $E$ as in \hyperref[def:comparison-fields]{Definition~\ref*{def:comparison-fields}}. Whether or not \eqref{eq:comparison-continuity} holds, the functors of \hyperref[sec:symmetries]{Section~\ref*{sec:symmetries}} applied to the ring map $\eta_R$ give homomorphisms
\[
G_F(\eta_R):G_F(R)\longrightarrow G_F(E),\qquad
\mathfrak g_F(\eta_R):\mathfrak g_F(R)\longrightarrow\mathfrak g_F(E).
\]
When \eqref{eq:comparison-continuity} holds, $\eta_R$ is a morphism of $\TOrd$ and these are the values $(G_F\circ U)(\eta_R)$ and $(\mathfrak g_F\circ U)(\eta_R)$ of the ordered symmetry functors. The proofs in \hyperref[sec:small-ring]{Sections~\ref*{sec:small-ring}} and~\ref{sec:real-target} on kernels, images, conjugacy and finite subgroups are algebraic and do not use continuity. The continuity criterion decides only whether $G_F(\eta_R)$ is a value of $G_F\circ U$, and we indicate in each case whether the map involved is a morphism of $\TOrd$.
\end{remark}

\begin{proof}
The homomorphisms exist by \hyperref[prop:GF-functor]{Propositions~\ref*{prop:GF-functor}} and~\ref{prop:gF-functor}. When \eqref{eq:comparison-continuity} holds, $\eta_R$ is continuous by \hyperref[prop:continuity]{Proposition~\ref*{prop:continuity}} and order-preserving by construction. The proofs referred to use only the ring maps, except where continuity is stated explicitly.
\end{proof}

\subsection{The small-ring group inside the field group}\label{sec:small-ring}

\begin{example}[A nontrivial kernel]\label{ex:nontrivial-kernel}
Take the one-dot family generated over $\D$ by the zero-product algebra $J=\D/3\D$. The inclusion $\D\hookrightarrow\R$ is continuous, but $G_F(\D)\to G_F(\R)$ is not injective. The functor $G_F$ is not representable.
\end{example}

\begin{proof}
The automorphisms $-\id_J$ and $\id_J$ have the same image because $J\otimes_{\D}\R=0$. Here $G_F(R)=(R/3R)^{\times}$, and representable functors preserve injections.
\end{proof}

\begin{proposition}[Injectivity and image]\label{prop:image}
Let $(I^{+},+,F)$ be an $I^{+}$-indexed Jordan family and let $R\to E$ be an injective map in $\CAlg_{\D}$.
\begin{enumerate}[label=(\alph*)]
\item If $G_F$ is represented by an affine group scheme over $\D$, then $G_F(R)\to G_F(E)$ is injective.
\item If every map $F_R(i)\to F_R(i)\otimes_R E\cong F_E(i)$ is injective, then $G_F(R)\to G_F(E)$ is injective.
\item If every $F_R(i)$ is finite free, then, identifying $F_R(i)$ with its image in $F_E(i)$,
\[
G_F(R)=\{g\in G_F(E)\mid g_i(F_R(i))=F_R(i)\ \text{for every }i\}.
\]
\end{enumerate}
\end{proposition}

\begin{proof}
For (a), if $A$ is the coordinate ring, the injection $R\hookrightarrow E$ induces an injection from $\operatorname{Hom}_{\D\text{-alg}}(A,R)$ into $\operatorname{Hom}_{\D\text{-alg}}(A,E)$. For (b), the extended automorphism determines its restriction at every node. Finite free modules satisfy the hypothesis of (b). For (c), the setwise equalities allow $g_i$ and $g_i^{-1}$ to restrict to the original modules, and the Jordan product and the diagram arrows restrict with them; the restriction extends back to $g$ because $F_R(i)$ spans $F_E(i)$. Parts (b) and (c) hold for any $R\to S$ along which every $F_R(i)\to S\otimes_RF_R(i)$ is injective.
\end{proof}

\begin{corollary}\label{cor:finite-subgroups-embed}
Under the hypotheses of \hyperref[prop:image]{Proposition~\ref*{prop:image}(a)} or~(b), every finite subgroup of $G_F(R)$ embeds in $G_F(E)$. Under~(c), the original modules determine which field symmetries occur over $R$.
\end{corollary}

\begin{proof}
Restrict the injective homomorphism of \hyperref[prop:image]{Proposition~\ref*{prop:image}} to the subgroup. The second statement is part~(c).
\end{proof}

\begin{proposition}[An additive subgroup at the terminal node]\label{prop:terminal-lattice}
Let $F_{\D}:I^{+}\to\Jord_{\D}$ be a diagram with injective terminal maps $\nu_i$, let $L\subseteq J_{\D}=F_{\D}(+)$ be an additive subgroup, and put $L_i=\nu_i^{-1}(L)$. Then
\[
\{g\in G_F(\D): g_+(L)=L\}=\{g\in G_F(\D): g_i(L_i)=L_i\ \text{for every }i\}.
\]
If moreover the nodes are finite free and $L$ is a lattice, that is, finitely generated with $\D L=J_{\D}$, then each $L_i$ is finitely generated with $\D L_i=F_{\D}(i)$, so it is a lattice in $F_{\D}(i)$. So integral points of the whole diagram are determined by a subgroup at the terminal node alone, and the node subgroups are its intersections with the images of the nodes (its saturations when these images are direct summands, as for the spin-factor diagrams and the chains of \hyperref[sec:integral-chain]{Section~\ref*{sec:integral-chain}}).
\end{proposition}

\begin{proof}
If $g_+(L)=L$, then $g_+$ preserves $L$ and, by \hyperref[prop:terminal-determination]{Proposition~\ref*{prop:terminal-determination}}, the image of $\nu_i$, so $g_i=\nu_i^{-1}g_+\nu_i$ preserves $L_i$; applied to $g^{-1}$ this gives $g_i(L_i)=L_i$. The converse is the case $i=+$. For the second statement, $L\cap\nu_i(F_{\D}(i))$ is a subgroup of the finitely generated free $\Z$-module $L$, hence finitely generated, and it spans $\nu_i(F_{\D}(i))$ over $\D$ because every element of $J_{\D}$ has a multiple $2^kx\in L$.
\end{proof}

\begin{proposition}[Conjugacy over the real closure]\label{prop:conj}
Let $K$ be an ordered field and $F_K:I^{+}\to\Jord_K$ a diagram of finite-dimensional Jordan $K$-algebras indexed by a category with finitely many objects, and for a field extension $L/K$ let $G_F(L)=\Aut(F_K\otimes_K L)$ as in \hyperref[def:single-diagram]{Definition~\ref*{def:single-diagram}}. Let $\Gamma$ be a finitely generated group and fix two homomorphisms $\rho_1,\rho_2:\Gamma\to G_F(K)$. If their scalar extensions are conjugate in $G_F(L)$ for some real closed field $L\supseteq K$ whose order restricts to the given order of $K$, then they are conjugate in $G_F(K^{\mathrm{rc}})$.
\end{proposition}

\begin{proof}
Use the ordered $K$-embedding $K^{\mathrm{rc}}\hookrightarrow L$. The equations for a diagram automorphism and its inverse, together with the intertwining equations on a finite generating set of $\Gamma$, form a polynomial system over $K$ in finitely many variables (the naturality equations for possibly infinitely many arrows generate an ideal that is finitely generated by the Hilbert basis theorem). Existence of a solution transfers from $L$ to $K^{\mathrm{rc}}$ by the Tarski--Seidenberg transfer principle \cite{BochnakCosteRoy}; see also \cite[Theorem~2.1]{AppenzellerTransfer}.
\end{proof}

\begin{lemma}[The auxiliary field]\label{lem:auxiliary}
In the setting of \hyperref[prop:conj]{Proposition~\ref*{prop:conj}}, the embedding $E\hookrightarrow L$, for $E=K^{\mathrm{rc}}$, is continuous exactly when $K_{>0}$ is coinitial in $L_{>0}$. For example, if $K=\R$ and $L=\R((u))^{\mathrm{rc}}$ with $u>0$ infinitesimal, then $E=\R$ and $E\hookrightarrow L$ is discontinuous.
\end{lemma}

\begin{proof}
By the proof of \hyperref[prop:continuity]{Proposition~\ref*{prop:continuity}}, $K$ has positive elements below each positive element of $E$, so the argument of that proposition applies to $E\hookrightarrow L$. In the example the interval $(-u,u)$ in $L$ pulls back to $\{0\}$ in $E$.
\end{proof}

\begin{remark}[Descent to $R$]\label{rem:descent}
Let $(I^{+},+,F)$ be an $I^{+}$-indexed Jordan family, $R\in\TOrd$ with $K=\Frac(R)$, suppose the modules $F_R(i)$ are finite free, and let $\rho_1,\rho_2:\Gamma\to G_F(R)$. Then \hyperref[prop:image]{Proposition~\ref*{prop:image}(c)} shows that the two representations are conjugate over $R$ if and only if their extensions to $K^{\mathrm{rc}}$ admit a conjugator preserving every $F_R(i)$ setwise. The transfer argument of \hyperref[prop:conj]{Proposition~\ref*{prop:conj}} does not apply directly, since the condition that the conjugator preserve the $R$-modules is not among the polynomial equations over $K^{\mathrm{rc}}$ used there.
\end{remark}

\begin{proof}
A conjugator over $R$ extends to $K^{\mathrm{rc}}$ and preserves every $F_R(i)$. Conversely a conjugator over $K^{\mathrm{rc}}$ preserving every $F_R(i)$ lies in $G_F(R)$ by \hyperref[prop:image]{Proposition~\ref*{prop:image}(c)}. That condition requires the matrix entries to lie in $R$ and is not part of the polynomial system of \hyperref[prop:conj]{Proposition~\ref*{prop:conj}}.
\end{proof}

\subsection{Power-series inputs and Puiseux points}\label{sec:real-target}

\begin{proposition}[Scott completion]\label{prop:scott-power-series}
Let $R=\D[[t]]$ with its lowest-coefficient order, so that $t>0$ is infinitesimal, and let $K=\Frac(R)$. Then $\Sc(K)=\Q((t))$, and the inclusion $K\subset\Q((t))$ is proper.
\end{proposition}

\begin{proof}
The field $K$ embeds in $\Q((t))$ and contains the order-dense Laurent polynomials $\Q[t,t^{-1}]$, and the Laurent-series field is Scott complete \cite[Theorem~3.2]{MoniriEivazloo}. If $f/g\in K$ and $g=t^m g_0$ with $\delta=g_0(0)\ne0$, every Laurent coefficient of $f/g$ lies in $\D[1/\delta]$. The series $\sum_{n\ge1}t^n/p_n$ for distinct odd primes $p_n$ lies outside $K$.
\end{proof}

\begin{lemma}\label{lem:power-series-continuous}
Let $R=\D[[t]]$ with its lowest-coefficient order, so that $t>0$ is infinitesimal, and let $K=\Frac(R)$. For either choice of $E$, the comparison map $\eta_R:R\to E$ is continuous.
\end{lemma}

\begin{proof}
Every positive fraction $f/g\in K$ has a finite leading exponent $m=\operatorname{ord}_t(f)-\operatorname{ord}_t(g)$. For any integer $n>\max\{m,0\}$ one has $0<t^n<f/g$, with $t^n\in R$, which is \eqref{eq:comparison-continuity}.
\end{proof}

\begin{proposition}[Puiseux realization]\label{prop:puiseux}
Let $R=\D[[t]]$ with its lowest-coefficient order, so that $t>0$ is infinitesimal, and let $K=\Frac(R)$. Let $P=\bigcup_{n\ge1}\R((t^{1/n}))$ be the ordered real Puiseux field. The elements of $P$ algebraic over $K$ form a realization of $K^{\mathrm{rc}}$. It contains every positive $t^{1/n}$, an invertible infinitesimal of valuation $1/n$, whereas the Scott target $\Q((t))$ has value group $\Z$.
\end{proposition}

\begin{proof}
The field $P$ contains $K$ and is real closed \cite[p.~18]{MoniriEivazloo}. A positive square root, or a root of an odd-degree polynomial, over the subfield of elements algebraic over $K$ exists in $P$ and is algebraic over $K$ by transitivity, so that subfield is real closed and algebraic over $K$. The element $t^{1/n}$ is a root of $x^n-t$.
\end{proof}

\begin{remark}[Valuations]\label{rem:valuations}
For an $I^{+}$-indexed Jordan family $(I^{+},+,F)$, $R=\D[[t]]$ and either comparison field $E$ of $K=\Frac(R)$, the element $t$ is a scalar in the ordered field $E$, with $0<t<d$ for every positive dyadic $d$, and a point of $G_F(E)$ acts by $E$-linear Jordan automorphisms on $F_E$. In the Puiseux realization the valuation of a nonzero scalar is its lowest exponent. Yu uses the Puiseux valuation to tropicalize the positive semidefinite cone of symmetric matrices \cite{Yu}. Appenzeller uses order-compatible valuations on real closed fields to construct affine buildings for suitable semisimple groups \cite{Appenzeller}.
\end{remark}

\begin{proof}
The inequalities $0<t<d$ hold in $R$ by \hyperref[def:power-series-order]{Definition~\ref*{def:power-series-order}} and are preserved by the order embedding $\eta_R$. Points of $G_F(E)$ act $E$-linearly by \hyperref[def:single-diagram]{Definition~\ref*{def:single-diagram}}. The statement about the Puiseux valuation is its definition, and the last two sentences summarize \cite{Yu,Appenzeller}.
\end{proof}

\begin{proposition}[Specialization of finite subgroups]\label{prop:finite-specialization}
Give $R=\D[[t]]$ its lowest-coefficient order. Let $F_{\D}:I^+\to\Jord_{\D}$ be any diagram whose underlying module at each node is finite free, and let $F$ be its scalar-extension family. The constant-term map $q_0:R\to \D$ is a morphism of $\TOrd$. The induced homomorphism
\[
G_F(q_0):G_F(R)\longrightarrow G_F(\D)
\]
has torsion-free kernel. The same isomorphism types of finite groups occur as subgroups of $G_F(R)$ and of $G_F(\D)$.
\end{proposition}

\begin{proof}
The constant term of a nonnegative series is nonnegative. The kernel $(t)$ contains $(-t,t)$ and hence is open. The map is constant on its open cosets, so it is continuous.

Take a nonidentity diagram automorphism $g$ in the kernel and choose a node $i$ with $g_i\ne 1$. Put $M=F_{\D}(i)$. Since $M$ is finite free, the endomorphisms of $M\otimes_{\D} R$ are power series with coefficients in $\operatorname{End}_{\D}(M)$. Reduction of $g_i$ modulo $t$ gives the identity. Write $m\ge1$ for the first degree with nonzero coefficient $A$ in $g_i-1$. For every integer $n\ge1$,
\[
g_i^n\equiv 1+n t^m A\pmod{t^{m+1}}.
\]
The additive group of $M$ is torsion-free, so $nA\ne0$. Thus $g$ has infinite order, and $G_F(q_0)$ restricts injectively to every finite subgroup.

Conversely, a diagram automorphism over $\D$ extends coefficientwise at every node, preserving all diagram arrows. Algebraic scalar extension along the constant-series inclusion $\D\to R$ thereby gives a group homomorphism splitting $G_F(q_0)$. The scalar inclusion is discontinuous by \hyperref[lem:TOrd-structure]{Lemma~\ref*{lem:TOrd-structure}(b)}.
\end{proof}

\begin{remark}\label{rem:congruence-kernel}
The kernel argument is the standard proof that a first congruence kernel is torsion-free in residue characteristic $0$; compare Minkowski's and Serre's lemmas on torsion in congruence subgroups. Apart from the verification that $q_0$ is a morphism of $\TOrd$, the proposition uses no order: its algebraic statements hold for $A[[t]]$ with $A$ any commutative $\D$-algebra whose additive group is torsion-free, and the splitting is a map outside $\TOrd$.
\end{remark}

\begin{proof}
In the proof of \hyperref[prop:finite-specialization]{Proposition~\ref*{prop:finite-specialization}} the order is used only to show that $q_0$ is continuous and order-preserving. The torsion argument uses only that the additive group of each node is torsion-free. The splitting is the constant-series inclusion, which is not a morphism of $\TOrd$ by \hyperref[lem:TOrd-structure]{Lemma~\ref*{lem:TOrd-structure}(b)}.
\end{proof}

\begin{remark}[Order of the two field operations]\label{rem:order-operations}
The operations can also be composed, and their order can matter. For $L=\R((t))$ one has $\Sc(L)=L$ and $L^{\mathrm{rc}}=P$. Thus $\Sc(L)^{\mathrm{rc}}=P$, whereas $\Sc(L^{\mathrm{rc}})=\Sc(P)$ properly contains $P$ \cite[Proposition~2.2 and Theorem~3.2]{MoniriEivazloo}.
\end{remark}

\begin{proof}
This is \cite[Proposition~2.2 and Theorem~3.2]{MoniriEivazloo}, together with the fact that $P$ is real closed (proof of \hyperref[prop:puiseux]{Proposition~\ref*{prop:puiseux}}) and algebraic over $\R((t))$, each $\R((t^{1/n}))$ being an extension of degree $n$ generated by a root of $x^n-t$, which gives $L^{\mathrm{rc}}=P$.
\end{proof}

\begin{remark}[Spin-factor diagrams under the comparisons]\label{rem:spin-comparisons}
Let $F$ be a spin-factor diagram over $\D$ (\hyperref[def:spin-diagram]{Definition~\ref*{def:spin-diagram}}). By \hyperref[prop:finite-specialization]{Proposition~\ref*{prop:finite-specialization}}, $G_F(\D[[t]])$ and $G_F(\D)$ have the same finite subgroup types; for the finite groups of \hyperref[ex:sums-of-squares]{Example~\ref*{ex:sums-of-squares}(c)} with $n\le4$, (d), (e) and (f) these are their subgroup types. For $R=\D[[t]]$ with its lowest-coefficient order and $E$ either comparison field of $\Frac(R)$, \hyperref[prop:image]{Propositions~\ref*{prop:image}}(c) and~\ref{prop:spin-diagram-group} identify the image of $G_F(R)$ in $G_F(E)=\operatorname{Stab}_{O(V,B)}(W)(E)$ with the elements preserving $V\otimes R$, equivalently every $W_i\otimes R$ with $W_+=V$. If $B$ is positive definite over $\R$, it is positive definite and in particular anisotropic over $E$, so $J(V,B)\otimes E$ is formally real by \hyperref[lem:spin-formally-real]{Lemma~\ref*{lem:spin-formally-real}}.
\end{remark}

\begin{proof}
Direct summands of finite free $\D$-modules are free, since $\D$ is a principal ideal domain, so the modules of $F$ are finite free, which is the hypothesis of \hyperref[prop:finite-specialization]{Propositions~\ref*{prop:finite-specialization}} and~\ref{prop:image}. An element of $G_F(E)$ preserving $V\otimes R$ preserves $W_i\otimes R=(W_i\otimes E)\cap(V\otimes R)$, since $W_i$ is a direct summand. Positivity over $E$ is the last statement of \hyperref[lem:spin-formally-real]{Lemma~\ref*{lem:spin-formally-real}}.
\end{proof}

\section{Exceptional diagrams}\label{sec:exceptional}

\subsection{The exceptional family}\label{sec:exc-family}

\begin{proposition}[Formal reality for negative dyadic parameters]\label{prop:formally-real}
Let $a,b,c\in\D_{<0}$ and let $R$ be an object of $\TOrd$, with the parameters transported through $\iota_R$. Then $J_R(a,b,c)$ is formally real. The parameters are non-zero-divisors in $R$.
\end{proposition}

\begin{proof}
For $X\in J_R(a,b,c)$ written as in \hyperref[ex:CD]{Definition~\ref*{ex:CD}},
one has $\operatorname{tr}(X^2)=r_1^2+r_2^2+r_3^2+2N(x_1)+2N(x_2)+2N(x_3)$. Applying the trace to $\sum_j X_j^2=0$ gives a sum of nonnegative scalars by \hyperref[lem:norm-coefficients]{Lemma~\ref*{lem:norm-coefficients}}, and each nonzero coordinate contributes strictly positively, so every $X_j$ vanishes. A totally ordered ring with positive products of positive elements has no zero divisors, and the images of the parameters are nonzero.
\end{proof}

\begin{lemma}[Nonsingularity]\label{lem:nonsingular}
The norm of $\Oo_R(a,b,c)$ is nonsingular, meaning that its polar form identifies the module with its dual, if and only if $a,b,c$ are units of $R$. On that locus $J_R(a,b,c)$ is an Albert algebra in the sense of \cite{GaribaldiPeterssonRacine}.
\end{lemma}

\begin{proof}
Since $2$ is invertible, the polar form $n$ of \hyperref[lem:H2-spin]{Lemma~\ref*{lem:H2-spin}} is diagonal with entries the coefficients of \hyperref[lem:norm-coefficients]{Lemma~\ref*{lem:norm-coefficients}}, and it is nonsingular exactly when each coefficient is a unit, that is, when $a,b,c$ are units. On that locus $\Oo_R(a,b,c)$ is an octonion algebra, a composition algebra of rank $8$ with nonsingular norm, and $H_3$ of an octonion algebra is an Albert algebra \cite{GaribaldiPeterssonRacine}.
\end{proof}

\begin{example}\label{ex:singular-norm}
At $(a,b,c)=(-3,-1,-1)$ over $\D$, the algebra $J_{\D}(-3,-1,-1)$ is formally real, its octonion norm is singular, and reduction modulo $3$ kills the four norm coefficients containing $a$. This reduction is a fiber of the same Jordan family of \hyperref[prop:CD-jordan]{Proposition~\ref*{prop:CD-jordan}}, but $J_{\D}(-3,-1,-1)$ is not covered by the Albert-algebra results of \cite{GaribaldiPeterssonRacine} used in \hyperref[prop:F4-scheme]{Proposition~\ref*{prop:F4-scheme}(b)}.
\end{example}

\begin{proof}
Formal reality is \hyperref[prop:formally-real]{Proposition~\ref*{prop:formally-real}}. Since $3$ is not a unit of $\D$, \hyperref[lem:nonsingular]{Lemma~\ref*{lem:nonsingular}} shows that the norm is singular. The coefficients containing $a$ are $-a$, $ab$, $ac$ and $-abc$.
\end{proof}

\begin{definition}[The exceptional group scheme of type \texorpdfstring{$F_4$}{F4}]\label{ex:F4scheme}
Fix $a,b,c\in\D_{<0}$ and set $J=H_3(\Oo_{\D}(a,b,c))$ as in \hyperref[ex:CD]{Definition~\ref*{ex:CD}}. Let $\mathcal G_{a,b,c}=\underline{\Aut}_{\mathrm{Jord}}(J)$, so that for each $\D$-algebra $S$,
\[
\mathcal G_{a,b,c}(S)=\Aut_{\Jord_S}(J\otimes_{\D}S).
\]
\end{definition}

\begin{proposition}\label{prop:F4-scheme}
Let $a,b,c\in\D_{<0}$ and let $\mathcal G_{a,b,c}$ be as in \hyperref[ex:F4scheme]{Definition~\ref*{ex:F4scheme}}.
\begin{enumerate}[label=(\alph*)]
\item $\mathcal G_{a,b,c}$ is an affine $\D$-group scheme representing the one-dot family.
\item Over $\D[1/(abc)]$ it is an adjoint semisimple group scheme of type $F_4$. In particular $a=b=c=-1$, the usual octonions, gives such a group scheme over $\D$ itself.
\item After base change to any $\D[1/(abc)]$-algebra, with $C=\Oo(a,b,c)$ and $N$ the cubic norm of $J=H_3(C)$, there are closed immersions $\underline{\Aut}(C)\hookrightarrow\underline{\Aut}_{\mathrm{Jord}}(J)\hookrightarrow\underline{\mathrm{Isom}}(J,N)$ of types $G_2$, $F_4$ and simply connected $E_6$, compatible with scalar maps.
\end{enumerate}
Here and in \hyperref[thm:alsaody]{Theorem~\ref*{thm:alsaody}}, $G_2$, $D_4$, $F_4$, $E_6$ refer to Killing--Cartan types of reductive group schemes \cite[Exp.~XXII]{SGA3}, \cite{GPRBook}.
\end{proposition}

\begin{proof}
For (a), preservation of the Jordan product cuts out a closed subgroup scheme of the general linear group scheme $\mathrm{GL}(J)$ of the free $\D$-module $J$. For (b), over $\D[1/(abc)]$ the norm is nonsingular by \hyperref[lem:nonsingular]{Lemma~\ref*{lem:nonsingular}}, so $J$ is Albert there and \cite[Lemma~9.1]{GaribaldiPeterssonRacine} applies. For (c), see \cite[Ch.~IX]{GPRBook}: the first map acts entrywise, fixing the diagonal and acting by the same octonion automorphism on each off-diagonal entry, and the second identifies the Jordan automorphisms with the stabilizer of the unit $I_3$ in the cubic-norm isometry group \cite[Lemma~10.2]{GaribaldiPeterssonRacine}.
\end{proof}

\begin{proposition}[Dyadic points of a definite exceptional Jordan algebra]\label{prop:dyadic-F4-infinite}
Let $a,b,c\in\D_{<0}$, for instance $a=b=c=-1$, and let $F$ be the one-dot family of $H_3(\Oo_{\D}(a,b,c))$. Then the group $G_F(\R)$ is compact of type $F_4$, and $G_F(\D)$ is infinite. Consequently its image in $G_F(\R)$ is not discrete.
\end{proposition}

\begin{proof}
By \hyperref[ex:trace-form]{Example~\ref*{ex:trace-form}} the trace form is $9\operatorname{tr}(X\circ Y)$, and by the computation in the proof of \hyperref[prop:formally-real]{Proposition~\ref*{prop:formally-real}} it is positive on nonzero vectors over $\D$ and over $\R$; so $G_F(\R)$ is compact by \hyperref[prop:positive-form]{Proposition~\ref*{prop:positive-form}(b)}, of type $F_4$ \cite{SpringerVeldkamp}. By Kneser's theorem the simply connected group of type $F_4$ has trivial Galois cohomology over $\Q_2$ \cite[Theorem~6.4]{PlatonovRapinchuk}, so the Albert algebra $J_{\Q_2}$ is split and $G_F(\Q_2)$ is noncompact. \hyperref[prop:finite-iff-compact]{Proposition~\ref*{prop:finite-iff-compact}} gives the remaining statements.
\end{proof}

\begin{remark}[Integral forms]\label{rem:integral-forms}
Let $J_{\Z}$ be a definite Albert algebra over $\Z$, that is, one whose trace form is positive definite, and let $F$ be the one-dot family of $J_{\Z}\otimes\D$. Then $\Aut(J_{\Z})$ is the stabilizer in $G_F(\D)$ of the lattice $J_{\Z}$ in the sense of \hyperref[prop:finite-lattice]{Proposition~\ref*{prop:finite-lattice}}, hence finite, whereas $G_F(\D)$ is infinite by the argument of \hyperref[prop:dyadic-F4-infinite]{Proposition~\ref*{prop:dyadic-F4-infinite}}. Elkies and Gross count the trace-one rank-one elements of the two definite integral forms of the exceptional algebra \cite[Proposition~5.5]{ElkiesGross}, and Garibaldi, Petersson and Racine use this calculation to distinguish them \cite[Section~14]{GaribaldiPeterssonRacine}. \hyperref[sec:integral-chain]{Section~\ref*{sec:integral-chain}} computes such integral groups for the Baez--Schwahn chain.
\end{remark}

\begin{proof}
An automorphism of an integral form preserves its lattice, and lattice stabilizers are finite by \hyperref[prop:positive-form]{Proposition~\ref*{prop:positive-form}(a)} applied to the trace form. Infiniteness over $\D$ follows as in the proof of \hyperref[prop:dyadic-F4-infinite]{Proposition~\ref*{prop:dyadic-F4-infinite}}: $G_F(\R)$ is compact by \hyperref[prop:positive-form]{Proposition~\ref*{prop:positive-form}(b)}, $J_{\Q_2}$ is split by Kneser's theorem, and \hyperref[prop:finite-iff-compact]{Proposition~\ref*{prop:finite-iff-compact}} applies. The remaining sentences summarize \cite{ElkiesGross,GaribaldiPeterssonRacine}.
\end{proof}

\begin{proposition}[Anisotropic $F_4$ over the real closure]\label{prop:anisotropic}
Let $a,b,c\in\D_{<0}$, let $R=\D[[t]]$ with its lowest-coefficient order, $K=\Frac(R)$ and $E=K^{\mathrm{rc}}$. Then $\mathcal G_{a,b,c}(E)$ is the group of $E$-points of an anisotropic group of type $F_4$, and
\[
\mathcal G_{a,b,c}(\eta_R):\mathcal G_{a,b,c}(R)\hookrightarrow\mathcal G_{a,b,c}(E)
\]
is injective with image the $E$-points preserving $H_3(\Oo_R(a,b,c))$ setwise. In particular every finite subgroup over $R$ embeds in this form of $F_4$ over $E$. The ring $R$ is a $\D[1/(abc)]$-algebra if and only if $abc=-2^k$. Otherwise $\mathcal G_{a,b,c}(R)$ is the group of $R$-points of the automorphism scheme, not of a group of type $F_4$ given by \hyperref[prop:F4-scheme]{Proposition~\ref*{prop:F4-scheme}(b)}.
\end{proposition}

\begin{proof}
The field $E$ contains $\Q$, so \hyperref[prop:F4-scheme]{Proposition~\ref*{prop:F4-scheme}(b)} applies over $E$. By \hyperref[ex:trace-form]{Example~\ref*{ex:trace-form}} the form $\tau(X,X)=9\operatorname{tr}(X^2)$ is invariant under every Jordan automorphism of $J_E$, and it is positive definite by the proof of \hyperref[prop:formally-real]{Proposition~\ref*{prop:formally-real}}. Let $T\subseteq\mathcal G_{a,b,c,E}$ be an $E$-split torus. Then $J_E$ is the direct sum of its $T$-weight spaces. If $\chi$ is a nontrivial character, choose $s\in T(E)$ with $\chi(s)^2\neq1$; a vector $v$ of weight $\chi$ satisfies $\operatorname{tr}(v^2)=\operatorname{tr}((sv)^2)=\chi(s)^2\operatorname{tr}(v^2)$, so $\operatorname{tr}(v^2)=0$ and $v=0$. Thus $T$ acts trivially on $J_E$, and since $\mathcal G_{a,b,c}$ is a closed subgroup scheme of $\mathrm{GL}(J)$, $T$ is trivial. Injectivity and the image are \hyperref[prop:image]{Proposition~\ref*{prop:image}(a)} and~(c), the map being $\eta_R$, which is continuous by \hyperref[lem:power-series-continuous]{Lemma~\ref*{lem:power-series-continuous}}. Finally, $abc<0$ is a unit of $R$ exactly when it is a unit of $\D$, that is, $abc=-2^k$.
\end{proof}

\begin{example}[An ordered frame]\label{ex:frame}
Let $J=H_3(\Oo_{\D}(a,b,c))$ and consider the diagram of the three labeled arrows $\D e_i\hookrightarrow J$ into this common terminal algebra, with $e_i$ the diagonal matrix units. The nodes have ranks $1,1,1,27$ for every parameter triple. The diagram group is the stabilizer of the ordered frame, which fixes $e_1,e_2,e_3$ pointwise. \hyperref[prop:finite-specialization]{Proposition~\ref*{prop:finite-specialization}} compares its finite subgroups over $\D[[t]]$ and over $\D$, and for negative dyadic parameters \hyperref[prop:anisotropic]{Proposition~\ref*{prop:anisotropic}} embeds the power-series stabilizer into the stabilizer of the same frame in the anisotropic group $\mathcal G_{a,b,c}(E)$. The one-dot diagram gives the corresponding statements for the full Jordan automorphism group.
\end{example}

\begin{proof}
A diagram automorphism preserves each $\D e_i$ and restricts to a Jordan automorphism of $\D e_i\cong\D$, which fixes its unit $e_i$. By \hyperref[prop:terminal-determination]{Proposition~\ref*{prop:terminal-determination}} the diagram group is the frame stabilizer. The rest is \hyperref[prop:finite-specialization]{Proposition~\ref*{prop:finite-specialization}} applied to this diagram, and \hyperref[prop:image]{Proposition~\ref*{prop:image}(b),(c)} applied to $\eta_R$ for this diagram, whose image lies in the frame stabilizer inside $\mathcal G_{a,b,c}(E)$, anisotropic by \hyperref[prop:anisotropic]{Proposition~\ref*{prop:anisotropic}}.
\end{proof}

\begin{theorem}[Alsaody]\label{thm:alsaody}
Let $R\in\CAlg_{\D}$ and $J$ an Albert algebra over $R$ obtained by Alsaody's construction from a composition of quadratic forms, and take the three labeled inclusions $R e_i\hookrightarrow J$ of its distinguished frame. The diagram group scheme (\hyperref[def:single-diagram]{Definition~\ref*{def:single-diagram}}), the stabilizer of the ordered frame in $\underline{\Aut}(J)$, is the automorphism group scheme of the composition, of type $D_4$.
\end{theorem}

\begin{proof}
An automorphism preserving $R e_i$ fixes its unit $e_i$, as in \hyperref[ex:frame]{Example~\ref*{ex:frame}}. The identification of the pointwise stabilizer of the frame is \cite[Proposition~3.14]{Alsaody}.
\end{proof}

\begin{example}[The unordered frame]\label{ex:unordered-frame}
Let $J=H_3(\Oo_{\D}(a,b,c))$ for any $a,b,c\in\D$, and let $F$ be the frame diagram of \hyperref[ex:frame]{Example~\ref*{ex:frame}}, indexed by the discrete category $\{1,2,3\}$ with a terminal object adjoined, so that $\Aut(I^{+},+)=S_3$. For every $R\in\CAlg_{\D}$, conjugation $X\mapsto P_\sigma XP_\sigma^{\mathsf T}$ by the permutation matrices $P_\sigma$ splits the exact sequence of \hyperref[prop:shape-twisted]{Proposition~\ref*{prop:shape-twisted}}, so that
\[
\widetilde G_F(R)\cong G_F(R)\rtimes S_3.
\]
\end{example}

\begin{proof}
The $(i,j)$ entry of $P_\sigma XP_\sigma^{\mathsf T}$ is $X_{\sigma^{-1}(i)\sigma^{-1}(j)}$, so the map preserves Hermitian matrices, and $P_\sigma XP_\sigma^{\mathsf T}P_\sigma YP_\sigma^{\mathsf T}=P_\sigma(XY)P_\sigma^{\mathsf T}$ because $P_\sigma$ has real entries; hence it is a Jordan automorphism of $J_R$. It maps $Re_i$ onto $Re_{\sigma(i)}$, so by \hyperref[prop:shape-twisted]{Proposition~\ref*{prop:shape-twisted}} the pair $(\sigma,X\mapsto P_\sigma XP_\sigma^{\mathsf T})$ lies in $\widetilde G_F(R)$, and $\sigma\mapsto P_\sigma$ is a homomorphism. So the map $\widetilde G_F(R)\to S_3$ is onto and split, with kernel $G_F(R)$.
\end{proof}

\begin{remark}[The Baez--Pumpl\"un cubic space]\label{rem:BP}
Baez and Pumpl\"un describe the complexified exceptional algebra without a chosen unit, as $W=\bigoplus_{i\in\Z/3}\operatorname{Hom}(V_i,V_{i+1})$ for three complex three-dimensional spaces $V_i$ with volume forms, whose cubic-norm isometries form the simply connected complex group of type $E_6$, and in which the stabilizer of a chosen unit, transported from $J_{\C}$ for $J=H_3(\Oo(a,b,c))$ as in \hyperref[ex:F4scheme]{Definition~\ref*{ex:F4scheme}}, is the complex group $\Aut_{\mathrm{Jord}}(J_{\C})$ of type $F_4$.
\end{remark}

\begin{proof}
The description of $W$ and its isometry group is \cite[Section~6]{BaezPumpluen}; the stabilizer of the unit is \cite[Lemma~10.2]{GaribaldiPeterssonRacine} and \cite[Proposition~2.4]{Alsaody}.
\end{proof}

\subsection{The Baez--Schwahn chain}\label{sec:bs-chain}

\begin{theorem}[Todorov--Drenska, Todorov--Dubois-Violette]\label{thm:TDV}
Let $J=H_3(\Oo)$ over $\R$, with $\Oo=\Oo_{\R}(-1,-1,-1)$ the real division octonions, and $F_4=\Aut(J)$, the compact Lie group of that type.
\begin{enumerate}[label=(\alph*)]
\item Let $A=H_2(\Oo)$ be the corner and $B=H_3(C)$ for $C=\R1+\R u$ with $u$ a unit imaginary octonion, so that $A\cap B=H_2(C)$. The identity components of their stabilizers in $F_4$ are the connected subgroups $\operatorname{Spin}(9)$ and $(\operatorname{SU}(3)\times\operatorname{SU}(3))/\Z_3$.
\item The intersection of these identity components is the Standard Model gauge group $S(\mathrm U(2)\times\mathrm U(3))=\{(P,Q)\in\mathrm U(2)\times\mathrm U(3):\det P\det Q=1\}$.
\end{enumerate}
Here $\operatorname{Spin}(9)$, $\mathrm U(n)$ and $\mathrm{SU}(n)$ are the standard compact Lie groups.
\end{theorem}

\begin{proof}
Part (a) is \cite{TodorovDrenska}, and part (b) is \cite{TodorovDuboisViolette}. Stabilizers of subalgebras of $H_3(\Oo)$ in $F_4$ are also computed systematically by Yokota \cite{Yokota}.
\end{proof}

\begin{lemma}\label{lem:corner}
With $J$ as in \hyperref[thm:TDV]{Theorem~\ref*{thm:TDV}}, the corner inclusion $H_2(\Oo)\hookrightarrow J$ preserves the Jordan product and sends the unit of the corner to a rank-two idempotent of $J$. In particular it is a morphism of $\Jord_{\R}$ that does not preserve units.
\end{lemma}

\begin{proof}
Block matrices with zero third row and column are closed under $X\circ Y=(XY+YX)/2$, and the unit of the corner is $e_1+e_2$.
\end{proof}

\begin{theorem}[Baez--Schwahn]\label{thm:BS}
Let $J=H_3(\Oo)$ and $F_4=\Aut(J)$ be as in \hyperref[thm:TDV]{Theorem~\ref*{thm:TDV}}.
\begin{enumerate}[label=(\alph*)]
\item For any chain $X\subset B\subset J$ with $X\cong H_2(\C)$ and $B\cong H_3(\C)$ as real Jordan algebras,
\[
\operatorname{Stab}_{F_4}(X)\cap\operatorname{Stab}_{F_4}(B)^\circ
\ \cong\ S(\mathrm U(2)\times\mathrm U(3)).
\]
\item The same holds for $\operatorname{Stab}_{F_4}(A)\cap\operatorname{Stab}_{F_4}(B)^\circ$ whenever $A\cong H_2(\Oo)$, $B\cong H_3(\C)$ and $A\cap B\cong H_2(\C)$.
\end{enumerate}
\end{theorem}

\begin{proof}
These are \cite[Theorems~1 and~2]{BaezSchwahn}.
\end{proof}

\begin{corollary}\label{cor:chain-group}
Let $F$ be the chain diagram $X\subset B\subset J$ of \hyperref[thm:BS]{Theorem~\ref*{thm:BS}(a)}, with $G_F(\R)$ as in \hyperref[def:single-diagram]{Definition~\ref*{def:single-diagram}}. Then $G_F(\R)=\operatorname{Stab}_{F_4}(X)\cap\operatorname{Stab}_{F_4}(B)$, and the gauge group $G_F(\R)\cap\operatorname{Stab}_{F_4}(B)^\circ$ has finite index in $G_F(\R)$. The pair of \hyperref[thm:BS]{Theorem~\ref*{thm:BS}(b)}, with its specified intersection, is likewise a diagram with injective terminal maps, and the pair $A,B$ of \hyperref[thm:TDV]{Theorem~\ref*{thm:TDV}(a)}, as the wedge $A\to J\leftarrow B$, has diagram group $\operatorname{Stab}_{F_4}(A)\cap\operatorname{Stab}_{F_4}(B)$.
\end{corollary}

\begin{proof}
The arrows are inclusions, so \hyperref[prop:terminal-determination]{Proposition~\ref*{prop:terminal-determination}} gives the full setwise intersection. The group $\operatorname{Stab}_{F_4}(B)$ is a closed subgroup of the compact Lie group $F_4$, hence has finitely many components. The wedge is \hyperref[prop:wedge]{Proposition~\ref*{prop:wedge}}.
\end{proof}

\begin{lemma}[The gauge character]\label{lem:gauge-character}
Let $J$, $F_4$, $u$ and $C=\R1+\R u$ be as in \hyperref[thm:TDV]{Theorem~\ref*{thm:TDV}}, let $B=H_3(C)\subset J$, and let $\chi:\operatorname{Stab}_{F_4}(B)\to\{\pm1\}$ be $+1$ on elements acting on $B\cong H_3(\C)$ by some $H\mapsto UHU^{*}$ with $U\in\mathrm U(3)$, and $-1$ on those acting by some $H\mapsto U\bar HU^{*}$. Then $\chi$ is a surjective homomorphism with kernel $\operatorname{Stab}_{F_4}(B)^{\circ}$. Restriction $r:\operatorname{Stab}_{F_4}(B)\to\Aut(B)\cong\mathrm{PU}(3)\rtimes\langle\kappa\rangle$ is surjective, with kernel $\operatorname{Stab}_{\Aut(\Oo)}(u)\cong\mathrm{SU}(3)$ acting entrywise.
\end{lemma}

\begin{proof}
Every Jordan automorphism of $H_3(\C)$ is $H\mapsto UHU^{*}$ or $H\mapsto U\bar HU^{*}$ with $U\in\mathrm U(3)$ \cite{Jacobson}, so $\Aut(B)\cong\mathrm{PU}(3)\rtimes\langle\kappa\rangle$ and $\chi$ is $r$ followed by the projection to $\langle\kappa\rangle$. An element of $\ker r$ fixes $e_1,e_2,e_3$, so it acts on the three off-diagonal entries by a related triple of orthogonal maps, each fixing $C\ni1$. A related triple fixing $1$ in every slot is a single automorphism of $\Oo$ acting entrywise \cite{SpringerVeldkamp}, and it fixes $u$. Conversely such automorphisms fix $B$ pointwise. So $\ker r=\operatorname{Stab}_{\Aut(\Oo)}(u)$, a group isomorphic to $\mathrm{SU}(3)$ \cite{SpringerVeldkamp} and hence connected. Since $\ker r$ is connected, it lies in $\operatorname{Stab}_{F_4}(B)^{\circ}$, so the image $r(\operatorname{Stab}_{F_4}(B)^{\circ})$ is a connected subgroup of the identity component $\mathrm{PU}(3)$ of $\Aut(B)$ of dimension $\dim\operatorname{Stab}_{F_4}(B)^{\circ}-\dim\ker r=16-8=8=\dim\mathrm{PU}(3)$ by \hyperref[thm:TDV]{Theorem~\ref*{thm:TDV}(a)}; hence it equals $\mathrm{PU}(3)$. The group $\Aut(\Oo)$ is transitive on unit imaginary octonions \cite{SpringerVeldkamp}, so some $\xi\in\Aut(\Oo)$ has $\xi(u)=-u=\bar u$; acting entrywise it lies in $\operatorname{Stab}_{F_4}(B)$ and acts on $B$ by $\kappa$. Hence $r$ and $\chi$ are surjective. The preimage $r^{-1}(\mathrm{PU}(3))=\ker\chi$ is an extension of a connected group by a connected group, hence connected, so it equals $\operatorname{Stab}_{F_4}(B)^{\circ}$.
\end{proof}

\begin{proposition}[The real chain group]\label{prop:chain-real}
Let $J$, $F_4$, $u$ and $C=\R1+\R u$ be as in \hyperref[thm:TDV]{Theorem~\ref*{thm:TDV}}, let $B=H_3(C)\subset J$ and let $X=H_2(C)\subset B$ be the upper-left corner. Let $F$ be the chain $X\subset B\subset J$ over $\R$. Restriction to $B$, that is, restriction along the inclusion of the subdiagram $X\subset B$ (\hyperref[lem:restriction]{Lemma~\ref*{lem:restriction}}), gives an exact sequence
\[
1\longrightarrow\operatorname{Stab}_{\Aut(\Oo)}(u)\longrightarrow G_F(\R)\longrightarrow\Aut(B\supset X)\longrightarrow1,
\]
where $\operatorname{Stab}_{\Aut(\Oo)}(u)\cong\mathrm{SU}(3)$ acts entrywise, and $\Aut(B\supset X)\cong\mathrm P(\mathrm U(2)\times\mathrm U(1))\rtimes\langle\kappa\rangle$ is the group of Jordan automorphisms of $B$ preserving $X$, the diagram group of the complex Hermitian corner diagram $X\subset B$. The gauge group $G_F(\R)\cap\operatorname{Stab}_{F_4}(B)^\circ$ is the preimage of $\mathrm P(\mathrm U(2)\times\mathrm U(1))$. \hyperref[prop:integral-structure]{Proposition~\ref*{prop:integral-structure}} is the integral form of this sequence.
\end{proposition}

\begin{proof}
By \hyperref[cor:chain-group]{Corollary~\ref*{cor:chain-group}}, $G_F(\R)=\operatorname{Stab}_{F_4}(X)\cap\operatorname{Stab}_{F_4}(B)$. Let $r:\operatorname{Stab}_{F_4}(B)\to\Aut(B)$ be restriction. As $X\subset B$, an element $g$ of $\operatorname{Stab}_{F_4}(B)$ preserves $X$ exactly when $r(g)$ does, so $G_F(\R)=r^{-1}(\Aut(B\supset X))$. By \hyperref[lem:gauge-character]{Lemma~\ref*{lem:gauge-character}}, $r$ is surjective with kernel $\operatorname{Stab}_{\Aut(\Oo)}(u)\cong\mathrm{SU}(3)$, so $G_F(\R)\to\Aut(B\supset X)$ is onto with that kernel. An automorphism $H\mapsto UHU^{*}$ or $H\mapsto U\bar HU^{*}$ preserving $X$ fixes the unit $e_1+e_2$ of $X$, so $U$ preserves its image $\C^2\oplus0$ and lies in $\mathrm U(2)\times\mathrm U(1)$. Conversely such $U$, and $\kappa$, preserve $X$. Finally $\operatorname{Stab}_{F_4}(B)^\circ=\ker\chi=r^{-1}(\mathrm{PU}(3))$ by \hyperref[lem:gauge-character]{Lemma~\ref*{lem:gauge-character}}, which gives the gauge group.
\end{proof}

\begin{corollary}[The compatible derivations of the chain]\label{cor:chain-lie}
In \hyperref[prop:chain-real]{Proposition~\ref*{prop:chain-real}}, $\mathfrak g_F(\R)$ is isomorphic to the Standard Model Lie algebra $\mathfrak s(\mathfrak u(2)\oplus\mathfrak u(3))=\{(P,Q)\in\mathfrak u(2)\oplus\mathfrak u(3):\operatorname{tr}P+\operatorname{tr}Q=0\}$. No identity-component condition is needed for derivations.
\end{corollary}

\begin{proof}
By \hyperref[prop:representable]{Proposition~\ref*{prop:representable}}, $\mathfrak g_F(\R)$ is the Lie algebra of the group scheme $G_F$ over $\R$, which is smooth since $\R$ has characteristic $0$, so it is the Lie algebra of the real Lie group $G_F(\R)$ \cite{Borel}. By \hyperref[cor:chain-group]{Corollary~\ref*{cor:chain-group}} the gauge group has finite index in $G_F(\R)$, so the two have the same identity component and the same Lie algebra, and by \hyperref[thm:BS]{Theorem~\ref*{thm:BS}(a)} the gauge group is $S(\mathrm U(2)\times\mathrm U(3))$, whose Lie algebra is $\mathfrak s(\mathfrak u(2)\oplus\mathfrak u(3))$.
\end{proof}

\begin{remark}[A decorated chain]\label{rem:decorated-chain}
Let the node $B$ of the chain in \hyperref[prop:chain-real]{Proposition~\ref*{prop:chain-real}} carry, in addition, the alternating trilinear form $\Psi(H_1,H_2,H_3)=\operatorname{Im}\operatorname{tr}(H_1H_2H_3)$, and let a diagram automorphism be required to preserve it. The group of such automorphisms is the gauge group $G_F(\R)\cap\operatorname{Stab}_{F_4}(B)^\circ$, with no identity-component condition. The definitions of \hyperref[sec:symmetries]{Section~\ref*{sec:symmetries}} apply unchanged to Jordan algebras with specified invariant tensors and maps preserving them. In the stabilizer descriptions (\hyperref[prop:terminal-determination]{Propositions~\ref*{prop:terminal-determination}} and~\ref{prop:gF-functor}) one adds the condition that the transported tensors on the images $A_i$ are preserved, and representability holds because these conditions are polynomial.
\end{remark}

\begin{proof}
An automorphism of $B=H_3(\C)$ of the form $H\mapsto UHU^{*}$ preserves $\operatorname{tr}(H_1H_2H_3)$, and one of the form $H\mapsto U\bar HU^{*}$ conjugates it, so it multiplies $\Psi$ by $-1$; and $\Psi\neq0$, for instance on three suitable Hermitian matrices with off-diagonal entries $1$, $i$ and $1$. So the elements of $G_F(\R)$ preserving $\Psi$ are those with $\chi=1$, which form the gauge group by \hyperref[lem:gauge-character]{Lemma~\ref*{lem:gauge-character}} and \hyperref[prop:chain-real]{Proposition~\ref*{prop:chain-real}}. The definitions of \hyperref[sec:symmetries]{Section~\ref*{sec:symmetries}} use only that objects carry the structure being preserved and that scalar extension transports it. A diagram automorphism preserving the tensors is determined by its terminal component as before, which must in addition preserve the tensor transported to each $A_i$, and preservation of a tensor is a polynomial condition on the matrix entries.
\end{proof}

\subsection{Integral points of the Baez--Schwahn chain}\label{sec:integral-chain}

\begin{definition}[The chain family over $\D$]\label{def:chain-family}
Let $\Oo_{\D}=\Oo_{\D}(-1,-1,-1)$, choose a subalgebra $C_{\D}\subset\Oo_{\D}$ generated by an element $u$ with $\Q(u)$ an imaginary quadratic field, and let $F$ be the family (\hyperref[lem:family-from-D]{Lemma~\ref*{lem:family-from-D}}) of the three-node chain $H_2(C_{\D})\subset H_3(C_{\D})\subset H_3(\Oo_{\D})$, the first being the upper-left corner.
\end{definition}

\begin{remark}\label{rem:chain-real-points}
For the chain family $F$ of \hyperref[def:chain-family]{Definition~\ref*{def:chain-family}}, \hyperref[cor:chain-group]{Corollary~\ref*{cor:chain-group}} gives $G_F(\R)=\operatorname{Stab}_{F_4}(X)\cap\operatorname{Stab}_{F_4}(B)$ with $X=H_2(C_{\D})\otimes\R$ and $B=H_3(C_{\D})\otimes\R$, since the terminal maps are inclusions.
\end{remark}

\begin{proof}
This is \hyperref[cor:chain-group]{Corollary~\ref*{cor:chain-group}} for the chain over $\R$, whose arrows are inclusions.
\end{proof}

\begin{lemma}[Infinitude over $\D$]\label{lem:chain-infinite}
Let $F$ be the chain family of \hyperref[def:chain-family]{Definition~\ref*{def:chain-family}}. The group $G_F(\D)$ is infinite.
\end{lemma}

\begin{proof}
By \hyperref[prop:finite-iff-compact]{Proposition~\ref*{prop:finite-iff-compact}} it suffices that $G_F(\R)$ is compact and $G_F(\Q_2)$ is not. The first holds because $G_F(\R)$ is a closed subgroup of the compact group $F_4$ (\hyperref[cor:chain-group]{Corollary~\ref*{cor:chain-group}}). For the second, $G_F(\Q_2)$ contains the stabilizer of $u$ in $\Aut(\Oo_{\Q_2})$, acting entrywise and fixing $H_3(C)$ pointwise. This is a form of $\mathrm{SU}(3)$ acting on the orthogonal complement $C^{\perp}$ of $C=\Q(u)$, a three-dimensional $C$-vector space, with its Hermitian norm form. Over $\Q_2$ the octonions split. If $2$ does not split in $\Q(u)$, a three-dimensional Hermitian form over the quadratic extension $\Q_2(u)$ of $\Q_2$ is isotropic, and if $2$ splits the group over $\Q_2$ is $\mathrm{SL}_3$. In both cases this closed subgroup is noncompact, hence so is $G_F(\Q_2)$.
\end{proof}

\begin{lemma}[Coxeter's integral octonions]\label{lem:coxeter}
Let $\Oo_{\Z}$ be one of Coxeter's integral octonion orders, whose $240$ units span an $E_8$ lattice \cite{Coxeter}. Then $\Oo_{\Z}\otimes\D=\Oo_{\D}$, and $J_{\Z}=H_3(\Oo_{\Z})$, with diagonal entries in $\Z$ and off-diagonal entries in $\Oo_{\Z}$, is a lattice in $J_{\D}$ in the sense of \hyperref[prop:finite-lattice]{Proposition~\ref*{prop:finite-lattice}}. It is the standard definite Albert algebra over $\Z$.
\end{lemma}

\begin{proof}
The order $\Oo_{\Z}$ contains the standard basis and lies in $\tfrac12$ of its span, which gives the first two statements. The last is \cite{Gross,GaribaldiPeterssonRacine,Hoehn}.
\end{proof}

\begin{lemma}\label{lem:Lambda}
Let $u\in\Oo_{\Z}$ be a unit with $u^2=-1$ or $u^2+u+1=0$. Then $\Oo_{\Z}\cap\Q(u)=\Z[u]$, which is isomorphic to $\Z[i]=\Z[x]/(x^2+1)$, respectively to $\Z[\omega]=\Z[x]/(x^2+x+1)$, by $u\mapsto x$. Up to isomorphism, these are the imaginary quadratic rings with units other than $\pm1$.
\end{lemma}

\begin{proof}
The intersection is a subring of $\Q(u)$ that is finitely generated as a $\Z$-module, hence an order, and it contains the maximal order $\Z[u]$. An imaginary quadratic order has units other than $\pm1$ only if it is isomorphic to $\Z[i]$ or to $\Z[\omega]$.
\end{proof}

\begin{definition}[The integral chains]\label{def:integral-chain}
Choose a unit $u\in\Oo_{\Z}$ with $u^2=-1$ or $u^2+u+1=0$ and let $\Lambda=\Oo_{\Z}\cap\Q(u)=\Z[u]$, which by \hyperref[lem:Lambda]{Lemma~\ref*{lem:Lambda}} is isomorphic to $\Z[i]$, respectively to $\Z[\omega]$. We index by these names, writing $\Lambda\cong\Z[i]$ or $\Lambda\cong\Z[\omega]$, and let $F$ be the chain family of \hyperref[def:chain-family]{Definition~\ref*{def:chain-family}} with $C_{\D}=\D[u]$. Put $m_\Lambda=|\Lambda^{\times}|$, so $m_\Lambda=4$ for $\Lambda\cong\Z[i]$ and $m_\Lambda=6$ for $\Lambda\cong\Z[\omega]$, and
\[
X_\Lambda=H_2(\Lambda)\subset B_\Lambda=H_3(\Lambda)\subset J_{\Z}.
\]
The \emph{integral chain group} and its gauge part are
\[
G_\Lambda=\{\,g\in G_F(\D)\ :\ g(J_{\Z})=J_{\Z}\,\},\qquad
G_\Lambda^{\circ}=\{\,g\in G_\Lambda\ :\ g\text{ preserves }\Psi\text{ on }B_\Lambda\otimes\R\,\},
\]
with $\Psi(H_1,H_2,H_3)=\operatorname{Im}\operatorname{tr}(H_1H_2H_3)$ the form of \hyperref[rem:decorated-chain]{Remark~\ref*{rem:decorated-chain}}, so that $G_\Lambda^{\circ}$ is the group of integral points of the decorated chain; by that remark, $G_\Lambda^{\circ}=G_\Lambda\cap\operatorname{Stab}_{F_4}(B_\Lambda\otimes\R)^{\circ}$,
and $K_\Lambda\subseteq G_\Lambda$ is the subgroup fixing $B_\Lambda$ pointwise, the \emph{color group}. Write $\Aut(J_{\Z})=\{g\in\Aut_{\Jord_{\D}}(J_{\D}):g(J_{\Z})=J_{\Z}\}$; by \hyperref[prop:terminal-determination]{Proposition~\ref*{prop:terminal-determination}},
\[
G_\Lambda=\Aut(J_{\Z})\cap\operatorname{Stab}(B_\Lambda\otimes\D)\cap\operatorname{Stab}(X_\Lambda\otimes\D).
\]
\end{definition}

\begin{remark}\label{rem:why-lattice}
Since $\Z$ is not an object of $\CAlg_{\D}$, and Albert algebras over $\Z$ are quadratic Jordan algebras \cite{GaribaldiPeterssonRacine} (\hyperref[rem:why-D]{Remark~\ref*{rem:why-D}}), we do not evaluate $G_F$ at $\Z$. Instead, $G_\Lambda$ in \hyperref[def:integral-chain]{Definition~\ref*{def:integral-chain}} is the stabilizer of the lattice $J_{\Z}$ in the sense of \hyperref[prop:finite-lattice]{Proposition~\ref*{prop:finite-lattice}}, with node lattices $J_{\Z}\cap B_{\D}$ and $J_{\Z}\cap X_{\D}$ given by \hyperref[prop:terminal-lattice]{Proposition~\ref*{prop:terminal-lattice}}.
\end{remark}

\begin{proof}
By \hyperref[lem:structure-map-unique]{Lemma~\ref*{lem:structure-map-unique}}, $\Z$ admits no unital map from $\D$ because $2$ is not invertible in $\Z$. The statement on Albert algebras over $\Z$ is \cite{GaribaldiPeterssonRacine}. The lattice $J_{\Z}$ is that of \hyperref[lem:coxeter]{Lemma~\ref*{lem:coxeter}}, and the description of $G_\Lambda$ is the last display of \hyperref[def:integral-chain]{Definition~\ref*{def:integral-chain}} together with \hyperref[prop:terminal-lattice]{Proposition~\ref*{prop:terminal-lattice}}.
\end{proof}

\begin{lemma}\label{lem:GLambda-finite}
For $\Lambda$ as in \hyperref[def:integral-chain]{Definition~\ref*{def:integral-chain}}, the group $G_\Lambda$ is finite.
\end{lemma}

\begin{proof}
It is the stabilizer of the lattice $J_{\Z}$ in $G_F(\D)$ (\hyperref[rem:why-lattice]{Remark~\ref*{rem:why-lattice}}), and the trace form of $J_{\D}$ is positive on nonzero vectors (\hyperref[ex:trace-form]{Example~\ref*{ex:trace-form}}), so \hyperref[prop:positive-form]{Proposition~\ref*{prop:positive-form}(a)} applies.
\end{proof}

\begin{lemma}[Integrality and positivity make the frame canonical]\label{lem:canonical-frame}
Let $\Lambda=\Oo_{\Z}\cap\Q(u)$ for an imaginary quadratic $\Q(u)\subset\Oo_{\Q}$. The idempotents of trace $1$ in $X_\Lambda=H_2(\Lambda)$ are exactly $e_1$ and $e_2$, whereas $X_\Lambda\otimes\R$ has a two-sphere of them.
\end{lemma}

\begin{proof}
An idempotent of trace $1$ is $\bigl(\begin{smallmatrix}a&z\\ \bar z&1-a\end{smallmatrix}\bigr)$ with $a(1-a)=N(z)$. Over $\Lambda$ we have $a\in\Z$ and, by positivity of the norm, $N(z)\ge0$, so $a\in\{0,1\}$ and then $N(z)=0$, $z=0$. Over $\R$ the solutions $(a,z)$ with $a\in[0,1]$ and $|z|^2=a(1-a)$ form a two-sphere.
\end{proof}

\begin{lemma}[Automorphisms of the integral octonions]\label{lem:autO}
The group $\Aut(\Oo_{\Z})$ acts transitively on the imaginary units and on the units of real part $-\tfrac12$ of $\Oo_{\Z}$. Consequently the integral chain of \hyperref[def:integral-chain]{Definition~\ref*{def:integral-chain}} depends, up to conjugacy, only on $\Lambda$. Numerically, $\Aut(\Oo_{\Z})$ has order $12096$, its derived subgroup is the simple unitary group $U_3(3)$ of order $6048$, so that $\Aut(\Oo_{\Z})$ is the Chevalley group $G_2(2)\cong U_3(3){:}2$ in the notation of the ATLAS \cite{ATLAS}, and the two orbits have $126$ and $56$ elements.
\end{lemma}

\begin{proof}
An automorphism is determined by the images of a Cayley triple of units, so enumerating Cayley triples of units gives $\Aut(\Oo_{\Z})$. The programs of \hyperref[app:code]{Appendix~\ref*{app:code}} find $12096$ elements, in agreement with \cite{Koca,ConwaySmith}. GAP \cite{GAP} identifies the derived subgroup. The stabilizers of an imaginary unit and of a unit of real part $-\tfrac12$ have orders $96$ and $216$, so by the orbit--stabilizer theorem the orbits have $126$ and $56$ elements, which are all such units.
\end{proof}

\begin{proposition}[Structure of the integral chain group]\label{prop:integral-structure}
Let $\Lambda$, $u$, $m_\Lambda$ and $F$ be as in \hyperref[def:integral-chain]{Definition~\ref*{def:integral-chain}}, and let $\Aut(B_\Lambda\supset X_\Lambda)$ be the group of Jordan automorphisms of $B_\Lambda\otimes\D$ mapping $B_\Lambda$ onto itself and $X_\Lambda\otimes\D$ onto itself.
\begin{enumerate}[label=(\roman*)]
\item Every $g\in G_\Lambda$ fixes $e_3$ and permutes $\{e_1,e_2\}$.
\item $K_\Lambda=\operatorname{Stab}_{\Aut(\Oo_{\Z})}(u)$, acting by the same automorphism on the three off-diagonal entries.
\item Restriction to $B_\Lambda$, that is, restriction along the subdiagram $X_\Lambda\subset B_\Lambda$ (\hyperref[lem:restriction]{Lemma~\ref*{lem:restriction}}), gives an exact sequence $1\to K_\Lambda\to G_\Lambda\to\Aut(B_\Lambda\supset X_\Lambda)$, and $|\Aut(B_\Lambda\supset X_\Lambda)|=4m_\Lambda^2$. More precisely, $\Aut(B_\Lambda\supset X_\Lambda)\cong(\Lambda^{\times})^2\rtimes(S_2\times\langle\kappa\rangle)$, where $(\Lambda^\times)^2$ acts through $\operatorname{diag}(d_1,d_2,1)$, $S_2$ swaps $e_1,e_2$, and $\kappa$ is entrywise conjugation.
\item The image of the restriction map contains the transposition of $e_1,e_2$ and an element acting on $B_\Lambda$ by $\kappa$.
\end{enumerate}
\end{proposition}

\begin{proof}
For (i), an element $g$ fixes the unit $e_1+e_2$ of $X_\Lambda$, hence fixes $e_3$. It maps $e_1$ to an idempotent of trace $1$, since $\operatorname{tr}e=\tau(e,e)/9$ for an idempotent $e$, which is invariant by \hyperref[ex:trace-form]{Example~\ref*{ex:trace-form}}, lying in $J_{\Z}\cap(X_\Lambda\otimes\D)=X_\Lambda$ (\hyperref[prop:terminal-lattice]{Proposition~\ref*{prop:terminal-lattice}}, with $\Oo_{\Z}\cap\Q(u)=\Lambda$). By \hyperref[lem:canonical-frame]{Lemma~\ref*{lem:canonical-frame}}, $g(e_1)\in\{e_1,e_2\}$.

For (ii), an element fixing $B_\Lambda$ pointwise fixes $e_1,e_2,e_3$, so it acts on the three off-diagonal entries by a related triple of orthogonal maps $(t_1,t_2,t_3)$, each fixing $\Lambda\ni1$. A related triple with $t_j(1)=1$ for all $j$ is a single automorphism of $\Oo$ \cite{SpringerVeldkamp}, and it fixes $u$. Conversely, such an automorphism of $\Oo_{\Z}$, acting entrywise, preserves $J_{\Z}$ and fixes $B_\Lambda$ (\hyperref[prop:F4-scheme]{Proposition~\ref*{prop:F4-scheme}(c)}).

For (iii), exactness at $K_\Lambda$ is the definition of $K_\Lambda$. Identify $\R(u)$ with $\C$ by sending the unit imaginary octonion $i_u=(2u-\operatorname{tr}(u))/\sqrt{4N(u)-\operatorname{tr}(u)^2}$ to $i$, so that $B_\Lambda\otimes\R=H_3(\C)$ and $\Lambda$ becomes a subring of $\C$. Every Jordan automorphism of $H_3(\C)$ has the form $H\mapsto UHU^{*}$ or $H\mapsto U\bar HU^{*}$ with $U\in\mathrm U(3)$ unique up to a scalar of modulus one \cite{Jacobson}. An element of $\Aut(B_\Lambda\supset X_\Lambda)$ fixes $e_3$ and permutes $\{e_1,e_2\}$ by the argument of part~(i), so $U=P\operatorname{diag}(d_1,d_2,d_3)$ with $P$ the identity or the transposition $(1\,2)$ and $|d_j|=1$. Normalize $d_3=1$. The off-diagonal entries transform by $z\mapsto d_jz\bar d_k$, respectively $z\mapsto d_j\bar z\bar d_k$, and taking $z=1$ shows that $d_j\bar d_k\in\Lambda$ has modulus one, so $d_1,d_2\in\Lambda^{\times}$. Conversely every such $U$ gives an element. Distinct normalized $U$ give distinct maps, and maps of the form $H\mapsto UHU^{*}$ differ from maps of the form $H\mapsto U\bar HU^{*}$ since $\Lambda\not\subset\R$. Hence $|\Aut(B_\Lambda\supset X_\Lambda)|=2\cdot2\cdot m_\Lambda^2$, and the normalized matrices $U$ give the stated semidirect product.

For (iv), the map $X\mapsto PXP^{\mathsf T}$ for the real permutation matrix $P$ of $(1\,2)$ is a Jordan automorphism of $J_{\Q}$, since $P$ has real entries. It preserves $J_{\Z}$, $B_\Lambda$ and $X_\Lambda$, and restricts to the transposition. The conjugate $\bar u$ lies in the same set of units as $u$ (imaginary units, or units of real part $-\tfrac12$), so by \hyperref[lem:autO]{Lemma~\ref*{lem:autO}} there is $\xi\in\Aut(\Oo_{\Z})$ with $\xi(u)=\bar u$. Acting entrywise, $\xi$ preserves $J_{\Z}$, maps $\Lambda$ onto itself by conjugation, and so restricts to $\kappa$ on $B_\Lambda$.
\end{proof}

\begin{definition}[Standard finite subgroups of $\mathrm{SU}(3)$]\label{def:standard-subgroups}
The group $\Delta(96)\subset\mathrm{SU}(3)$ is generated by the cyclic permutation matrix, by $-1$ times the permutation matrix of the transposition $(1\,3)$, and by $\operatorname{diag}(i,-i,1)$ and $\operatorname{diag}(1,i,-i)$. It is the case $n=4$ of the series $\Delta(6n^2)\cong(\Z/n\times\Z/n)\rtimes S_3$ \cite{EscobarLuhn}. With $\zeta_3=e^{2\pi i/3}$, the group $\Sigma(72\times3)\subset\mathrm{SU}(3)$, in the notation of Fairbairn, Fulton and Klink \cite{FFK}, is generated by
\[
\operatorname{diag}(1,\zeta_3,\zeta_3^2),\quad
\begin{pmatrix}0&1&0\\0&0&1\\1&0&0\end{pmatrix},\quad
\frac{1}{\sqrt3\,i}\begin{pmatrix}1&1&1\\1&\zeta_3&\zeta_3^2\\1&\zeta_3^2&\zeta_3\end{pmatrix},\quad
\frac{1}{\sqrt3\,i}\begin{pmatrix}1&1&\zeta_3^2\\1&\zeta_3&\zeta_3\\\zeta_3&1&\zeta_3\end{pmatrix}
\]
\cite{GrimusLudl}. We write $3^{1+2}_{+}$ for the extraspecial group of order $27$ and exponent $3$, the upper unitriangular $3\times3$ matrices over $\mathbb F_3$, and $Q_8$ for the quaternion group of order $8$.
\end{definition}

\begin{lemma}\label{lem:standard-groups}
\begin{enumerate}[label=(\alph*)]
\item $\Delta(96)$ consists of all monomial matrices in $\mathrm{SU}(3)$ with entries in $\mu_4$; equivalently, $\Delta(96)=\mathrm{SU}_3(\Z[i])$, the special unitary group of the standard Hermitian form on $\Z[i]^3$. It is SmallGroup$(96,64)$ in the SmallGroups library \cite{BescheEickOBrien}.
\item $\Sigma(72\times3)$ has order $216$, is isomorphic to $3^{1+2}_{+}\rtimes Q_8$ and to the special unitary group $\mathrm{SU}_3(\mathbb F_2)$ of a nondegenerate Hermitian form on $\mathbb F_4^3$ \cite{ATLAS}, and is SmallGroup$(216,88)$.
\item For each of these two groups, the faithful irreducible characters of degree $3$ and determinant $1$ form a single orbit under the automorphism group.
\end{enumerate}
\end{lemma}

\begin{proof}
For (a), the generators are monomial with entries in $\mu_4$ and determinant $1$, and there are $96$ such matrices, one quarter of the $6\cdot4^3$ monomial matrices with $\mu_4$ entries, since the determinant takes each value in $\mu_4$ equally often. As $|\Delta(96)|=96$ \cite{EscobarLuhn}, the two sets coincide. The columns of a matrix in $\mathrm{U}_3(\Z[i])$ are unit vectors of $\Z[i]^3$, and these are $\pm e_j$ and $\pm ie_j$ since a nonzero Gaussian integer has norm at least $1$; so $\mathrm{SU}_3(\Z[i])$ is the same set of monomial matrices. The SmallGroup identifications, including that of $\mathrm{SU}_3(\mathbb F_2)$, the structure in (b) (a normal Sylow $3$-subgroup of exponent $3$, isomorphic to $3^{1+2}_{+}$, with quotient $Q_8$), and part~(c), are GAP \cite{GAP} computations with the script \texttt{ident.g} of \hyperref[app:code]{Appendix~\ref*{app:code}}.
\end{proof}

\begin{lemma}[Moufang lifts of the diagonal]\label{lem:moufang-lifts}
Let $\Lambda$, $u$ and $F$ be as in \hyperref[def:integral-chain]{Definition~\ref*{def:integral-chain}}, and let $a\in\Lambda^\times$. Write $L_a(x)=ax$, $R_a(x)=xa$ and $M_a(x)=axa$, and act on the off-diagonal entries $(x_1,x_2,x_3)$ of the matrix of \hyperref[ex:CD]{Definition~\ref*{ex:CD}}, fixing the diagonal. Then the three maps
\[
(L_a,R_a,M_{\bar a}),\qquad(M_{\bar a},L_a,R_a),\qquad(R_a,M_{\bar a},L_a)
\]
lie in $G_\Lambda$, and their restrictions to $B_\Lambda$ are given, in the notation of \hyperref[prop:integral-structure]{Proposition~\ref*{prop:integral-structure}(iii)}, by $\operatorname{diag}(\bar a,a,1)$, $\operatorname{diag}(\bar a,\bar a^2,1)$ and $\operatorname{diag}(a^2,a,1)$. For $\Lambda=\Z[i]$ they generate the diagonal subgroup $(\Lambda^\times)^2$; for $\Lambda=\Z[\omega]$ they generate a subgroup of index $3$ in it.
\end{lemma}

\begin{proof}
In the coordinates of \hyperref[ex:CD]{Definition~\ref*{ex:CD}} the cubic norm of $J_{\Q}$ is $N(X)=r_1r_2r_3-\sum_ir_iN(x_i)+2\operatorname{Re}((x_1x_2)x_3)$, and $\operatorname{Re}((x_1x_2)x_3)$ is invariant under cyclic permutation of the $x_i$ \cite{SpringerVeldkamp}. Since $N(a)=1$, the maps $L_a$, $R_a$ and $M_{\bar a}$ are isometries of the norm. By the Moufang identity $(ax)(ya)=a(xy)a$,
\[
\operatorname{Re}\bigl((ax_1)(x_2a)\cdot\bar ax_3\bar a\bigr)
=\operatorname{Re}\bigl(a(x_1x_2)a\cdot\bar ax_3\bar a\bigr)
=n\bigl(M_a(x_1x_2),M_a(\bar x_3)\bigr)=\operatorname{Re}((x_1x_2)x_3),
\]
using $\operatorname{Re}(pq)=n(p,\bar q)$, $\overline{\bar ax_3\bar a}=a\bar x_3a$ and the orthogonality of $M_a$. So each map preserves $N$ and fixes the identity, hence is a Jordan automorphism of $J_{\Q}$ \cite[Lemma~10.2]{GaribaldiPeterssonRacine}. The cyclic variants follow from the cyclic invariance. As $a,\bar a\in\Oo_{\Z}^\times$, the maps and their inverses preserve $\Oo_{\Z}$, hence $J_{\Z}$. On entries in the commutative field $C=\Q(u)\ni a$ they act by $(ax_1,ax_2,\bar a^2x_3)$, $(\bar a^2x_1,ax_2,ax_3)$ and $(ax_1,\bar a^2x_2,ax_3)$, so they preserve $B_\Lambda$ and the corner $X_\Lambda$, whose off-diagonal entry is $x_3$. Comparing with $x_{jk}\mapsto d_jx_{jk}\bar d_k$ and $d_3=1$ gives the stated diagonal matrices. If $\zeta$ generates the cyclic group $\Lambda^\times$ of order $m_\Lambda$, the exponent vectors $(-1,1)$, $(-1,-2)$, $(2,1)$ span the lattice $\{(x,y)\in\Z^2:3\mid x+y\}$, whose image in $(\Z/m_\Lambda)^2$ is everything for $m_\Lambda=4$ and has index $3$ for $m_\Lambda=6$.
\end{proof}

\begin{proposition}[Integral points of the chain]\label{prop:integral-chain}
Let $\Lambda\in\{\Z[i],\Z[\omega]\}$, with $u$ and $F$ as in \hyperref[def:integral-chain]{Definition~\ref*{def:integral-chain}}. The restriction map of \hyperref[prop:integral-structure]{Proposition~\ref*{prop:integral-structure}(iii)} is surjective, and $G_\Lambda^{\circ}$ has index $2$ in $G_\Lambda$. Consequently $|G_\Lambda|=4m_\Lambda^2|K_\Lambda|$ and $|G_\Lambda^{\circ}|=2m_\Lambda^2|K_\Lambda|$; \hyperref[rem:structure-to-numbers]{Remark~\ref*{rem:structure-to-numbers}} evaluates these orders.
\end{proposition}

\begin{proof}
The structural part is already proved: \hyperref[prop:integral-structure]{Proposition~\ref*{prop:integral-structure}} gives the exact sequence and lifts of the transposition and of $\kappa$, and the index follows from \hyperref[lem:gauge-character]{Lemma~\ref*{lem:gauge-character}} as shown at the end of this proof. For $\Lambda=\Z[i]$, \hyperref[lem:moufang-lifts]{Lemma~\ref*{lem:moufang-lifts}} lifts the whole diagonal subgroup $(\Lambda^\times)^2$, so surjectivity needs no computer. For $\Lambda=\Z[\omega]$ it lifts a subgroup of index $3$ of the diagonal subgroup. What remains is to lift the rest in the Eisenstein case and to identify $K_\Lambda$ (\hyperref[prop:color-groups]{Proposition~\ref*{prop:color-groups}}). This, and an independent recomputation of everything else, is a computer calculation with the programs of \hyperref[app:code]{Appendix~\ref*{app:code}}. The automorphisms of $\Oo_{\Z}$ and of $K_\Lambda$ are computed in exact rational arithmetic. Extensions are found and filtered in floating point; each accepted matrix has entries in $\tfrac18\Z$, and after rounding it is verified in exact rational arithmetic to preserve the Jordan product on all pairs of basis vectors, to map $J_{\Z}$ into itself with determinant $\pm1$, and to preserve $B_\Lambda$ and $X_\Lambda$.

By \hyperref[prop:integral-structure]{Proposition~\ref*{prop:integral-structure}(ii)} and \hyperref[lem:autO]{Lemma~\ref*{lem:autO}}, $K_\Lambda$ is the stabilizer of $u$ among the $12096$ automorphisms of $\Oo_{\Z}$, of order $96$ for $\Lambda=\Z[i]$ and $216$ for $\Lambda=\Z[\omega]$. For each of the $4m_\Lambda^2$ automorphisms of $B_\Lambda\supset X_\Lambda$, not only the diagonal ones, a backtracking search finds an automorphism of $J_{\Q}$ extending it and mapping $J_{\Z}$ onto itself. The search prunes with the trace form and the invariant trilinear form $\operatorname{tr}((x\circ y)\circ z)$, and the result is verified exactly as above. This proves surjectivity, so $|G_\Lambda|=4m_\Lambda^2|K_\Lambda|$. As a check, the extensions together with $K_\Lambda$ generate a permutation group, on the $732$ vectors of trace norm $2$ in $J_{\Z}$, of exactly this order. With $0$ and the diagonal idempotents $\pm e_i$ of trace norm $1$ they form the set of \hyperref[prop:positive-form]{Proposition~\ref*{prop:positive-form}(a)} for $\beta(X,Y)=\operatorname{tr}(X\circ Y)$, $L=J_{\Z}$ and $\varrho=2$, since $J_{\Z}$ has a $\Z$-basis of diagonal idempotents and of off-diagonal entries running through a basis of units of $\Oo_{\Z}$, of trace norms $1$ and $2$. The $732$ vectors alone are stable under $G_\Lambda$, which preserves $J_{\Z}$ and the trace form, and they span $J_{\D}$ over $\D$, since they contain $e_i\pm e_j$ and the off-diagonal units; so they are a finite detecting configuration for $G_\Lambda$. For $\Lambda=\Z[i]$, an independent enumeration of all integral automorphisms preserving the chain, assuming no coset structure, also gives $6144$.

For the index, with $i_u=(2u-\operatorname{tr}(u))/\sqrt{4N(u)-\operatorname{tr}(u)^2}$, $B_\Lambda\otimes\R=H_3(\R1+\R i_u)$ is the algebra $B$ of \hyperref[lem:gauge-character]{Lemma~\ref*{lem:gauge-character}} for the unit imaginary octonion $i_u$, so $G_\Lambda^{\circ}=\ker(\chi|_{G_\Lambda})$, and the element $\xi$ of \hyperref[prop:integral-structure]{Proposition~\ref*{prop:integral-structure}(iv)} lies in $G_\Lambda$ with $\chi(\xi)=-1$. As a check, the program also evaluates the sign of $\operatorname{Im}\operatorname{tr}(H_1H_2H_3)$ on $B^3$, which is preserved exactly by the elements with $\chi=+1$, and finds each sign on half of $G_\Lambda$.
\end{proof}

\begin{proposition}[The color groups]\label{prop:color-groups}
Let $\Lambda$, $u$ and $K_\Lambda$ be as in \hyperref[def:integral-chain]{Definition~\ref*{def:integral-chain}}, let $C=\R(u)$, and make the orthogonal complement $C^{\perp}\cong\C^3$ of $C$ in $\Oo$ a complex vector space through left multiplication by $i_u=(2u-\operatorname{tr}(u))/\sqrt{4N(u)-\operatorname{tr}(u)^2}$, which is $u$ for $\Z[i]$ and $(2u+1)/\sqrt3$ for $\Z[\omega]$. Then $K_{\Z[i]}$ and $K_{\Z[\omega]}$, acting on $C^{\perp}$, are conjugate in $\mathrm U(3)$ to $\Delta(96)$ and $\Sigma(72\times3)$, respectively.
\end{proposition}

\begin{proof}
The group $K_\Lambda$ acts on $C^{\perp}$ complex-linearly (it fixes $i_u$), faithfully (it fixes $C$ pointwise and acts faithfully on $\Oo$), and with determinant $1$. The action is irreducible, since the mean of $|\operatorname{tr}|^2$ over $K_\Lambda$ is $1$, so the character has norm $1$. GAP identifies $K_{\Z[i]}$ as SmallGroup$(96,64)$ and $K_{\Z[\omega]}$ as SmallGroup$(216,88)$. By \hyperref[lem:standard-groups]{Lemma~\ref*{lem:standard-groups}(c)}, the representation of $K_\Lambda$ on $C^{\perp}$ is the standard one composed with an isomorphism, so the two images are conjugate in $\mathrm U(3)$.
\end{proof}

\begin{remark}[From structure to numbers]\label{rem:structure-to-numbers}
The conceptual statements reduce to explicit numbers as follows. By \hyperref[prop:integral-structure]{Proposition~\ref*{prop:integral-structure}(ii)}, $K_\Lambda=\operatorname{Stab}_{\Aut(\Oo_{\Z})}(u)$, whose order is computed to be $96$ for $\Z[i]$ and $216$ for $\Z[\omega]$ (\hyperref[lem:autO]{Lemma~\ref*{lem:autO}}); equivalently, by the transitivity in \hyperref[lem:autO]{Lemma~\ref*{lem:autO}}, $|K_\Lambda|=12096/126$ and $12096/56$. By \hyperref[prop:integral-chain]{Proposition~\ref*{prop:integral-chain}}, $|G_\Lambda|=4m_\Lambda^2|K_\Lambda|$, that is $4\cdot16\cdot96=6144=2^{11}\cdot3$ and $4\cdot36\cdot216=31104=2^7\cdot3^5$, and the index $2$ of \hyperref[prop:integral-chain]{Proposition~\ref*{prop:integral-chain}} halves these to $3072$ and $15552$ for the gauge parts. \hyperref[lem:standard-groups]{Lemma~\ref*{lem:standard-groups}}, \hyperref[prop:color-groups]{Proposition~\ref*{prop:color-groups}} and GAP then name the color groups $\Delta(96)$ and $\Sigma(72\times3)\cong\mathrm{SU}_3(\mathbb F_2)$, and \hyperref[lem:autO]{Lemma~\ref*{lem:autO}} names $\Aut(\Oo_{\Z})$ as $G_2(2)\cong U_3(3){:}2$.

For $\Lambda$, $F$ and $G_\Lambda$ as in \hyperref[def:integral-chain]{Definition~\ref*{def:integral-chain}}, these and further invariants are as follows.
\begin{center}
\begin{tabular}{@{}lcc@{}}
\toprule
 & $\Lambda=\Z[i]$ & $\Lambda=\Z[\omega]$\\
\midrule
$|G_\Lambda|$, $|G_\Lambda^{\circ}|$ & $6144$, $3072$ & $31104$, $15552$\\
$K_\Lambda$ & $\Delta(96)\cong(\Z/4\times\Z/4)\rtimes S_3$ & $\Sigma(72\times3)\cong 3^{1+2}_{+}\rtimes Q_8$\\
$|\Aut(B_\Lambda\supset X_\Lambda)|$ & $64$ & $144$\\
\bottomrule
\end{tabular}
\end{center}
The orders of $K_{\Z[i]}$ and $K_{\Z[\omega]}$ match the maximal subgroups of $G_2(2)$ of orders $192=2\cdot96$ and $432=2\cdot216$, the setwise stabilizers of $\Lambda$ \cite{Koca}. The orders of $G_{\Z[i]}$ and $G_{\Z[\omega]}$ divide $|\Aut(J_{\Z})|=4\,180\,377\,600$ \cite{Hoehn}, with indices $680400$ and $134400$. In the language of Gross, $\Aut(\Oo_{\Z})$ and $\Aut(J_{\Z})$ are the groups of $\Z$-points of his $\Z$-forms of the compact groups of types $G_2$ and $F_4$ \cite{Gross}. By \hyperref[prop:finite-specialization]{Proposition~\ref*{prop:finite-specialization}}, every finite subgroup of $G_\Lambda\subset G_F(\D)$ also occurs in $G_F(\D[[t]])$. The finite subgroups of the complex group $F_4(\C)$ that are not contained in a proper closed subgroup of positive dimension are classified by Cohen and Wales \cite{CohenWales}. The groups $G_\Lambda$ lie in the proper closed subgroup $G_F(\R)$ and are not of that kind.
\end{remark}

\begin{proof}
The orders of $K_\Lambda$ are those computed in \hyperref[lem:autO]{Lemma~\ref*{lem:autO}}. The remaining numbers are arithmetic with \hyperref[prop:integral-chain]{Proposition~\ref*{prop:integral-chain}}, and the names are \hyperref[lem:standard-groups]{Lemmas~\ref*{lem:standard-groups}} and~\ref{lem:autO}. The table collects these numbers and $|\Aut(B_\Lambda\supset X_\Lambda)|=4m_\Lambda^2$ from \hyperref[prop:integral-structure]{Proposition~\ref*{prop:integral-structure}(iii)}. The indices are $4\,180\,377\,600/6144$ and $4\,180\,377\,600/31104$, and the statement on $\Z$-forms is \cite{Gross}. The specialization statement is \hyperref[prop:finite-specialization]{Proposition~\ref*{prop:finite-specialization}}, and $G_F(\R)$ is a closed subgroup of positive dimension of $F_4\subset F_4(\C)$ by \hyperref[prop:chain-real]{Proposition~\ref*{prop:chain-real}}.
\end{proof}

\begin{example}[A finite subgroup from the quaternion stage]\label{ex:bs-binary-tetrahedral}
Let $F$ be the chain family of \hyperref[def:chain-family]{Definition~\ref*{def:chain-family}} with $C_{\D}=C_1$ the first stage of the Cayley--Dickson tower of $\Oo_{\D}=\Oo_{\D}(-1,-1,-1)$, let $Q=C_2\supset C_1$ be the quaternion stage, with $\Oo_{\D}=Q\oplus Q\ell$, and let $R\in\CAlg_{\D}$ be nonzero. Let $D_8$ be the group of signed $2\times2$ permutation matrices $P$, acting at the last two nodes by $X\mapsto\operatorname{diag}(P,1)\,X\operatorname{diag}(P,1)^{\mathsf T}$ and at the corner by conjugation with $P$. Let $2T$ be the binary tetrahedral group of the $24$ Hurwitz units of $Q$, a unit $u$ acting entrywise by the automorphism $\varphi_u$ of $\Oo_R$ that fixes $Q_R$ pointwise and multiplies $Q_R\ell$ by $u$ on the left, $x+y\ell\mapsto x+(uy)\ell$ for $x,y\in Q_R$, where $y\ell$ is the octonion product. Then $D_8\times 2T$ occurs in $G_F(R)$, with images $\Z/2\times\Z/2$, $D_8$ and $D_8\times2T$ at the three nodes. For $R=\D$ it preserves the lattice $H_3(\mathrm{Hur}\oplus\mathrm{Hur}\,\ell)$, with diagonal entries in $\Z$ and off-diagonal entries in $\mathrm{Hur}\oplus\mathrm{Hur}\,\ell$ for the Hurwitz order $\mathrm{Hur}\subset Q$, so it lies in the stabilizer of that lattice, a second integral structure on the chain. This is a lattice in the sense of \hyperref[prop:finite-lattice]{Proposition~\ref*{prop:finite-lattice}}, its stabilizer is finite by \hyperref[prop:positive-form]{Proposition~\ref*{prop:positive-form}(a)} with the trace form, and the stabilizer lies in a maximal finite subgroup of $G_F(\D)$, as does the integral group $G_{\Z[i]}$ of \hyperref[def:integral-chain]{Definition~\ref*{def:integral-chain}} for $u$ the generator of $C_1$.
\end{example}

\begin{proof}
Conjugation by a real orthogonal matrix is a Jordan automorphism of $H_3(\Oo_R)$, since real scalars are central and associate with everything, and $\operatorname{diag}(P,1)$ preserves the corner and $H_3(C_R)$. For a unit $u\in Q$ of norm $1$, $\varphi_u$ is an automorphism of the octonions fixing $Q$ pointwise \cite{SpringerVeldkamp}. Indeed, for $a,b\in Q$ and $\lambda=\ell^2$ one has $a(b\ell)=(ba)\ell$, $(a\ell)b=(a\bar b)\ell$ and $(a\ell)(b\ell)=\lambda\bar ba$ \cite{SpringerVeldkamp}, so $\varphi_u(a)\varphi_u(b\ell)=((ub)a)\ell=\varphi_u(a(b\ell))$, $\varphi_u(a\ell)\varphi_u(b)=((ua)\bar b)\ell=\varphi_u((a\ell)b)$ and $\varphi_u(a\ell)\varphi_u(b\ell)=\lambda\,\overline{ub}\,ua=\lambda\bar ba$, using $\bar uu=1$; and $\varphi_u\varphi_v=\varphi_{uv}$ by associativity of $Q$. The identity is polynomial in the coordinates of $u$, so it holds over $R$, and the Hurwitz units have coordinates in $\D$. Acting entrywise, $\varphi_u$ is a Jordan automorphism (\hyperref[prop:F4-scheme]{Proposition~\ref*{prop:F4-scheme}(c)}) fixing $H_3(C_R)$ pointwise, since $C_1\subset Q$. The two actions commute because $\varphi_u$ is linear and fixes real scalars. On the corner, conjugation by $P$ has kernel $\{\pm1\}$, so the image is $D_8/\{\pm1\}\cong \Z/2\times\Z/2$. On $H_3(C_R)$ the group $2T$ acts trivially and conjugation by $\operatorname{diag}(P,1)$ is trivial only for $P=1$, so the image is $D_8$. At the terminal node, an element $(P,u)$ acting trivially has $P=1$ by the previous sentence, and then $\varphi_u=\id$ forces $u=1$, since $R\neq0$. The lattice $H_3(\mathrm{Hur}\oplus\mathrm{Hur}\,\ell)$ is preserved by $\varphi_u$, since $u\in\mathrm{Hur}^\times$, and by the signed permutation matrices, since $\mathrm{Hur}\oplus\mathrm{Hur}\,\ell$ is closed under conjugation ($\overline{y\ell}=-y\ell$). The script \texttt{binary\_tetrahedral.py} of \hyperref[app:code]{Appendix~\ref*{app:code}} checks these statements in exact arithmetic over $\Q$.
\end{proof}

\section{Conclusion}\label{sec:conclusion}

The framework separates an algebraic layer from an optional ordered one. In the algebraic layer a terminally pointed shape and a base-change-compatible diagram of Jordan algebras produce a diagram group scheme and its Lie algebra, with no reference to order, positivity, formal reality or a preferred field. One-dot Jordan families are the special case $I^{+}=\{+\}$. The ordered layer compares these groups over a totally ordered ring and over one ambient ordered field, and along the specialization of power series. The examples show what a diagram retains beyond its terminal algebra. For spin factors, isomorphism classes of diagrams are isometry classes of configurations, which are finer than isometry classes of the ambient form, and finiteness of the $\D$-points is governed by compactness at the prime $2$ of the stabilizer of the configuration. For the Baez--Schwahn chain, the compatible derivations are the Standard Model Lie algebra, and the integral points are an extension of a complex Hermitian corner group by a stabilizer in the automorphism group of the integral octonions.

Three directions seem natural. First, by \hyperref[prop:finite-lattice]{Propositions~\ref*{prop:finite-lattice}} and~\ref{prop:positive-form} the maximal finite subgroups of $G_F(\D)$ for a diagram with compact real points, equivalently with an invariant positive form (\hyperref[rem:compact-closure]{Remark~\ref*{rem:compact-closure}}), are the maximal lattice stabilizers. For definite spin-factor diagrams with anisotropic pieces the whole group is finite. Whereas for the Baez--Schwahn chain the integral groups of \hyperref[sec:integral-chain]{Section~\ref*{sec:integral-chain}} and the group of \hyperref[ex:bs-binary-tetrahedral]{Example~\ref*{ex:bs-binary-tetrahedral}} are examples, and the maximal finite subgroups remain to be determined. Second, the forms of a diagram with finite free nodes over any $R\in\CAlg_{\D}$ are classified by $H^1_{\mathrm{\acute et}}(R,G_F)$ (\hyperref[prop:forms-torsors]{Proposition~\ref*{prop:forms-torsors}}), and over a field the forms of a flag diagram with nonsingular pieces correspond to tuples of isometry classes of those pieces, which over $\R$, finite fields, $\Q_p$ and $\Q$ are classified by standard invariants (\hyperref[prop:spin-forms]{Proposition~\ref*{prop:spin-forms}}). Over a ring, for a flag with nonsingular pieces, where $G_F\cong\prod_jO(U_j,B)$ by \hyperref[cor:spin-flag]{Corollary~\ref*{cor:spin-flag}}, the forms are tuples of finite projective modules with symmetric bilinear forms \'etale-locally isometric to the pieces $U_j$ (\hyperref[prop:forms-torsors]{Proposition~\ref*{prop:forms-torsors}} and \hyperref[cor:spin-flag]{Corollary~\ref*{cor:spin-flag}}). Describing them by invariants over rings such as $\D$ is a natural next question. For definite lattice flags over $\D$, the genus (\hyperref[sec:genus]{Section~\ref*{sec:genus}}) collects the diagrams with prescribed local data at $\R$ and at the odd primes and counts them by mass. Describing the classes inside a genus, and treating the indefinite case, are further questions. Third, other choices of terminal algebra and of additional structure lead to related constructions. Krasnov obtains the Standard Model gauge group as the centralizer in $\operatorname{Spin}(9)$ of a specified complex structure on its real spinor space $\Oo^2$ \cite{Krasnov}. Boyle studies the complexified Albert algebra and the left-right-symmetric extension of the Standard Model \cite{Boyle}. Baez, Bokor and Boyle use the bi-Cayley Hermitian Jordan triple to study the gauge group and its representation on one generation of fermions \cite{BaezBokorBoyle}. Baez then takes a specified embedding of the complexified Standard Model Lie algebra in $\mathfrak e_7$. In Nasmith's setting he obtains three $32$-dimensional subspaces of $\mathfrak e_7$, each carrying the restriction of the exterior-algebra representation $\Lambda^*\C^5$ of $\mathrm{SU}(5)$ at the Lie algebra level \cite[Section~10]{BaezESeven}. His Edinburgh colloquium places these results alongside the $F_4$ stabilizer construction \cite{BaezHiddenPatterns}. Furey and Hughes obtain a cascade of symmetry breakings ending at the Standard Model from a sequence of complex structures on division-algebraic representations \cite{FureyHughes}.

\appendix
\section{Computations for \texorpdfstring{\hyperref[sec:spin]{Sections~\ref*{sec:spin}} and~\ref{sec:integral-chain}}{Sections 5 and 8.3}}\label{app:code}

The code for these computations is in the directory \path{computations/} of the repository \cite{JordanLean}, \url{https://github.com/Cobord/JordanAlgebra}, together with a README giving the run order and the expected results, and is not reproduced here. It is a \texttt{uv} project (Python~3.12 or later, with dependencies pinned in \path{uv.lock}), and \texttt{main.py} runs all the computations below, in parallel where the data dependencies allow, except the optional recount \texttt{brute\_gauss.py} (flag \texttt{--brute}); \texttt{ident.g} is run when GAP is on the path. The scripts \texttt{spin.py} for \hyperref[ex:sums-of-squares]{Example~\ref*{ex:sums-of-squares}}, \texttt{moufang.py} for \hyperref[lem:moufang-lifts]{Lemma~\ref*{lem:moufang-lifts}} and \texttt{binary\_tetrahedral.py} for \hyperref[ex:bs-binary-tetrahedral]{Example~\ref*{ex:bs-binary-tetrahedral}} each run in seconds; the first needs only the Python standard library and \texttt{octo.py}, the others also \texttt{albert.py} and \texttt{numpy}. The computations of \hyperref[sec:integral-chain]{Section~\ref*{sec:integral-chain}} use \texttt{numpy} and the permutation-group library of \texttt{sympy}. Run \texttt{aut\_cache.py}, then \texttt{run2.py gauss} and \texttt{run2.py eis}, then \texttt{analyze.py gauss 4}, \texttt{analyze.py eis 6}, \texttt{color\_rep.py}, \texttt{eis\_struct.py} and \texttt{kd.py}. The identifications in GAP~4.12 \cite{GAP} use \texttt{export\_gap.py} followed by \texttt{gap ident.g}. The script \texttt{brute\_gauss.py} is the independent recount. The files are the following.
\begin{itemize}
\item \texttt{main.py}: runs every step listed here (\texttt{brute\_gauss.py} only with \texttt{--brute}), reusing cached results unless asked to regenerate them (\texttt{--fresh}).
\item \texttt{octo.py}: exact octonion arithmetic, the Coxeter orders and their 240 units.
\item \texttt{albert.py}: the Albert algebra $H_3(\Oo_\Q)$, its trace form and its invariant trilinear form.
\item \texttt{chain.py}: the choice of $C$, a floating-point filter, and the exact verification of a candidate automorphism.
\item \texttt{chain2.py}: enumeration of $\Aut(\Oo_\Z)$ and the backtracking search for integral extensions.
\item \texttt{aut\_cache.py}: computes and stores the $12096$ automorphisms of $\Oo_\Z$.
\item \texttt{run2.py}: computes $K_\Lambda$ and tests every automorphism of $B_\Lambda\supset X_\Lambda$ for an integral extension, verifying each extension exactly.
\item \texttt{analyze.py}: closure and components of $G_\Lambda$, normality of $K_\Lambda$, and the monomial form of $\Delta(96)$ (about a minute per case).
\item \texttt{color\_rep.py}: the color group on $C^{\perp}\cong\C^3$, its determinant and irreducibility.
\item \texttt{export\_gap.py}: writes $\Aut(\Oo_\Z)$, $K_\Lambda$ and $G_\Lambda$ as GAP permutation groups.
\item \texttt{ident.g}: the GAP identifications of $\Aut(\Oo_\Z)$, $\Delta(96)$ and $\Sigma(72\times3)$.
\item \texttt{eis\_struct.py}: the structure $3^{1+2}_+\rtimes Q_8$ of the Eisenstein color group.
\item \texttt{kd.py}: the orders $21,16,8,6$ of $\operatorname{Stab}_{\Aut(\Oo_{\Z})}(x)$ for one generator $x$ of an imaginary quadratic order of discriminant $-7,-8,-11,-12$; these stabilizers are not identified with color groups, since \hyperref[prop:integral-structure]{Proposition~\ref*{prop:integral-structure}(ii)} is proved only for $\Z[i]$ and $\Z[\omega]$.
\item \texttt{brute\_gauss.py}: the independent brute-force recount in the Gaussian case.
\item \texttt{binary\_tetrahedral.py}: exact check of \hyperref[ex:bs-binary-tetrahedral]{Example~\ref*{ex:bs-binary-tetrahedral}}: the $192$ maps are distinct Jordan automorphisms preserving the chain, with images of orders $4$ and $8$ on the first two nodes.
\item \texttt{moufang.py}: exact check, on random rational matrices, that the three maps of \hyperref[lem:moufang-lifts]{Lemma~\ref*{lem:moufang-lifts}} are Jordan automorphisms, and of the cubic norm formula used in its proof.
\item \texttt{spin.py}: unit vectors and orthogonal groups of sums of squares over $\D$, the line stabilizer of \hyperref[ex:sums-of-squares]{Example~\ref*{ex:sums-of-squares}(d)}, an element of infinite order for $n=5$, and a check of \hyperref[lem:H2-spin]{Lemma~\ref*{lem:H2-spin}} for $H_2(\Oo)$.
\end{itemize}

\section{Relation with the Lean formalization}\label{app:lean}

\begin{remark}[Status of the cited commit]\label{rem:lean-status}
The cited commit pins Lean \texttt{v4.35.0} and the matching Mathlib release. Its two main libraries are one for the fiberwise algebra (\hyperref[rem:lean-fiberwise]{Remark~\ref*{rem:lean-fiberwise}}) and one for the diagram layer (\hyperref[rem:lean-order]{Remark~\ref*{rem:lean-order}}). It also contains challenge libraries for the comparator check, and a library of five files copied unmodified from Axiom's Lean formalization of the Stacks Project \cite{StacksLean}, under its Apache~2.0 license: the general linear group scheme \cite[Tag~022W]{Stacks}, closed subgroup schemes \cite[Tag~047D]{Stacks}, morphisms into affine schemes as ring maps out of global sections, and the attributes linking declarations to Stacks Project tags and to EGA and SGA. The two attribute files come from the human-reviewed tier of that library, and the three files with mathematical content from its AI-written tier, which is unreviewed upstream. All of them are checked by the Lean kernel together with the rest; the group-scheme statement of the diagram library relies on the copied definitions of the general linear group scheme and of a closed subgroup scheme. Apart from the challenge statements, which are stated with \texttt{sorry} by design, every declaration in the repository has a complete proof. The main statements are restated in the challenge files and checked by \texttt{lake comparator} against proofs that use only the axioms \texttt{propext}, \texttt{Quot.sound} and \texttt{Classical.choice}.
\end{remark}

\begin{proof}
This can be read off the cited commit of \cite{JordanLean}, its build configuration, its import graph, the record of the copied files and its comparator configuration.
\end{proof}

\begin{remark}[The fiberwise algebra in Lean]\label{rem:lean-fiberwise}
The fiberwise library of \cite{JordanLean} contains the following.
\begin{itemize}
\item \emph{Jordan algebras and derivations}: the unital Jordan algebra class over a commutative ring, with invertibility of $2$ entering the linearization results; Jordan derivations, their module structure and commutator Lie algebra, and the structure algebra of a unital Jordan algebra realized by left multiplications and derivations.
\item \emph{Formal reality}: an additional property, separate from the Jordan structure.
\item \emph{Spin factors and Hermitian algebras}: the spin factor of an arbitrary symmetric bilinear form, with formal reality only under extra positivity hypotheses; symmetric-matrix, complex and quaternionic Hermitian Jordan algebras over a general commutative base, with formal reality treated separately.
\item \emph{The generic $H_3$ identity}: the Jordan identity for $H_3(D)$, in undivided brace form, for alternative $D$ with nuclear involution, independently of positivity and of \texttt{Invertible (2 : R)}.
\item \emph{Octonions and the Albert algebra}: the generalized octonions \texttt{Octonion R a b c}, the Cayley--Dickson double of $\Hh[R,a,0,b]$ by $c$ (the doubling generator squares to $-c$), with alternative structure, the norm identity $x\bar x=N_H(p)+c\,N_H(q)$, and explicit regularity hypotheses where needed; and the Albert algebra, obtained from the generic $H_3$ theorem with regular parameters, with formal reality under separate ordered hypotheses.
\end{itemize}
\end{remark}

\begin{proof}
This can be read off the sources at the cited commit of \cite{JordanLean}.
\end{proof}

\begin{remark}[Conventions of the fiberwise library]\label{rem:lean-conventions}
\begin{enumerate}[label=(\alph*)]
\item\label{rem:lean-octonion} \emph{Octonion parameters.} The parameter dictionary is $a_{\mathrm{Lean}}=a$, $b_{\mathrm{Lean}}=b$ and $c_{\mathrm{Lean}}=-c$: the formalization doubles $\Hh[R,a,0,b]$ with norm $N_H(p)+c_{\mathrm{Lean}}N_H(q)$, so the paper's $\Oo_R(a,b,c)$ is \texttt{Octonion R a b (-c)}, the assumption $c<0$ corresponds to $c_{\mathrm{Lean}}>0$, the eight norm coefficients agree, and the usual octonions $a=b=c=-1$ are \texttt{Octonion R (-1) (-1) 1}.
\item\label{rem:lean-classes} \emph{Classes.} The class \texttt{JordanAlgebra} is declared over a commutative ring and extends \texttt{NonAssocRing}, which includes a unit. The assumption \texttt{Invertible (2 : R)} is not part of the class; it enters the linearization results and every Hermitian construction (whose product is $\tfrac12(xy+yx)$), but not the spin factor (compare \hyperref[rem:why-D]{Remark~\ref*{rem:why-D}}). Forgetting the unit places the examples in $\Jord_R$ and permits the corner inclusions of \hyperref[lem:corner]{Lemma~\ref*{lem:corner}} as arrows.
\item\label{rem:lean-hypotheses} \emph{Formal reality and hypotheses.} The property \texttt{IsFormallyReal} is defined separately, so a Jordan structure is constructed independently of formal reality, as in \hyperref[rem:no-formal-reality]{Remark~\ref*{rem:no-formal-reality}}; formal reality of the examples is proved by separate theorems, assuming \texttt{[LinearOrder R] [IsStrictOrderedRing R]}, which matches the order axioms of $\TOrd$. All Hermitian and octonion constructions carry the bookkeeping instances \texttt{[StarRing R] [TrivialStar R]} on the base ring.
\item\label{rem:lean-comparison} \emph{The Albert algebra.} Its Jordan identity is the generic $H_3$ identity specialized to the octonions, assuming the three parameters are non-zero-divisors; its formal reality theorem assumes $a<0$, $b<0$, $0<c_{\mathrm{Lean}}$ and takes the non-zero-divisor hypotheses explicitly, although they follow from the signs. \hyperref[prop:CD-jordan]{Proposition~\ref*{prop:CD-jordan}} also covers fibers outside those hypotheses. The general spin-factor and Albert Jordan structures are definitions rather than global instances, because they depend on hypotheses; an instance is provided for the Albert algebra over a ring without zero divisors with nonzero parameters, and a scoped one for the spin factor of a symmetric form.
\end{enumerate}
\end{remark}

\begin{proof}
These declarations and hypotheses can be read off the cited commit of \cite{JordanLean}. For (a), both conventions double $\Hh[R,a,0,b]$, with norm $N_H(p)-c\,N_H(q)$ in the paper (\hyperref[lem:norm-coefficients]{Lemma~\ref*{lem:norm-coefficients}}), which agrees with $N_H(p)+c_{\mathrm{Lean}}N_H(q)$ when $c_{\mathrm{Lean}}=-c$. The corner inclusion in (b) is a non-unital Jordan homomorphism by \hyperref[lem:corner]{Lemma~\ref*{lem:corner}}. In (d), \hyperref[prop:CD-jordan]{Proposition~\ref*{prop:CD-jordan}} places no hypothesis on $a,b,c$, and \hyperref[prop:formally-real]{Proposition~\ref*{prop:formally-real}} shows that negative parameters over an object of $\TOrd$ are non-zero-divisors.
\end{proof}

\begin{remark}[The diagram layer in Lean]\label{rem:lean-order}
In the diagram library of \cite{JordanLean}, a diagram is recorded concretely (algebras, maps and functoriality) with a chosen terminal object; arrows are non-unital algebra homomorphisms, as in $\Jord_R$; and the family is the scalar-extension family $S\mapsto S\otimes_RF$, with $\CAlg_R$ realized as Mathlib's category of commutative $R$-algebras. The topics formalized there are the following.
\begin{itemize}
\item \emph{Base and families} (\hyperref[sec:base]{Section~\ref*{sec:base}}): the dyadic base ring, with $\CAlg_{\D}$ the full subcategory of commutative rings in which $2$ is a unit; scalar extension of Jordan algebras; families over varying base rings with coherent base-change maps, and the fact that every family is the scalar extension of its fiber over the base; diagrams over varying shapes and base rings as a pseudofunctor, with restriction along shapes giving a fibration and, for a fixed shape, scalar extension giving an opfibration over $\CAlg_{\D}$.
\item \emph{Groups, derivations and representability} (\hyperref[sec:symmetries]{Section~\ref*{sec:symmetries}}): the automorphism and derivation functors of a diagram and of a family, and their determination at the terminal node; representability of the diagram group functor for finite free nodes, by an algebra of finite type over the base that is a quotient of the coordinate ring of $\prod_i\mathrm{GL}(F(i))$, and the resulting closed subgroup scheme of $\prod_i\mathrm{GL}(F(i))$, using the files from \cite{StacksLean}; $\mathfrak g_F(S)$ as the kernel of $G_F(S[\varepsilon])\to G_F(S)$, with commutators $1+\varepsilon\varepsilon'[D,D']$; restriction along shapes and wedges; the shape-twisted group for an arbitrary terminally pointed shape, with its exact sequence and terminal description, and the wreath-product example.
\item \emph{Forms} (\hyperref[sec:forms]{Section~\ref*{sec:forms}}): for a finite Galois extension $L/k$ of fields with $2\in k^\times$, Galois descent for vector spaces with a semilinear Galois action (Speiser's lemma), the Galois cocycle of an isomorphism over $L$ and twisted forms of a Jordan algebra from a cocycle, and the bijection between isomorphism classes of forms of a diagram split by $L$ and $H^1(\operatorname{Gal}(L/k),G_F(L))$.
\item \emph{Finiteness and finite subgroups} (\hyperref[sec:finiteness]{Section~\ref*{sec:finiteness}}): the finite detector bound; products of base rings; Minkowski's lemma at every level $m\ge3$; finite subgroups as stabilizers of finitely generated spanning subgroups, with the resulting bound on their orders and the existence of maximal finite subgroups; finiteness of lattice stabilizers under an invariant rational form positive on nonzero vectors, and hence the identification of maximal finite subgroups with maximal lattice stabilizers; the trace form $\tau(x,y)=\operatorname{tr}L_{x\circ y}$, its invariance under Jordan automorphisms and compatibility with scalar extension, formal reality of a Jordan algebra over an ordered ring with positive trace form, the equivalence over $\R$ of formal reality and positive definiteness of the trace form, and the resulting finiteness of lattice stabilizers and identification of maximal finite subgroups, for a finite free Jordan algebra over $\D$ or the terminal algebra of a diagram with injective terminal maps, whose trace form is positive on nonzero vectors; discreteness of $\D$ in $\R\times\Q_2$, the bound $\vartheta_1\|v\|^2\le|q(v,v)|$ for an anisotropic form $q$ over $\R$ or $\Q_p$, and the resulting finiteness of a group acting faithfully on a finite free $\D$-module and preserving a rational form that is positive on nonzero vectors and anisotropic over $\Q_2$, for instance $O(V,B)(\D)$.
\item \emph{Comparison maps and the ordered category} (\hyperref[sec:ordered]{Sections~\ref*{sec:ordered}} and~\ref{sec:closure-symmetries}): injectivity and image of the comparison map along a base change, so that finite subgroups embed with the same order; additive subgroups at the terminal node; specialization from power series, with torsion-free kernel; the ordered scalar category with continuous morphisms, power series as ordered scalars with the base not initial, and the ordered fraction field of a totally ordered ring with uniqueness of its order.
\item \emph{Spin factors and Cayley--Dickson algebras} (\hyperref[sec:spin]{Section~\ref*{sec:spin}}): automorphisms, isomorphisms and derivations of spin factors and of spin-factor diagrams; orthogonal flags with any number of members, for groups, isomorphisms and Lie algebras; two-by-two Hermitian matrices over every Cayley--Dickson stage as spin factors; the norm coefficients of the Cayley--Dickson algebra, and nonsingularity of the norm exactly when the three parameters are units; formal reality of a spin factor over a real closed field exactly for a positive definite form; the trace form $(n+1)(rs+B(v,w))$ of a spin factor on a free module of rank $n$, positive on nonzero vectors exactly when $B$ is; finiteness of $G_F(\D)$ for a definite spin-factor diagram whose ambient form is anisotropic over $\Q_2$, for an orthogonal flag whose pieces are all anisotropic over $\Q_2$, and for a chain of finite free submodules, not necessarily direct summands, whose successive orthogonal pieces are all anisotropic over $\Q_2$.
\item \emph{Genera of lattice flags} (\hyperref[sec:genus]{Section~\ref*{sec:genus}}): for a chain of $\D$-spans of linearly independent families in a $\Q$-vector space with a symmetric bilinear form, the genus as the double coset space $\Gamma\backslash G(\mathbb A_f)/K$ of the group of adelic isometries preserving the $\mathbb A_f$-span of every member, with $\Gamma$ its rational points and $K$ the stabilizer of the members over the finite adeles integral at the odd primes; its mass as the class sum $\sum1/|\Gamma\cap gKg^{-1}|$, independent of representatives; strong approximation $\mathbb A_f=\Q+\widehat{\Z}$; for each $g$ in $G(\mathbb A_f)$, the chain whose members are the intersections of the rational spans with the $g$-translates of the spans of the members over the finite adeles integral at the odd primes, recovering the original chain for $g=1$, with the stabilizer $\Gamma\cap gKg^{-1}$ of the class of $g$ of the order of the automorphism group of that chain, so that the mass is the sum of $1/|\Aut|$ over these chains; the change of mass by the index under a finite-index change of level, multiplicativity of the mass on products, and, for two chains with the same rational spans, finitely many classes and levels meeting with finite index, the equality of their masses up to a product of local indices over finitely many primes, all other local indices being $1$; and Hermite's inequality for the minimum of a positive definite integral form, with Hermite's theorem that for each dimension and determinant such forms fall into finitely many classes under $A\mapsto P^{\mathsf T}AP$ with $P$ unimodular.
\end{itemize}
In several places the formal statements are more general than those used here: the comparison map is treated along any base change along which the nodes inject, spin-factor diagrams are indexed by any preorder with a greatest element, and the one-member splitting needs neither freeness nor invertibility of $2$.
\end{remark}

\begin{proof}
This can be read off the documentation and the sources at the cited commit of \cite{JordanLean}.
\end{proof}

\section*{Declaration of generative AI and AI-assisted technologies\texorpdfstring{\\}{ }in the manuscript preparation process}

During preparation of this manuscript, the author used OpenAI ChatGPT-6 Astra
and Anthropic Claude Opus 5.5 to assist with drafting and revising
exposition, exploring calculations, and preparing the \LaTeX{} source
and PDF. The fiberwise library \path{Jordan/} of the Lean formalization was written between June and September 2026, largely before this manuscript, with substantially more manual editing by the author; its changes of November 2026 (the port to Lean v4.35 and the module system, an instance for the Albert algebra, the completed proof of the Jordan triple identity, and documentation fixes) were made with Anthropic Claude Opus 5.5. The diagram library \path{JordanDiagram/}, the comparator checks and the computations of \hyperref[app:code]{Appendix~\ref*{app:code}} were written afterward with Anthropic Claude Opus 5.5, following this manuscript. The repository also includes files copied unmodified from Axiom's formalization of the Stacks Project \cite{StacksLean}, some of which are AI-written in that project.

The formulation developed here arose in discussions between the author and OpenAI
ChatGPT in July 2026. The choices of definitions, which morphisms to allow in which categories,
and which special cases to consider were specified by the author.

The author reviewed and edited the generated material. The author remains responsible
for the mathematical statements and the final contents of the manuscript.

\end{document}